\documentclass[11pt,letterpaper]{article}
\usepackage[nottoc,notlof,notlot]{tocbibind}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,nicefrac,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfstartview=FitV,
  pdfauthor={Scott Armstrong and Vlad Vicol},pdftitle={Anomalous regularization of passive scalars up to the Obukhov-Corrsin exponent}}
\usepackage{array,needspace}
\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}
\makeatletter\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{2.7em}}
\def\thm@space@setup{\thm@preskip=.7\topsep \thm@postskip=\thm@preskip}\makeatother
\usepackage{titlesec}
\titleformat{\section}{\centering\normalfont\Large}{\thesection.}{0.5em}{}
\titleclass{\part}{straight}
\titleformat{\part}[block]{\centering\normalfont\LARGE}{\partname\ \thepart.}{0.5em}{}
\titlespacing*{\part}{0pt}{3ex plus 1ex minus .5ex}{2ex plus .5ex}
\titleformat*{\subsection}{\bfseries}
\titleformat*{\paragraph}{\bfseries}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{theorem}[proposition]{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}

\theoremstyle{plain}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\nf}[2]{\nicefrac{#1}{#2}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ad}{ad}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ebar}{\overline\varepsilon}
\renewcommand{\b}{\mathbf b}
\newcommand{\J}{\mathbf J}
\newcommand{\K}{\mathbf K}

\newcommand{\Kset}{\mathcal K}
\newcommand{\Bset}{\mathfrak B}
\newcommand{\Lop}{\mathscr L}
\newcommand{\lift}{\mathcal U}
\newcommand{\corr}{\mathcal V}
\newcommand{\Mflux}{\mathcal M}
\newcommand{\Mtot}{\overline{\mathcal M}}

\newcommand{\Res}{\mathcal R}

\newcommand{\Cs}[1]{\mathcal C^s_{#1}}
\newcommand{\thetain}{\theta_{\mathsf{in}}}
\newcommand{\tin}{t_{\mathsf{in}}}
\makeatletter
\@ifundefined{fint}{%
\def\Xint#1{\mathchoice{\XXint\displaystyle\textstyle{#1}}{\XXint\textstyle\scriptstyle{#1}}{\XXint\scriptstyle\scriptscriptstyle{#1}}{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}\vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\def\fint{\Xint-}}{}
\makeatother
\title{Anomalous regularization of passive scalars up to the Obukhov--Corrsin exponent}
\author{Scott Armstrong \and Vlad Vicol}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study a passive scalar on the two-dimensional torus which is carried by a rough velocity field, H\"older continuous with exponent $\alpha<\nf13$ in time and space, and diffuses with a small molecular diffusivity~$\kappa$. For every
exponent~$s$ below $\nf12(1-\alpha)$, we show that a velocity field of the type constructed in our earlier work on anomalous dissipation regularizes the scalar: at every positive time, the norm of the scalar in~$C^{0,s}$ is bounded by a
constant times the $L^2$ norm of the initial datum. The constant depends neither on the datum nor on the initial time nor on~$\kappa$, for~$\kappa$ in a union of intervals that accumulates at zero. The exponent $\nf12(1-\alpha)$ is the one which Obukhov and Corrsin predicted for the increments of the scalar in the mean square, and it cannot be
exceeded. The velocity field depends on~$s$, and we determine the threshold up to which a given one regularizes the scalar. As consequences, every solution loses a fixed fraction of its variance in every unit of time, the bound holds in the interior of a cylinder whatever the values on its lateral boundary are, and the limits of the solutions as~$\kappa$ tends to zero are H\"older continuous solutions of the transport
equation. The proof homogenizes the equation one scale of the velocity field at a time and passes through the scales twice: from the fine scales to the coarse ones, where the diffusivity is no longer small, and back, to recover the oscillations of the scalar with a bound that does not deteriorate. Each of our main results, together with its proof, is fully formalized in the Lean 4 proof assistant.
\end{abstract}
\setcounter{tocdepth}{1}
{\makeatletter\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{1.8em}}\renewcommand*{\l@part}[2]{\addvspace{.6em}{\parindent0pt\bfseries#1\hfill#2\par}\addvspace{.2em}}\makeatother\small\tableofcontents}
\part{Results and structure of the proof}
\section{Introduction}\label{s.intro}

\subsection{The question}\label{ss.question}

We study the advection--diffusion equation
\begin{equation}\label{e.pde}
\left\{
\begin{aligned}
 &\partial_t\theta+\b\cdot\nabla\theta-\kappa\Delta\theta=0 &&\text{in }(\tin,\infty)\times\T^2\,,\\
 &\theta(\tin,\cdot)=\thetain &&\text{on }\T^2
\end{aligned}
\right.
\end{equation}
on the torus $\T^2=\R^2/\Z^2$, where~$\b$ is a divergence-free velocity field and $\kappa>0$ is the molecular diffusivity. The solution~$\theta$ is a passive scalar: the temperature of a fluid, or the concentration of a dye, which the
velocity field carries and which does not act back on it. Transport only rearranges the scalar. Since~$\b$ is divergence free, it does not contribute to the balance of the $L^2$ norm, and only diffusion decreases this norm: for $t\ge\tin$,
\begin{equation}\label{e.energy}
 \|\theta(t,\cdot)\|_{L^2(\T^2)}^2+2\kappa\int_{\tin}^t\|\nabla\theta(t',\cdot)\|_{L^2(\T^2)}^2\dd t'=\|\thetain\|_{L^2(\T^2)}^2\,.
\end{equation}

We are interested in small~$\kappa$, and in velocity fields as rough as those of turbulent fluids: not Lipschitz, but H\"older continuous with an exponent $\alpha<1$,
\begin{equation*}
 |\b(t,x)-\b(t',x')|\le C\bigl(|t-t'|+|x-x'|\bigr)^\alpha\,.
\end{equation*}
For a fixed~$\kappa$ the solution is regular at positive times, but the bounds of parabolic regularity diverge as $\kappa\to0$. The question of this paper is which regularity survives uniformly in~$\kappa$.

A Lipschitz velocity field creates none. Imagine that a dye fills one half of the torus and that the other half is clear. The flow may stretch and fold the boundary between the two halves as much as it likes, but without diffusion the jump
across this boundary remains. As $\kappa\to0$ the solutions converge to the datum carried along by the flow, which is as rough as the datum was. For rough data, a bound which is uniform in~$\kappa$ can therefore come neither from molecular diffusion
nor from a regular flow. Where such a bound holds, it is the roughness of the velocity field that regularizes the scalar. This phenomenon is called \emph{anomalous regularization}~\cite{GaleatiGrottoMaurelli26,Rowan25,ArmstrongBouRabeeKuusi26}.

\paragraph{The prediction of Obukhov and Corrsin.} How much does the temperature of a turbulent fluid vary between two points at distance~$\ell$? Obukhov~\cite{Obukhov} predicted that the mean square of the difference is proportional to~$\ell^{\nf23}$, over a range of
distances which depends on~$\kappa$, and Corrsin~\cite{Corrsin} found the corresponding law for the spectrum. The argument applies to every exponent~$\alpha$. Let~$\theta_\ell$ be the typical size of the increments of the scalar over the distance~$\ell$. The velocity varies
by about~$\ell^\alpha$ over this distance, and it rearranges the scalar at the length~$\ell$ within the time $\ell/\ell^\alpha$. Variance therefore passes through the length~$\ell$, toward smaller lengths, at the rate
\begin{equation*}
 \frac{\theta_\ell^2}{\ell^{1-\alpha}}\,.
\end{equation*}
At the lengths where variance is neither supplied nor dissipated, this rate cannot depend on~$\ell$. Hence
\begin{equation*}
 \theta_\ell\approx\text{constant}\cdot\ell^{\,\frac{1-\alpha}2}\,.
\end{equation*}
For the exponent $\alpha=\nf13$ of Kolmogorov's theory~\cite{Kolmogorov41}, this is again~$\nf13$. We call $\nf12(1-\alpha)$ the \emph{Obukhov--Corrsin exponent} of a velocity field with exponent~$\alpha$. The flux of variance through
the length~$\ell$ is also the subject of an exact relation due to Yaglom~\cite{Yaglom49}, from which Eyink~\cite{Eyink96} derived inequalities between the exponents of the velocity and of the scalar.

The prediction has two halves, and they are of different kinds. The first half says that the increments cannot all be much smaller than~$\ell^{(1-\alpha)/2}$. If they were, the rate above would tend to zero with~$\ell$, and no variance would reach the lengths at which it is dissipated. In
this form, it is a theorem. If the solutions are bounded in~$C^{0,s'}(\T^2)$, uniformly in time and in~$\kappa$, for some $s'>\nf12(1-\alpha)$, then the dissipation in~\eqref{e.energy} tends to zero with~$\kappa$, by the commutator estimate of~\cite{CET}, as observed in~\cite[Section~1.3]{AV}; see~\cite[Theorem~4]{DEIJ}. It is the counterpart for scalars of the corresponding half of Onsager's conjecture~\cite{Onsager49}. The second half says that the increments are not larger. This is a statement of regularity, and no general principle provides it. Obukhov and Corrsin
asserted it for the mean square of the increments. We ask whether it can hold in a much stronger sense: for the increments between all pairs of points, at every positive time, and for every datum which is merely square integrable.

\paragraph{The answer.} In~\cite{AV} we constructed, for every $\alpha<\nf13$, a velocity field which is continuous in time with values in~$C^{0,\alpha}(\T^2)$ and for which the dissipation in~\eqref{e.energy} does not vanish with~$\kappa$. For every nonzero datum
$\thetain\in H^1(\T^2)$ of mean zero at the time $\tin=0$, the solutions~$\theta^\kappa$ with diffusivity~$\kappa$ satisfy
\begin{equation}\label{e.anomalous}
 \limsup_{\kappa\to0}\,\kappa\int_0^1\|\nabla\theta^\kappa(t,\cdot)\|_{L^2(\T^2)}^2\dd t\ge c\,\|\thetain\|_{L^2(\T^2)}^2\,,
\end{equation}
with a constant $c>0$ that depends on the datum, through the ratio $\|\thetain\|_{L^2(\T^2)}/\|\nabla\thetain\|_{L^2(\T^2)}$~\cite[Theorem~1.1]{AV}. The lower bound holds not only along a sequence, but for every~$\kappa$ in an explicit union of intervals which accumulates at zero, the \emph{permissible diffusivities} of~\cite[(3.43)]{AV}; see the discussion after~\cite[Theorem~1.1]{AV}. This is \emph{anomalous dissipation}, a basic assumption of the phenomenological theories of scalar turbulence. In the present paper we prove that velocity fields of the
same construction also regularize the scalar. For every $s<\nf12(1-\alpha)$ there is such a field for which every solution, from every datum in~$L^2(\T^2)$ and at every positive time, is bounded in~$C^{0,s}(\T^2)$ by a multiple of the $L^2$ norm of its datum. The bound is uniform in~$\kappa$, in a set
of diffusivities which accumulates at zero (Theorem~\ref{t.A}).

At first sight, the two properties exclude each other. By~\eqref{e.anomalous}, along a sequence of diffusivities the gradient of the solution is of size~$\kappa^{-\nf12}$ in the mean square over space and time, and yet the solution has a modulus of continuity that does not depend on~$\kappa$. But large gradients may occur across small differences of the scalar,
if the distances are smaller still. The Obukhov--Corrsin exponent says how small the differences can be. In fact, regularization implies dissipation: every solution loses a fixed fraction of its variance in every unit of time, whatever its datum is (Theorem~\ref{t.B}).

\subsection{Main results}\label{ss.results}

The velocity field of~\cite{AV} is a superposition of infinitely many levels. Level $m\ge1$ consists of short pulses of a shear flow of wavelength~$\eps_m$ and of speed comparable with~$\eps_m^\alpha$. The pulses alternate between the two coordinate directions, and they are carried
along by the flow of the coarser levels. The wavelengths decrease faster than geometrically:
\begin{equation*}
 \eps_m\asymp\eps_{m-1}^{\,q}\qquad\text{for a parameter }q>1\,.
\end{equation*}
In~\cite{AV}, the parameter~$q$ is a function of~$\alpha$. Here it is free, and we take it close to~$1$, depending on~$\alpha$ and on the exponent~$s$ of the regularity that we want to prove.

Throughout the paper we fix the exponents
\begin{equation}\label{e.alpha}
 0<\alpha<\frac13\,,\qquad\beta=1+\alpha\,,\qquad0<s<\frac{1-\alpha}2\,,
\end{equation}
and a number~$q$ with
\begin{equation}\label{e.q}
 1<q<\min\Bigl\{\frac32,\ \frac{1-\alpha}{2\alpha},\ \frac{1-s}{\alpha+s}\Bigr\}\,.
\end{equation}
Such a number exists by the bounds in~\eqref{e.alpha}. Here~$\beta$ is the exponent of the stream function. The second bound in~\eqref{e.q} separates the time scales of a level, and this is where $\alpha<\nf13$ is needed; see Subsection~\ref{ss.scales}. The
third is the condition on~$s$; see Subsection~\ref{ss.toy.exponent}. The bound $q<\nf32$ is a convenience; see Subsection~\ref{ss.recursion}.

The pulses are switched on and off by an even function $\zeta\in C_c^\infty((-\nf23,\nf23))$ with
\begin{equation}\label{e.zeta}
 0\le\zeta\le1\,,\qquad \sum_{k\in\Z}\zeta(\cdot-k)=1\,,\qquad \int_\R\zeta(t)^2\dd t=\frac9{10}\,.
\end{equation}
The last parameter is an integer $\Lambda\ge128$, a lower bound for the ratios $\eps_{m-1}/\eps_m$. Section~\ref{s.field} constructs from $\alpha,q,\zeta,\Lambda$ the wavelengths and the velocity field~$\b$, which is divergence free, periodic
and H\"older continuous with exponent~$\alpha$ in time and space.

The diffusivity has to fit the wavelengths, as in~\cite[(3.43)]{AV}. An observer who does not resolve the wavelength of a level cannot distinguish its pulses from additional diffusion. This is Taylor's dispersion~\cite{Taylor53}. Seen from a distance, the pulses of level~$m$ add to a diffusivity~$\kappa_m$ an amount of order $\eps_m^{2\beta}/\kappa_m$. Where this amount is much larger than~$\kappa_m$, it determines the order of the new diffusivity. This rule reproduces only one power law, and a deviation from it never disappears at the coarser levels; see Subsection~\ref{ss.diffusivities}. We consider the diffusivities that start close to this power law. They form the set
\begin{equation}\label{e.bands}
 \Kset=\bigcup_{M\ge1}\Kset_M\,,\qquad \Kset_M=\Bigl[\frac12\eps_M^{\beta-\gamma},\,2\eps_M^{\beta-\gamma}\Bigr]\,,\qquad \gamma=\frac{(q-1)\beta}{q+1}\,.
\end{equation}
The intervals~$\Kset_M$ are disjoint and accumulate at zero. The endpoints of each differ by a factor of four, whereas the quotient of the diffusivities in~$\Kset_M$ and in~$\Kset_{M+1}$ tends to infinity with~$M$. The restriction to~$\Kset$ comes from the recursion of the diffusivities, which is unstable. This appears to be a property of the recursion itself and not an artifact of the proof; see~\cite[Section~3.3]{AV}. We do not know whether the theorems hold for other diffusivities.

For $\thetain\in L^2(\T^2)$, the problem~\eqref{e.pde} has exactly one weak solution~$\theta$ which is continuous in time with values in~$L^2(\T^2)$ and whose gradient is square integrable on $(\tin,T)\times\T^2$ for every $T>\tin$~\cite[Section~7.1.2]{Evans10}. We measure
its regularity by the norm
\begin{equation*}
 \|g\|_{C^{0,s}(\T^2)}=\|g\|_{L^\infty(\T^2)}+[g]_{C^{0,s}(\T^2)}\,,\qquad[g]_{C^{0,s}(\T^2)}=\sup_{x\ne y}\frac{|g(x)-g(y)|}{|x-y|^s}\,,
\end{equation*}
where $|x-y|$ is the distance on the torus.

\begin{maintheorem}[Interior regularity]\label{t.A}
Let $\zeta\in C_c^\infty((-\nf23,\nf23))$ be even and satisfy~\eqref{e.zeta}. There exists $\Lambda_0(\alpha,q,\zeta)\ge128$ such that, for every integer $\Lambda\ge\Lambda_0$, the velocity field~$\b$ of Section~\ref{s.field} and the
set~$\Kset$ in~\eqref{e.bands} have the following property. For every $t_0>0$ there exists $C(\alpha,s,q,\zeta,\Lambda,t_0)<\infty$ such that, for every $\kappa\in\Kset$, $\tin\in\R$ and $\thetain\in L^2(\T^2)$, the weak solution~$\theta$ of~\eqref{e.pde} satisfies
\begin{equation}\label{e.mainbound}
 \|\theta(t,\cdot)\|_{C^{0,s}(\T^2)}\le C\,\|\thetain\|_{L^2(\T^2)}\qquad\text{for every }t\ge\tin+t_0\,.
\end{equation}
\end{maintheorem}

The datum is an arbitrary function in~$L^2(\T^2)$, so that regularity is created and not only preserved. The bound does not degenerate as $\kappa\to0$ in~$\Kset$. For $t_0\le1$, the proof gives the constant
\begin{equation}\label{e.timedependence}
 C(t_0)=C\,t_0^{-q(1+s+\gamma)/(1-\alpha)}\,.
\end{equation}
As~$q$ decreases to~$1$, the exponent tends to $-(1+s)/(1-\alpha)$. This is what scaling suggests. In the time~$t_0$, the levels of wavelength up to $\ell=t_0^{1/(1-\alpha)}$ have acted. Their effective diffusivity, of order~$\ell^{1+\alpha}$, smooths at the length $(\ell^{1+\alpha}t_0)^{\nf12}=\ell$, and the average at the length~$\ell$ of a function with norm one in~$L^2(\T^2)$ has a norm in~$C^{0,s}(\T^2)$ of order
at most~$\ell^{-(1+s)}$.

The exponent~$s$ may be as close to $\nf12(1-\alpha)$ as we like, but the choice of~$q$, and with it the velocity field, depends on it: as~$s$ increases
to $\nf12(1-\alpha)$, the last bound in~\eqref{e.q} forces~$q$ down to~$1$. We return to this point after Theorem~\ref{t.B}.

The first consequence is a strong form of anomalous dissipation. We write~$(g)_{\T^2}$ for the mean of a function~$g$.

\begin{maintheorem}[Uniform anomalous dissipation]\label{t.B}
Let $1<q<\min\{\nf32,\nf{(1-\alpha)}{(2\alpha)}\}$, let~$\zeta$ and $\Lambda_0(\alpha,q,\zeta)$ be as in Theorem~\ref{t.A}, and let $\Lambda\ge\Lambda_0$ be an integer. For the velocity field~$\b$ of Section~\ref{s.field}, there exists $c(\alpha,q,\zeta,\Lambda)>0$ such that, for every $\kappa\in\Kset$,
$\tin\in\R$ and $\thetain\in L^2(\T^2)$, the weak solution~$\theta$ of~\eqref{e.pde} satisfies
\begin{equation}\label{e.dissipation}
 \kappa\int_{\tin}^{\tin+1}\|\nabla\theta(t,\cdot)\|_{L^2(\T^2)}^2\dd t\ge c\,\bigl\|\thetain-(\thetain)_{\T^2}\bigr\|_{L^2(\T^2)}^2
\end{equation}
and, for every $t\ge\tin$,
\begin{equation}\label{e.decay}
 \bigl\|\theta(t,\cdot)-(\thetain)_{\T^2}\bigr\|_{L^2(\T^2)}\le2\exp\bigl(-c(t-\tin)\bigr)\bigl\|\thetain-(\thetain)_{\T^2}\bigr\|_{L^2(\T^2)}\,.
\end{equation}
\end{maintheorem}

In every unit of time, every solution loses a fixed fraction of its variance. This adds three things to the bound~\eqref{e.anomalous} of~\cite{AV}: the datum is any function in~$L^2(\T^2)$, the constant depends neither on the datum nor on the initial time, and the variance therefore decays exponentially. The exponent~$s$ does not occur in the theorem, because for every such~$q$ the conditions~\eqref{e.alpha} and~\eqref{e.q} hold if~$s$ is small enough.

The deduction from Theorem~\ref{t.A} is short, and of the velocity field it uses only that it is divergence free. The solution operator~$\mathcal S$ over a unit of time preserves positivity, constants and integrals. So~$\mathcal Sf(x)$ is the average of~$f$ against a probability density~$\mathcal S_x$. It is the density of the
position, a unit of time earlier, of a particle which the flow and molecular diffusion have brought to~$x$. By Theorem~\ref{t.A}, $\mathcal S_x$ is bounded in~$L^2(\T^2)$ and depends H\"older continuously on~$x$, uniformly in~$\kappa$. The densities of two nearby points therefore have half of their mass in common. The averages of~$f$ against two such densities can
be far apart only if~$f$ varies much under one of them, and this variation, integrated over~$x$, is exactly the variance that~$\mathcal S$ removes. It follows that
\begin{equation*}
 \|\mathcal Sf\|_{L^2(\T^2)}^2\le(1-2c)\,\|f\|_{L^2(\T^2)}^2\qquad\text{for every }f\in L^2(\T^2)\text{ of mean zero}\,.
\end{equation*}
In this sense, regularization implies dissipation. The bound for~$\mathcal S_x$ also says that the position of the particle remains random as $\kappa\to0$. This is known as spontaneous stochasticity; for its relation to anomalous dissipation, see~\cite{DrivasEyink17}.

\paragraph{Optimality.} Theorem~\ref{t.B} also shows that the exponent $\nf12(1-\alpha)$ in Theorem~\ref{t.A} is optimal. Suppose that, for some $s'>\nf12(1-\alpha)$, the solutions~$\theta^\kappa$ with a fixed smooth datum satisfied the bound of
Theorem~\ref{t.A} with~$s'$ in place of~$s$. By the commutator estimate of~\cite{CET}, they would not dissipate variance at positive times in the limit: for $\tin<t_1<t_2$,
\begin{equation*}
 \lim_{\kappa\to0,\ \kappa\in\Kset}\ \kappa\int_{t_1}^{t_2}\|\nabla\theta^\kappa(t,\cdot)\|_{L^2(\T^2)}^2\dd t=0\,;
\end{equation*}
see~\cite[Theorem~4]{DEIJ}. If the datum is not constant, the variance at a time~$t_1$ close to~$\tin$ is bounded
below uniformly in~$\kappa$, because the integral of~$\theta^\kappa(t_1,\cdot)$ against a fixed smooth function differs from that of the datum by at most a multiple of $t_1-\tin$. So~\eqref{e.dissipation}, from the time~$t_1$ on, gives a contradiction.

\paragraph{One velocity field.} For a fixed~$q$, neither the velocity field nor the number~$\Lambda_0$ of Theorem~\ref{t.A} depends on~$s$. By the last bound in~\eqref{e.q}, one velocity field therefore satisfies~\eqref{e.mainbound} for all $0<s<s_*$, where
\begin{equation}\label{e.sstar}
 s_*=\frac{1-q\alpha}{1+q}=1-\frac{\beta+\gamma}2<\frac{1-\alpha}2\,.
\end{equation}
The same velocity field does not satisfy it with an exponent $s'>s_*$ in place of~$s$. The bound fails for every datum which is not constant, and even in the mean square in time.

\begin{proposition}[The threshold of one velocity field]\label{p.sharp}
Let $q$, $\zeta$, $\Lambda$ and~$\b$ be as in Theorem~\ref{t.B}. Let $s_*<s'<1$, and let $\thetain\in L^2(\T^2)$ not be constant. There are $t_0\in(0,1)$, $c>0$ and $\bar\kappa>0$ such that, for every $\kappa\in\Kset$ with $\kappa\le\bar\kappa$ and every $\tin\in\R$, the weak solution~$\theta^\kappa$ of~\eqref{e.pde} satisfies
\begin{equation}\label{e.sharp}
 \int_{\tin+t_0}^{\tin+1}[\theta^\kappa(t,\cdot)]_{C^{0,s'}(\T^2)}^2\dd t\ge c\,\kappa^{-2(s'-s_*)/(\beta+\gamma)}\,.
\end{equation}
\end{proposition}

The reason is that the wavelengths of the construction are far apart. Let $\kappa\in\Kset_M$. The pulses of level~$M$ are weaker than molecular diffusion, and the dissipation takes place at wavelengths comparable to~$\eps_{M-1}$ or longer. By Theorem~\ref{t.B} it is of order one, so that the gradient of~$\theta^\kappa$ is of order~$\kappa^{-\nf12}$ in the mean square. The increments of~$\theta^\kappa$ over the distance~$\eps_{M-1}$ are therefore, in the mean square, of order
\begin{equation*}
 \eps_{M-1}\,\kappa^{-\nf12}\asymp\eps_{M-1}^{\,1-\frac{\beta+\gamma}2}=\eps_{M-1}^{\,s_*}\,.
\end{equation*}
The proof is in Subsection~\ref{ss.sharp}. In this construction, the velocity field must therefore be chosen depending on~$s$. We do not know whether~\eqref{e.mainbound} holds for $s=s_*$, nor whether some other velocity field satisfies it for all $s<\nf12(1-\alpha)$ at once.

\paragraph{Local regularity and vanishing diffusivity.} The regularity is a local property. We write~$D_r(x_0)$ for the open disk of radius~$r$ and center~$x_0$. A \emph{local weak solution} in an open set $Q\subset\R\times\R^2$ is a function on~$Q$ which is locally square integrable together with its spatial gradient and solves the equation in the sense of distributions.

\begin{maintheorem}[Local regularity]\label{t.C}
In the setting of Theorem~\ref{t.A}, let $\Lambda\ge\Lambda_0$ be an integer, $0<r<R\le\nf18$ and $t_0>0$. There exists $C(\alpha,s,q,\zeta,\Lambda,r,R,t_0)<\infty$ such that, for every $\kappa\in\Kset$, $\tin\in\R$, $T>t_0$,
$x_0\in\R^2$ and every local weak solution $\theta\in L^2(Q)$ of
\begin{equation*}
 \partial_t\theta+\b\cdot\nabla\theta-\kappa\Delta\theta=0\qquad\text{in }Q=(\tin,\tin+T)\times D_R(x_0)\,,
\end{equation*}
we have
\begin{equation*}
 \sup_{\tin+t_0\le t\le\tin+T}\|\theta(t,\cdot)\|_{C^{0,s}(D_r(x_0))}\le C\,\|\theta\|_{L^2(Q)}\,,
\end{equation*}
where $\theta(t,\cdot)$ is the limit of~$\theta(t',\cdot)$ in~$L^2(D_r(x_0))$ as $t'\uparrow t$, which exists.
\end{maintheorem}

Nothing is assumed on the lateral boundary of the cylinder. The velocity field carries the boundary values inside, but at a bounded speed. We therefore compare~$\theta$ with a periodic solution which starts only a short time before~$t$, from the values of~$\theta$ at this time, cut off near the boundary. The difference of the two solutions
reaches~$D_r(x_0)$ by diffusion alone, and there it is at most of size $\exp(-c/\kappa)$ in~$L^2$. For the periodic solution we have Theorem~\ref{t.A}.

With these bounds one can pass to the limit $\kappa\to0$. Let $\tin\in\R$, and let $\Kset'\subset\Kset$ be an infinite set with~$0$ as its only accumulation point. For $\kappa\in\Kset'$, let~$\theta^\kappa$ be the weak solution of~\eqref{e.pde} with a
datum~$\thetain^\kappa$, and suppose that
\begin{equation*}
 A_0=\sup_{\kappa\in\Kset'}\|\thetain^\kappa\|_{L^2(\T^2)}<\infty\,.
\end{equation*}

\Needspace{10\baselineskip}
\begin{maincorollary}[Vanishing diffusivity]\label{c.D}
In the setting of Theorem~\ref{t.A}, let $\Lambda\ge\Lambda_0$ be an integer.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every~$\theta^\kappa$ is continuous on $(\tin,\infty)\times\T^2$. There are an infinite $\Kset''\subset\Kset'$, a function $\theta_{\mathsf{in},*}\in L^2(\T^2)$ and a continuous function~$\theta_*$ on $(\tin,\infty)\times\T^2$ such
that, as $\kappa\to0$ in~$\Kset''$,
\begin{equation*}
 \thetain^\kappa\rightharpoonup\theta_{\mathsf{in},*}\ \text{ weakly in }L^2(\T^2)\qquad\text{and}\qquad\theta^\kappa\to\theta_*\ \text{ locally uniformly on }(\tin,\infty)\times\T^2\,.
\end{equation*}
The limit solves the transport equation in the sense of distributions, with the initial value~$\theta_{\mathsf{in},*}$:
\begin{equation*}
 \partial_t\theta_*+\nabla\cdot(\b\theta_*)=0\,,\qquad\theta_*(t,\cdot)\rightharpoonup\theta_{\mathsf{in},*}\ \text{ weakly in }L^2(\T^2)\text{ as }t\downarrow\tin\,.
\end{equation*}
For every $t_0>0$ there is $C(\alpha,s,q,\zeta,\Lambda,t_0)$ such that, for $t,t'\ge\tin+t_0$,
\begin{equation*}
 \|\theta_*(t,\cdot)\|_{C^{0,s}(\T^2)}\le CA_0\qquad\text{and}\qquad\|\theta_*(t,\cdot)-\theta_*(t',\cdot)\|_{L^\infty(\T^2)}\le CA_0\,|t-t'|^s\,.
\end{equation*}
For $\kappa\in\Kset'\cap\Kset_M$, let~$\widetilde\theta^\kappa$ be the weak solution with the datum~$\thetain^\kappa$ and with the velocity field of the first~$M$ levels in place of~$\b$. There is $C(\alpha,q,\zeta)$ such that
\begin{equation}\label{e.truncated}
 \|\theta^\kappa(t,\cdot)-\widetilde\theta^\kappa(t,\cdot)\|_{L^2(\T^2)}\le C\eps_M^{(q+2)\gamma}\,A_0\qquad\text{for every }t\ge\tin\,.
\end{equation}
\item Let $T>0$, $x_0\in\R^2$, $0<R\le\nf18$ and $Q=(\tin,\tin+T)\times D_R(x_0)$. Let~$\theta^\kappa$, $\kappa\in\Kset'$, now be local weak solutions in~$Q$ with norms in~$L^2(Q)$ bounded by a number~$A$. Then~$\theta^\kappa$ is
continuous on $(\tin,\tin+T]\times D_R(x_0)$, and there are an infinite $\Kset''\subset\Kset'$ and a continuous function~$\theta_*$ on this set such that
\begin{equation*}
 \theta^\kappa\to\theta_*\ \text{ uniformly on the compact subsets of }(\tin,\tin+T]\times D_R(x_0)\text{ as }\kappa\to0\text{ in }\Kset''\,.
\end{equation*}
The limit solves the transport equation in~$Q$. For $0<r<R$ and $0<t_0<T$, it satisfies the bound of Theorem~\ref{t.C} with~$A$ on the right side, and there is $C(\alpha,s,q,\zeta,\Lambda,r,R,t_0)$ such that, for $t,t'\in[\tin+t_0,\tin+T]$,
\begin{equation*}
 \|\theta_*(t,\cdot)-\theta_*(t',\cdot)\|_{L^\infty(D_r(x_0))}\le CA\,|t-t'|^s\,.
\end{equation*}
\end{enumerate}
\end{maincorollary}

As $\kappa\to0$, the level~$M$ tends to infinity, and the right side of~\eqref{e.truncated} tends to zero. The levels finer than~$M$ therefore have no influence on the limit. The limit~$\theta_*$ may depend on the subsequence. For the velocity field of~\cite{AV} with $\beta\ge\nf65$ and
certain smooth data, two sequences of permissible diffusivities give two different limits; see~\cite{AVerrata}, which corrects~\cite[Section~5.5]{AV}, and also~\cite{CCS22,HuysmansTiti25}. We do not study this question for
the velocity fields of the present paper.

Diffusion has disappeared from the equation of~$\theta_*$, but the dissipation has not. In part~(a), let~$t_1$ and~$t_2$ be times with $\tin<t_1<t_2$. The functions~$\theta^\kappa$ converge uniformly at both times. By the energy identity~\eqref{e.energy}, the variance that~$\theta_*$ loses between~$t_1$ and~$t_2$ is therefore the limit of
$2\kappa\int_{t_1}^{t_2}\|\nabla\theta^\kappa(t,\cdot)\|_{L^2(\T^2)}^2\dd t$ as $\kappa\to0$ in~$\Kset''$. If $t_2=t_1+1$, then by~\eqref{e.dissipation}, from the time~$t_1$ on, it is at least a fixed fraction of the variance of~$\theta_*(t_1,\cdot)$. So~$\theta_*$ is a continuous solution of the transport equation, with a divergence-free velocity field, which does not preserve its variance unless it is constant in space.
The variance is moreover a continuous function of time on~$(\tin,\infty)$, because~$\theta_*$ is continuous. No positive part of it is lost at a single time after~$\tin$.

\subsection{Why Theorem~\ref{t.A} is true}\label{ss.why}

\paragraph{Effective diffusivities.} Fix a diffusivity~$\kappa$ in~$\Kset_M$. An observer who resolves only the first~$m$ levels sees their velocity field and an effective diffusivity~$\kappa_m$, which contains the effect of the finer levels, with
\begin{equation*}
 \kappa=\kappa_M<\kappa_{M-1}<\dots<\kappa_1<\kappa_0\,.
\end{equation*}
The set~$\Kset_M$ is chosen so that the pulses of level~$M$ are just too weak to matter: $\kappa_{M-1}$ is still comparable with~$\kappa$. From level $M-1$ on, the pulses are stronger than the diffusion, and every level multiplies the diffusivity by a large factor. So~$\kappa_0$ is bounded below independently of~$\kappa$. This is the mechanism of anomalous dissipation in~\cite{AV}.
If~$q$ is close to one, $\kappa_m$ is close to $\eps_m^{1+\alpha}=\eps_m\cdot\eps_m^\alpha$, the product of the wavelength and the speed of the pulses. As $\alpha\to\nf13$, the exponent tends to~$\nf43$, as in Richardson's law~\cite{Richardson26}.

The levels are thus of three kinds. The quotient $\eps_m^\beta/\kappa_m$, the P\'eclet number of level~$m$, compares the transport by its pulses with diffusion over a wavelength. For $m<M$ it is large, and the pulses dominate. For $m=M$ it is small, but the quiet periods between groups of pulses are too short for diffusion alone to smooth the scalar at the wavelength~$\eps_{m-1}$ of the next coarser level. For $m>M$ it is small, and they are long enough; see~\eqref{e.peclet} and Subsection~\ref{ss.norms}.

\paragraph{The exponent.} The energy identity suggests which regularity one can expect. For a datum of norm one, it bounds the gradient of a solution of level~$m$ by a multiple of~$\kappa_m^{-\nf12}$, in the mean square over space and time. Suppose for a moment that this bound held at every point. Over the distance~$\eps_m$, the
solution would then vary by at most a multiple of
\begin{equation*}
 \eps_m\,\kappa_m^{-\nf12}\approx\eps_m^{\frac{1-\alpha}2}\,.
\end{equation*}
The exponent on the right is the limit as $q\to1$. This is the argument of Obukhov and Corrsin, applied to the solution of level~$m$ at its own wavelength: the dissipation $\kappa_m|\nabla\theta|^2$ is the flux of variance through the length~$\eps_m$. But the energy identity does not exclude that the gradient is much larger on a small set. To bound it at every point, we have to carry
regularity from one level to the next.

\paragraph{From the coarse levels to the fine ones.} For this purpose we read the levels in the opposite order. At a fixed coarse level the diffusivity is not small, and the solution is smooth. If~$Y$ is the solution at level $m-1$, then
\begin{equation*}
 \text{solution at level }m\ \approx\ Y+\bigl(\text{oscillations of wavelength }\eps_m\text{, of a size proportional to }|\nabla Y|\bigr)\,.
\end{equation*}
The pulses create these oscillations out of the gradient of~$Y$; see Figure~\ref{f.levels}. We measure a solution of level~$m$ by its norm in~$C^{0,s}$ plus $\eps_m^{1-s}$ times the supremum of its gradient, because the oscillations of the next level are proportional to the gradient. When we pass to level~$m$,
the separation of the wavelengths gains the factor $(\eps_m/\eps_{m-1})^{1-s}$, and the enhancement of the diffusivity loses the factor $(\kappa_{m-1}/\kappa_m)^{\nf12}$. By the last bound in~\eqref{e.q}, the product of the two is a positive power of~$\eps_{m-1}$; the computation is in Subsection~\ref{ss.toy.exponent}. So
\begin{equation*}
 \text{norm at level }m\ \le\ \bigl(1+C\eps_{m-1}^\eta\bigr)\cdot\text{norm at level }m-1\,,\qquad\eta>0\,,
\end{equation*}
up to a small multiple of the norm of the datum. The product of these factors over all levels is finite. If~$q$ decreases to one, the condition on~$s$ becomes $s<\nf12(1-\alpha)$, the same as in the heuristic argument.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,declare function={
  fa(\x)=0.95*sin(90*\x+20);
  da(\x)=0.95*1.5708*cos(90*\x+20);
  dda(\x)=-0.95*1.5708*1.5708*sin(90*\x+20);
  fb(\x)=fa(\x)+0.13*da(\x)*cos(720*\x);
  db(\x)=da(\x)+0.13*dda(\x)*cos(720*\x)-0.13*12.5664*da(\x)*sin(720*\x);
  fc(\x)=fb(\x)+0.03*db(\x)*cos(3600*\x);}]
\foreach \s/\l in {0/{level $m-1$},4.7/{level $m$},9.4/{level $m+1$}} {\draw[black!35] (\s,0) -- (\s+4,0); \node[below] at (\s+2,-1.15) {\l};}
\draw[semithick] plot[domain=0:4,samples=40,smooth] (\x,{fa(\x)});
\begin{scope}[shift={(4.7,0)}]\draw[semithick] plot[domain=0:4,samples=160,smooth] (\x,{fb(\x)});\end{scope}
\begin{scope}[shift={(9.4,0)}]\draw[thin] plot[domain=0:4,samples=400,smooth] (\x,{fc(\x)});\end{scope}
\end{tikzpicture}
\caption{The solution along a line, at three successive levels (schematic). Each level adds oscillations of its own wavelength, with an amplitude proportional to the gradient at the level before: they are small near the crests and largest on the steep flanks. The slopes grow from level to level, but the H\"older quotients of exponent~$s$ remain bounded.}
\label{f.levels}
\end{figure}

This is the mechanism of large-scale regularity in homogenization. A solution of an elliptic equation with periodic or random coefficients is regular at all lengths above that of the coefficients, or above a random length of this kind, with a bound that does not depend on the ratio of the lengths, because at each such length it is close to a solution of the homogenized equation, which is smooth~\cite{AL,AS,AKMbook,GNO20}. The argument is the one of Schauder's estimates. On each ball, the solution is compared with a solution of the homogenized equation. For the latter, the \emph{excess}, which is the normalized distance in~$L^2$ to the affine functions, is much smaller on a smaller ball. So the excess of the original solution decreases as well, up to the error of the comparison. For a H\"older bound with an exponent $s<1$, the mean-square oscillation, divided by the power~$s$ of the radius, plays the same role. In our case it is played by the norm of level~$m$ introduced above, and the comparison is made on the whole torus, once for every wavelength. Here the solutions of the homogenized equation have no bounds for their derivatives which are uniform in the level. It is the equation of level $m-1$, which still contains all the coarser levels, and it must be homogenized in its turn. This is the program proposed in~\cite{AV,AVecm}.

\paragraph{The coarse flow.} There is an obstacle which the classical theory does not have. Taylor's formula describes a shear flow in a fluid at rest, but the pulses of level~$m$ lie in the flow of the coarser levels, whose speed is of order one, much larger than their own. If the pulses stood still, this flow would in general sweep the scalar across a
wavelength in a time of order~$\eps_m$, long before diffusion crosses it, and most of the additional diffusion would be lost~\cite[Appendix~A]{AV}. This is why the pulses are carried along by the coarse flow. In coordinates that move with it, the coarse velocity disappears from the equation, and the pulse is a shear flow in a fluid at rest. The coordinates
are renewed after every \emph{block} of time, before the coarse flow has deformed them.

\paragraph{Two passes through the levels.} The proof passes through the levels twice; see Figure~\ref{f.induction}. The first pass goes forward in time, from the fine levels to the coarse ones. At each level we wait for a number of blocks, and we replace the solution by a solution of the next coarser equation, whose norm in~$L^2$ is larger by at most a factor close to one.
The waiting times have a finite sum. We stop at a coarse level which depends only on~$t_0$, and there the diffusivity itself makes the solution smooth. The second pass takes place at one fixed time. It reads the H\"older norm from the coarse levels to the fine ones, as above. The first pass is the one of~\cite{AV}, where it needs a regular
datum and gives information on the variance of the solution, not on its regularity. The second pass has no counterpart in~\cite{AV}. What is new in both is that they start from an arbitrary datum in~$L^2$: the regularity which the second pass carries to the fine levels is created in the first. Neither can do without the other. The first pass provides the coarse solutions, but it knows only their norms in~$L^2$. The second one bounds the oscillations, but it needs a smooth solution to start from.

Three ideas make this work for data in~$L^2$.

\emph{The pulses smooth the datum.} The comparison of two levels uses many derivatives of the coarse solution, and the datum has none. But within one block, the pulses and molecular diffusion turn every function in~$L^2$ into a function with as many derivatives as we need, at a length much greater than the size of the oscillations that the pulses create, up to a small remainder.
At certain times between two blocks there are no oscillations, and the solutions of the two levels can be compared directly. From such a time on, the smooth part follows the coarse equation, and the next blocks do the same to the remainder as the first one did to the datum. After a bounded number of blocks, whatever the level is, the remainder is negligible.

\emph{The errors stay in the operator.} The coarse equation is not exact. What homogenization neglects is smaller than the diffusion only by a small power of the wavelength, and this is too large to be treated as a force. We keep it in the equation as a perturbation, which is homogenized at the next step
together with the pulses. The perturbation does not grow from level to level. In one step, its size relative to the diffusion is multiplied by a constant, and a higher power of~$\eps_{m-1}$ is added. But a size~$\eps_m^\delta$ at level~$m$, with a small $\delta>0$, is about~$\eps_{m-1}^{q\delta}$. This is smaller than~$\eps_{m-1}^\delta$ by a power of~$\eps_{m-1}$, and this power absorbs the constant.

\emph{One theorem treats all levels.} The levels finer than~$M$ are weak compared with molecular diffusion. Their effect on the solution is small in~$L^2$, but this says nothing about the H\"older norm, and they cannot simply be discarded. The same comparison holds for
them, and it is simpler. We therefore start at an arbitrary level, prove a bound that does not depend on it, and let it tend to infinity.

\subsection{Earlier work}\label{ss.background}

\paragraph{Anomalous dissipation.} If~$\b$ is Lipschitz in space, the dissipation in~\eqref{e.energy} tends to zero with~$\kappa$~\cite[Section~1.1]{AV}. The failure of this limit for rough velocity fields was first discussed by Obukhov~\cite{Obukhov}, and it has strong experimental and
numerical support~\cite{shraiman,Warhaft,DSY}. It is proved for the white-in-time model of Kraichnan~\cite{K1,Bernard}, with a quantitative proof in~\cite{Rowan24}, and for several deterministic velocity fields. Those of~\cite{DEIJ,CCS22,ElgindiLiss24} rely on
alternating shear flows or on mixing, up to a singular time at which the dissipation takes place; see~\cite[Section~1.2.2]{ElgindiLiss24} and~\cite[Remark~2.1]{HessChildsRowan25a}. Those
of~\cite{HessChildsRowan25a,HessChildsRowan25b} dissipate at countably many times. In~\cite{AV}, infinitely many levels are active at almost every time.

The constants in the lower bounds~\eqref{e.anomalous} of~\cite{AV,BSW23,BSW26} depend on the datum, through the ratio of its $L^2$ norm to a Sobolev seminorm of positive order. The constant of Theorem~\ref{t.B} does not. Another deterministic velocity field whose dissipation is uniform in the datum was constructed by Hess-Childs and Rowan. They proved that the whole variance is dissipated in the limit: on a torus with side lengths~$1$ and~$\sqrt2$, for data of mean zero at time~$0$ and for every $\kappa>0$,
\begin{equation*}
 \|\theta^\kappa(1,\cdot)\|_{L^2}\le C\kappa^c\,\|\thetain\|_{L^2}\,,
\end{equation*}
with constants independent of the datum~\cite[Corollary~1.3]{HessChildsRowan25a}. For the periodic extension in time of a related field, the $L^2$ norm decays exponentially after the time one, at a rate that grows like~$\log\kappa^{-1}$, for all $\kappa\in(0,1)$~\cite[Corollary~1.2]{HessChildsRowan25b}. These results are stronger than Theorem~\ref{t.B} in that they are not restricted to a set
like~$\Kset$ and give the whole variance. Theorem~\ref{t.B} holds from every initial time, and for every limit of solutions as $\kappa\to0$ the variance is a continuous function of time after the initial time, whereas in these examples it is lost at countably many times. For white-in-time velocity fields, dissipation in expectation, uniform in the datum, is proved in~\cite{Rowan24,Rowan25}.

Autonomous examples were found in~\cite{JohanssonSorella26a,JohanssonSorella26b}; see also~\cite{BagnaraBoutrosDeLellisMayboroda26}. The proof in~\cite{JohanssonSorella26b} uses the relation between spontaneous stochasticity and dissipation which was established in~\cite{DrivasEyink17}. Related constructions exist for forced fluid
equations~\cite{BrueDeLellis22,BCCDLS22,Cheskidov24,HofmanovaPappaletteraZhuZhu24}. In~\cite{BSW23}, the homogenization of~\cite{AV} is combined with the methods of convex integration from the proof of Onsager's conjecture~\cite{Isett18,BDLSV19}. The velocity field is a weak solution of the incompressible Euler equations without force on the three-dimensional torus, with any prescribed H\"older exponent below~$\nf13$, and the dissipation is anomalous for every nonzero datum of mean zero in~$H^1$~\cite[Theorem~1.1]{BSW23}.

\paragraph{Regularity.} Colombo, Crippa and Sorella~\cite[Theorem~A]{CCS22} obtained uniform H\"older bounds together with anomalous dissipation for all exponents below the Obukhov--Corrsin exponent, for a particular smooth datum. For every smooth datum of mean zero, such bounds were proved by Elgindi and Liss~\cite[Theorem~2]{ElgindiLiss24}. Both
bounds hold for all $\kappa\in[0,1]$, and they are square integrable in time. Theorem~\ref{t.A} is restricted to $\kappa\in\Kset$, but it bounds the solution at every positive time and for every datum in~$L^2(\T^2)$.

Burczak, Sz\'ekelyhidi and Wu~\cite{BSW26} proved a uniform H\"older bound for smooth data. Given $s<\nf12(1-\alpha)$ with $\alpha<\nf13$, they construct a velocity field with exponent~$\alpha$ such that, for $s'>s$ and along a
sequence of diffusivities tending to zero, the solutions with data of mean zero at time~$0$ satisfy
\begin{equation*}
 \|\theta\|_{L^\infty([0,1];C^{0,s}(\T^2))}\le C\,\|\thetain\|_{H^{1+s'}(\T^2)}\,,
\end{equation*}
with~$C$ independent of the datum and of the diffusivity along the sequence~\cite[Theorem~1.1]{BSW26}. In the same theorem they prove anomalous dissipation for data of mean zero in~$H^r(\T^2)$ with $r>\nf12(1+\alpha)$, a class which is larger than~$H^1(\T^2)$. Their velocity field is built essentially as in~\cite{AV,BSW23}. For smooth data, their bound is the uniform regularity below the Obukhov--Corrsin exponent which was sought in~\cite[Section~1.3]{AV}.

They write in~\cite[Section~1.2.1]{BSW26} that they ``do not follow the `large scale regularity' approach suggested'' in~\cite{AV}. In~\cite[Section~1.3]{BSW26} they discuss a ``naive approach to regularity'' and two difficulties which it meets. The second is that at the larger scales the transport by the velocity field is of order one, while the diffusivity tends to zero. They write that this ``seems to be a fundamental feature of our setup, prohibiting the use of `large-scale regularity' techniques''. Their proof transfers regularity from the coarser equations to the finer ones, which is the mechanism described in~\cite[Section~4.1]{AVecm}. It does so by correctors of high order and estimates for systems of forced equations~\cite[Theorems~6.10 and~7.2]{BSW26}, separately for the Littlewood--Paley pieces of the datum~\cite[Section~8.3]{BSW26}. The proof of Theorem~\ref{t.A} carries out the program of large-scale regularity proposed in~\cite{AV,AVecm}. In this proof, the transport of order one disappears in the coordinates that move with the coarse flow, as explained in Subsection~\ref{ss.why}.

The two bounds are also of different kinds. The bound of~\cite{BSW26} holds up to the initial time, for data which are H\"older continuous to begin with. It says that regularity persists. The interior regularization announced in~\cite[Section~1.3]{AV} assumes no regularity of the datum at all, and Theorem~\ref{t.A} proves it for every $s<\nf12(1-\alpha)$, with a velocity field that depends on~$s$. It says that regularity is created, and this is what makes the dissipation in Theorem~\ref{t.B} uniform over all data, which a bound for regular data cannot give.

For data in~$L^2$ and another deterministic velocity field, a gain of a positive number of Sobolev derivatives, in~$L^2$ in time on the interval~$[0,1]$ and for all $\kappa\in(0,1)$, is proved in~\cite[Theorem~1.5]{HessChildsRowan25b}. In Kraichnan's model, the velocity is white in time. This changes the scaling, and the threshold is $1-\alpha$ instead
of $\nf12(1-\alpha)$~\cite[Remark~1.4]{Rowan25}. Sobolev bounds in expectation are proved in~\cite{GaleatiGrottoMaurelli26,Rowan25} and, at each positive time and for every datum in~$L^2$, in~\cite[Theorem~1.3]{DrivasGaleatiPappalettera25}. In~\cite{Rowan25} they give bounds for the spectrum of the scalar in equilibrium. For an elliptic equation with a self-similar random incompressible velocity field, in a perturbative regime, iterated homogenization gives H\"older bounds that are uniform in the molecular diffusivity, with a random constant which is determined by a minimal scale~\cite[Theorem~C]{ArmstrongBouRabeeKuusi26}. For nonlinear models, see~\cite{CheskidovZaya16,Drivas22}.

\subsection{Formalization and the use of artificial intelligence}\label{ss.formal}

Theorems~\ref{t.A}, \ref{t.B} and~\ref{t.C}, Corollary~\ref{c.D} and Proposition~\ref{p.sharp} are proved in the Lean~4 proof assistant, and so are all the numbered results on which they rest. The formal proof is in the repository
\begin{center}
\url{https://github.com/scottnarmstrong/AVAnomalousRegularization}\,.
\end{center}
It uses Lean~v4.35.0-rc2 and the library Mathlib, at a version fixed there, and nothing else. A table in the repository gives the formal statement of every numbered result, and a list describes the places where the formal proof differs from the one given here. The statements of the main results are also written out in one file which uses nothing from the rest of the formalization, so that a reader can check what is proved without reading the proofs. In particular, the formalization contains proofs of the two results of~\cite{AV} that are used in Section~\ref{s.field} and of the parabolic regularity theory that the paper
only cites. It has no unproved assumptions and uses only the three standard axioms of Lean. Not formalized are the heuristic arguments, the comparisons with the literature, and what is stated outside the numbered results: in particular the
rate~\eqref{e.timedependence}, the argument for the optimality of the exponent $\nf12(1-\alpha)$ by the commutator estimate, and the loss of variance of the limit~$\theta_*$.

The main ideas of this work were developed by the authors several years ago. In~\cite[Section~1.3]{AV}, we announced the H\"older bound at positive times for every datum in~$L^2(\T^2)$, and the anomalous dissipation, uniform in the datum, which follows from it. In~\cite[Section~4.1]{AVecm}, we described the strategy, an induction down the scales in which the regularity of the solution at one level is passed to the next finer one, and the exponential decay as a further consequence. The outline of a first, much longer proof is also due to the authors, and its details were worked out together with AI agents. The shorter proof given here was found by AI agents, which searched for simplifications of the first one under the direction of the authors. The text was written and reviewed by AI agents, also under
the direction of the authors. The Lean code was written by Claude Opus~5.6 and Claude Sonnet~5.6. The formal statements were compared with the paper by other AI agents, of the Claude and GPT families, and those of the main theorems were approved by the first author.

\subsection{Organization of the paper}

Part~I can be read by itself. In Part~II, Sections~\ref{s.flows}--\ref{s.onelevel} prove the theorem about one level, and Sections~\ref{s.alllevels} and~\ref{s.results} complete the proofs of the main results. The heart of the proof is in Sections~\ref{s.toy} and~\ref{s.levels}, in Subsections~\ref{ss.extension} and~\ref{ss.example}, and in the first two subsections of Section~\ref{s.onelevel}. An index of
notation is at the end.

We write~$C$ and~$c$ for positive constants, and $C(p)$ for a constant that depends on~$p$ only. We write $a\asymp b$ if $C^{-1}b\le a\le Cb$.
\section{The velocity field}\label{s.field}

A pulse has to last longer than diffusion needs to cross its wavelength, so that it acts as additional diffusion. A block has to end before the coarser levels, which carry the pulses along, have deformed them. This section gives the wavelengths, the velocity field and the effective diffusivities for which this is true. The construction is that of~\cite[Section~2]{AV}, except that the parameter~$q$ is free. We cite~\cite{AV} in its arXiv version 2305.05048v3.

We use two results of~\cite{AV}: the bounds for the velocity field in~\cite[Proposition~2.2, (2.62) and~(2.72)]{AV}, and the formula for one step in the recursion of the diffusivities~\cite[Lemma~3.3]{AV}, whose short proof we repeat. The errata~\cite{AVerrata} change neither of them, except for numerical constants. They
correct the definition~\cite[(2.17)]{AV} of the block of a pulse, and Subsection~\ref{ss.pulses} uses the corrected definition.

\subsection{Scales}\label{ss.scales}

Besides $\beta=1+\alpha$ and $\gamma=(q-1)\beta/(q+1)$ we use the exponent
\begin{equation}\label{e.exponents}
 \delta=\frac14\Bigl(q-1-\bigl(q+\tfrac12\bigr)\gamma\Bigr)=\frac{(q-1)(1-\alpha-2\alpha q)}{8(q+1)}\,.
\end{equation}
It is positive if and only if $q<\nf{(1-\alpha)}{(2\alpha)}$, and it separates the time scales of a level. With $\eps_0=1$, the wavelength of level $m\ge1$ and its three times are
\begin{equation}\label{e.scales}
\begin{gathered}
 \eps_m=\bigl\lceil\Lambda^{q^m/(q-1)}\bigr\rceil^{-1}\,,\qquad h_m=2^{-25}\bigl\lceil\eps_{m-1}^{-(2-\beta+2\delta)}\bigr\rceil^{-1}\,,\\
 \tau_m'=\frac{h_m}{4\lceil\eps_{m-1}^{-\delta}\rceil+1}\,,\qquad \tau_m=\frac{h_m}{(4\lceil\eps_{m-1}^{-\delta}\rceil+1)^2}\,.
\end{gathered}
\end{equation}
Thus $\eps_m\asymp\eps_{m-1}^q$ for $m\ge2$, and $\eps_m\le\Lambda^{-1}\eps_{m-1}$ for $m\ge1$. The times are, up to constants,
\begin{equation}\label{e.times}
 h_m\asymp\eps_{m-1}^{2-\beta+2\delta}\,,\qquad\tau_m'\asymp\eps_{m-1}^{2-\beta+3\delta}\,,\qquad\tau_m\asymp\eps_{m-1}^{2-\beta+4\delta}\,.
\end{equation}

These times are to be compared with $\eps_{m-1}^{2-\beta}$, the time scale of level $m-1$: a flow of speed $\eps_{m-1}^{\beta-1}$ and wavelength~$\eps_{m-1}$ has gradients of size~$\eps_{m-1}^{\beta-2}$. The longest of the three
times,~$h_m$, is the length of a \emph{block}. It is shorter than the time scale of level $m-1$ by a small power, so that the coarse flow barely deforms anything of size~$\eps_{m-1}$ during a block. The shortest,~$\tau_m$, is the length of
a \emph{slot}. A pulse lasts a little longer than a slot, and the next slot is empty. The third,~$\tau_m'$, is the length of a \emph{quiet margin}, a time without pulses at each end of a block. The factor~$2^{-25}$ makes the deformation small also at the first level.

\paragraph{The condition $\alpha<\nf13$.} Two times must be far apart at every level. The coarse flow deforms the pulses of level~$m$ in the time~$\eps_{m-1}^{2-\beta}$. Taylor's formula applies to them only if diffusion crosses a wavelength much faster, in the time~$\eps_m^2/\kappa_m$. With the power law
$\kappa_m\asymp\eps_m^{\beta+\gamma}$ of Subsection~\ref{ss.diffusivities}, the quotient of the second time by the first is comparable with
\begin{equation*}
 \eps_{m-1}^{q(2-\beta-\gamma)-(2-\beta)}=\eps_{m-1}^{8\delta}\,.
\end{equation*}
It is small if and only if $\delta>0$. A number $q>1$ with this property exists if and only if $\alpha<\nf13$. The three times in~\eqref{e.times} are placed between the two, at the exponents $4\delta$, $3\delta$ and~$2\delta$.

\subsection{The pulses of one level}\label{ss.pulses}

The blocks of level~$m$ are the intervals $[(l-\nf12)h_m,(l+\nf12)h_m]$, $l\in\Z$. Slot $k\in\Z$ is the interval of length~$\tau_m$ centered at~$k\tau_m$. Since~$h_m/\tau_m$ is an odd integer, every slot lies in exactly one block, and we
write~$t_{m,k}$ for the center of this block.

Only the odd slots carry a pulse. Pulse~$k$ flows in the direction~$e_{(k)}$ and varies in the direction~$e_{(k)}^\perp$, where
\begin{equation}\label{e.directions}
 (e_{(k)},e_{(k)}^\perp)=(e_2,e_1)\quad\text{for }k\in4\Z+1\,,\qquad (e_{(k)},e_{(k)}^\perp)=(-e_1,e_2)\quad\text{for }k\in4\Z+3\,.
\end{equation}
It is a shear flow of wavelength~$\eps_m$ which is switched on and off by a cutoff function~$\zeta_{m,k}$ of time. Before the coarse flow acts on it, its velocity is
\begin{equation}\label{e.pulse}
 2\pi\eps_m^{\beta-1}\,\zeta_{m,k}(t)\cos\Bigl(\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot y\Bigr)\,e_{(k)}\,.
\end{equation}
The cutoff is a translate of~$\zeta$, rescaled to the slot, times two factors which keep the quiet margins empty:
\begin{equation}\label{e.cutoff}
 \zeta_{m,k}(t)=\mathsf H\Bigl(\frac{t-t_{m,k}+\frac12h_m}{\tau_m'}-1\Bigr)\,\mathsf H\Bigl(\frac{t_{m,k}+\frac12h_m-t}{\tau_m'}-1\Bigr)\,\zeta\Bigl(\frac{t-k\tau_m}{\tau_m}\Bigr).
\end{equation}
Here~$\mathsf H$ is a fixed smooth nondecreasing function, equal to zero on $(-\infty,0]$ and to one on $[1,\infty)$. Neighboring pulses do not overlap, because~$\zeta$ vanishes outside $(-\nf23,\nf23)$ and the slots between them are empty.
Figure~\ref{f.block} shows a block and the two kinds of pulses.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[black!10] (0,0) rectangle (1.0,1.15);
\fill[black!10] (12.0,0) rectangle (13.0,1.15);
\draw[-{Stealth[length=2mm]}] (-0.3,0) -- (13.8,0) node[right] {$t$};
\draw (0,-0.1) -- (0,1.15); \draw (13,-0.1) -- (13,1.15);
\node[below] at (0,-0.1) {$(l-\nf12)h_m$};
\node[below] at (13,-0.1) {$(l+\nf12)h_m$};
\foreach \x/\h/\d in {1.5/0.5/1,2.5/0.85/3,3.5/0.85/1,4.5/0.85/3,5.5/0.85/1,6.5/0.85/3,7.5/0.85/1,8.5/0.85/3,9.5/0.85/1,10.5/0.85/3,11.5/0.5/1} {
 \draw[thick] (\x-0.33,0) .. controls (\x-0.12,0) and (\x-0.16,\h) .. (\x,\h) .. controls (\x+0.16,\h) and (\x+0.12,0) .. (\x+0.33,0);
 \ifnum\d=1 \draw[-{Stealth[length=1.4mm]}] (\x,\h+0.08) -- (\x,\h+0.4); \else \draw[-{Stealth[length=1.4mm]}] (\x+0.17,\h+0.22) -- (\x-0.17,\h+0.22); \fi}
\draw[decorate,decoration={brace,amplitude=3pt}] (0,1.22) -- (1.0,1.22) node[midway,above=3pt] {$\tau'_m$};
\draw[decorate,decoration={brace,amplitude=3pt}] (12.0,1.22) -- (13.0,1.22) node[midway,above=3pt] {$\tau'_m$};
\draw[decorate,decoration={brace,amplitude=3pt,mirror}] (5.5,-0.12) -- (6.5,-0.12) node[midway,below=3pt] {$2\tau_m$};
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
 \draw (0,0) rectangle (3.6,2.2);
 \draw[black!40] (0,1.1) -- (3.6,1.1);
 \draw[thin] plot[domain=0:3.6,samples=60,smooth] (\x,{1.1+0.8*cos(200*\x)});
 \foreach \i in {0,...,18} {\pgfmathsetmacro\px{\i*0.2}\pgfmathsetmacro\v{0.8*cos(200*\px)}
  \pgfmathparse{abs(\v)>0.15 ? 1 : 0}\ifnum\pgfmathresult=1 \draw[-{Stealth[length=1.1mm]}] (\px,1.1) -- (\px,1.1+\v);\fi}
 \draw[<->] (0,-0.18) -- (1.8,-0.18) node[midway,below] {$\eps_m$};
 \node[above] at (1.8,2.2) {pulse $k\in4\Z+1$};
\end{scope}
\begin{scope}[shift={(6.4,0)}]
 \draw (0,0) rectangle (3.6,2.2);
 \draw[black!40] (1.8,0) -- (1.8,2.2);
 \draw[thin] plot[domain=0:2.2,samples=60,smooth] ({1.8-1.3*cos(327.27*\x)},\x);
 \foreach \i in {0,...,16} {\pgfmathsetmacro\py{\i*0.1375}\pgfmathsetmacro\v{-1.3*cos(327.27*\py)}
  \pgfmathparse{abs(\v)>0.15 ? 1 : 0}\ifnum\pgfmathresult=1 \draw[-{Stealth[length=1.1mm]}] (1.8,\py) -- (1.8+\v,\py);\fi}
 \draw[<->] (3.78,0) -- (3.78,1.1) node[midway,right] {$\eps_m$};
 \node[above] at (1.8,2.2) {pulse $k\in4\Z+3$};
\end{scope}
\end{tikzpicture}

\caption{Above: the cutoffs~$\zeta_{m,k}$ of the pulses of one block of level~$m$, as functions of time, with the direction~$e_{(k)}$ of each pulse; the quiet margins are shaded. Below: the velocity~\eqref{e.pulse} of a pulse of either kind, as a
function of~$y$. The drawing is not to scale: a block contains about $16\,\eps_{m-1}^{-2\delta}$ slots.}
\label{f.block}
\end{figure}

\subsection{The recursion}\label{ss.recursion}

The velocity field is built from the coarse levels to the fine ones. We write $\nabla^\perp=(-\partial_2,\partial_1)$, and $(\nabla f)_{ij}=\partial_jf_i$ for a vector field~$f$. Let $\phi_0=0$, and let $\b_m=\nabla^\perp\phi_m$ for each stream function~$\phi_m$ defined below. We denote
by~$X_m(t,x,t')$ the position at time~$t$ of the trajectory of~$\b_m$ which passes through~$x$ at time~$t'$. Then, for $m\ge1$,
\begin{equation}\label{e.stream}
 \phi_m(t,x)=\phi_{m-1}(t,x)+\eps_m^\beta\sum_{k\in2\Z+1}\zeta_{m,k}(t)\sin\Bigl(\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot X_{m-1}(t_{m,k},x,t)\Bigr).
\end{equation}

The sine is not evaluated at~$x$, but at the point where the coarse flow through~$x$ was, or will be, at the center of the block. Hence the pulses are carried along by the coarse flow. In the coordinates $y=X_{m-1}(t_{m,k},x,t)$, which move with
it, the pulse is exactly the shear flow~\eqref{e.pulse}. The coordinates are renewed at the end of every block, during the quiet margins, before the coarse flow has deformed them.

By~\cite[Proposition~2.2]{AV}, the functions~$\phi_m$ converge to a stream function~$\phi$. We let $\b=\nabla^\perp\phi$. All these functions are $\Z^2$-periodic in space. They are also $1$-periodic in time, because $1/h_m$ is an integer multiple of four, and a translation of time by~$4h_m$ maps every pulse of level~$m$ to a pulse with the same direction. There is $C(\alpha,q,\zeta)$ such that
\begin{equation}\label{e.tail}
 \|\phi-\phi_m\|_{L^\infty}\le C\eps_{m+1}^\beta\quad(m\ge0)\,,\qquad\|\b\|_{L^\infty}\le C\,.
\end{equation}
The velocity field~$\b$ is H\"older continuous with exponent~$\alpha$, jointly in time and space, by Lemma~\ref{l.holder}.

\paragraph{The parameter~$q$.} The bound $q<\nf32$ in~\eqref{e.q} is a convenience: it limits the powers of~$\eps_{m-1}^{-1}$ that are lost in Sections~\ref{s.comparison} and~\ref{s.onelevel}. In~\cite{AV}, $q$ is the midpoint of the interval $1<q<\nf{(1-\alpha)}{(2\alpha)}$; see~\cite[(2.2) and~(2.4)]{AV}. This value is less than~$\nf32$, as in~\eqref{e.q}, if and only if $\alpha>\nf15$. The proofs in~\cite[Section~2]{AV} use the inequalities $\Lambda\ge128$ and
$1<\beta<\nf43$ and the length of a block, all of which are the same here. The value of~$q$ is used once, in the bounds for the time derivatives of~$\phi_m$ and~$\b_m$. They require that~$\eps_{m-1}^{q-(2-\beta+4\delta)}$ is bounded, and
by~\eqref{e.exponents} this holds for every~$q$ in~\eqref{e.q}:
\begin{equation*}
 q-(2-\beta+4\delta)=\alpha+\bigl(q+\tfrac12\bigr)\gamma>0\,.
\end{equation*}

\subsection{Effective diffusivities}\label{ss.diffusivities}

We first consider a pulse which is never switched off, and a scalar with diffusivity~$\kappa_m$ whose mean gradient is a constant vector~$p$. The stationary solution is $p\cdot y+\chi$, with a periodic function~$\chi$ in which diffusion across the
flow balances transport:
\begin{equation*}
 \kappa_m\Delta\chi=2\pi\eps_m^{\beta-1}\cos\Bigl(\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot y\Bigr)\,e_{(k)}\cdot p\,,\qquad\chi=-\frac{\eps_m^{\beta+1}}{2\pi\kappa_m}\cos\Bigl(\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot y\Bigr)\,e_{(k)}\cdot p\,.
\end{equation*}
The flow transports~$\chi$ in the direction~$e_{(k)}$, and the average of this transport is again proportional to the gradient~$p$. On average, the pulse therefore acts as an additional diffusivity in the direction~$e_{(k)}$. The mean flux, which
is~$-\kappa_mp$ without the pulse, is
\begin{equation}\label{e.taylor}
 -\Bigl(\kappa_mI+\frac{\eps_m^{2\beta}}{2\kappa_m}\,e_{(k)}\otimes e_{(k)}\Bigr)p\,.
\end{equation}
This is Taylor's formula~\cite{Taylor53}; see also~\cite{FannjiangPapanicolaou94,MajdaKramer99}. The enhancement is inversely proportional to~$\kappa_m$: the slower the diffusion across the flow, the longer a particle stays on one streamline, and the further the flow carries it.

A real pulse lasts for a finite time. The function~$\chi$ then remembers the pulse over the time~$\eps_m^2/\kappa_m$ of diffusion across a wavelength, and the matrix in~\eqref{e.taylor} depends on time. We define it together with its average, which is the diffusivity of
the next coarser level.

\textbf{From here on, the level $M\ge1$ and the diffusivity $\kappa\in\Kset_M$ are fixed.} For $m\ge M$ let $\kappa_m=\kappa$. For $m=M,M-1,\dots,1$, in this order, let
\begin{equation}\label{e.J}
\begin{gathered}
 \J_m(t)=\kappa_mI+2\pi^2\eps_m^{2\beta-2}\sum_{k\in2\Z+1}\zeta_{m,k}(t)\Bigl(\int_{-\infty}^te^{-4\pi^2\kappa_m(t-t')/\eps_m^2}\,\zeta_{m,k}(t')\dd t'\Bigr)e_{(k)}\otimes e_{(k)}\,,\\
 \kappa_{m-1}=\frac12\;\fint_0^{4h_m}\tr\J_m(t)\dd t\,.
\end{gathered}
\end{equation}
For a pulse which is never switched off, the integral is $\nf{\eps_m^2}{(4\pi^2\kappa_m)}$ and~$\J_m$ is the matrix in~\eqref{e.taylor}. A translation of time by~$2h_m$ changes the number of every slot by two modulo four, since $h_m/\tau_m\in4\Z+1$. It exchanges the two kinds of pulses, and so the average of~$\J_m$ over four
blocks is a multiple of the identity. A pulse lasts much longer than the memory of~$\chi$, and each direction is served by a quarter of the slots. The average of~\eqref{e.taylor} therefore gives, up to a relative error
which is a power of~$\eps_{m-1}$,
\begin{equation}\label{e.enhancement}
 \kappa_{m-1}\approx\kappa_m+\frac9{80}\,\frac{\eps_m^{2\beta}}{\kappa_m}\,,\qquad\frac9{80}=\frac12\cdot\frac14\int_\R\zeta(t)^2\dd t\,.
\end{equation}
The value~$\nf9{10}$ of the integral in~\eqref{e.zeta} only fixes this constant.

This recursion explains the exponent~$\gamma$ and the set~$\Kset$ in~\eqref{e.bands}. A power law $\kappa_m\asymp\eps_m^{\beta+\gamma}$ passes from level~$m$ to level $m-1$ only for one exponent, the solution of $q(\beta-\gamma)=\beta+\gamma$:
\begin{equation*}
 \kappa_{m-1}\asymp\frac{\eps_m^{2\beta}}{\kappa_m}\asymp\eps_m^{\beta-\gamma}\asymp\eps_{m-1}^{q(\beta-\gamma)}=\eps_{m-1}^{\beta+\gamma}\,.
\end{equation*}
The recursion is started at the coarsest level~$M$ whose pulses are weaker than molecular diffusion, and this power law has to hold from the start. At this level the enhancement is at most a multiple of~$\kappa$, and so $\kappa_{M-1}\asymp\kappa$ must be of
order~$\eps_{M-1}^{\beta+\gamma}\asymp\eps_M^{\beta-\gamma}$. This is the condition $\kappa\in\Kset_M$. For other diffusivities, a deviation from the power law persists at all coarser levels; see~\cite[Section~3.3]{AV} for this
instability.

The quotient $\eps_m^\beta/\kappa_m$ is the P\'eclet number of level~$m$. It compares the transport by the pulses with diffusion at the length~$\eps_m$, and it separates the levels into two kinds: by Proposition~\ref{p.scales},
\begin{equation}\label{e.peclet}
 \frac{\eps_m^\beta}{\kappa_m}\asymp\eps_m^{-\gamma}\quad(1\le m<M)\,,\qquad \frac{\eps_M^\beta}{\kappa}\le2\eps_M^{\gamma}\,,\qquad \frac{\eps_m^\beta}\kappa\le C\eps_{m-1}^{(q+2)\gamma}\quad(m>M)\,.
\end{equation}
At the levels coarser than~$M$ the pulses dominate, and~$\kappa_{m-1}$ is much larger than~$\kappa_m$. At level~$M$ and at the finer levels, diffusion dominates.

\paragraph{The levels finer than~$M$.} At these levels we do not count the small enhancement as a diffusivity. For $m>M$ we let $\J_m=\kappa I$, in agreement with $\kappa_{m-1}=\kappa_m=\kappa$. The enhancement will be part of the
perturbation that is introduced in Section~\ref{s.levels}.
\section{The proof in a toy picture}\label{s.toy}

In coordinates which move with the coarser levels, one level of the velocity field is a shear flow that is switched on and off. On this model we explain the whole proof. The section is heuristic, except for the definitions of~$\Gamma_m$, of the anchors and of~$\mu$, and for the relations~\eqref{e.balance} and~\eqref{e.muheur}. We fix a level~$m$ with $2\le m<M$. The sizes of all the lengths and times that occur
are collected in Table~\ref{t.sizes}.

\subsection{One level in moving coordinates}\label{ss.toy.level}

Suppose that the levels finer than~$m$ have been replaced by their effective diffusivity~$\kappa_m$. To a first approximation, the scalar then solves
\begin{equation*}
 \partial_tU+\b_m\cdot\nabla U-\kappa_m\Delta U=0\,.
\end{equation*}
We want to compare~$U$ with a solution~$Y$ of the same equation at level $m-1$. On one block we use the coordinates that move with the coarse flow: the point~$y$ is the position, at the center of the block, of the particle which is at~$x$ at
time~$t$. In these coordinates the coarse velocity field~$\b_{m-1}$ disappears. The Laplacian becomes $\nabla\cdot(\K\nabla)$ for a matrix field~$\K$ which depends on the deformation by the coarse flow. The deformation is small, because
its rate is at most~$C\eps_{m-1}^{\beta-2}$ and the block is short, by~\eqref{e.times}:
\begin{equation*}
 |\K-I|\le C\eps_{m-1}^{\beta-2}h_m\le C\eps_{m-1}^{2\delta}\,.
\end{equation*}
The model neglects this difference. During pulse~$k$, what remains is a shear flow which is switched on and off,
\begin{equation}\label{e.toy}
 \partial_tu+2\pi\eps_m^{\beta-1}\zeta_{m,k}(t)\cos(2\pi z)\,e_{(k)}\cdot\nabla u=\kappa_m\Delta u\,,\qquad z=\frac{e_{(k)}^\perp\cdot y}{\eps_m}\,.
\end{equation}

\subsection{Taylor's dispersion, and an exponential}\label{ss.toy.taylor}

Let~$Y$ be a function which varies slowly over the distance~$\eps_m$. The pulse displaces its values along~$e_{(k)}$, by different amounts on different streamlines, and~$\kappa_m$ smooths the differences. As in Subsection~\ref{ss.diffusivities}, the
balance of the two gives the approximate solution $Y+\chi\,e_{(k)}\cdot\nabla Y$ of~\eqref{e.toy}, now with a function~$\chi$ that depends on time:
\begin{equation}\label{e.corrector}
 \chi=-2\pi\eps_m^{\beta-1}\Bigl(\int_{-\infty}^te^{-4\pi^2\kappa_m(t-t')/\eps_m^2}\,\zeta_{m,k}(t')\dd t'\Bigr)\cos(2\pi z)\,.
\end{equation}
This is the first corrector. Up to a constant factor, its size is~$\eps_m$ times the P\'eclet number of level~$m$. This number is large, by~\eqref{e.peclet}, and its square is comparable with $\kappa_{m-1}/\kappa_m$, by~\eqref{e.enhancement}. The
size of the first corrector is therefore the length
\begin{equation*}
 \ebar_m=\eps_m\Bigl(\frac{\kappa_{m-1}}{\kappa_m}\Bigr)^{\nf12}\,,
\end{equation*}
which is much larger than the wavelength.

The average of~$u$ over a wavelength solves an equation with the matrix~$\J_m$ of~\eqref{e.J}. This matrix oscillates in time, since the pulses alternate between the directions~\eqref{e.directions} and the cutoffs~\eqref{e.cutoff} vanish on the quiet margins. Its mean
is~$\kappa_{m-1}I$. We integrate the deviation from the mean and define, for every level $m\ge1$,
\begin{equation}\label{e.Gamma}
 \Gamma_m(t)=\int_{-h_m/2}^t\bigl(\J_m(t')-\kappa_{m-1}I\bigr)\dd t'\,.
\end{equation}
This matrix vanishes for $m>M$. Since~$\J_m$ and~$\Gamma_m$ are constant in space,
\begin{equation}\label{e.conjugation}
 \partial_tY=\kappa_{m-1}\Delta Y\qquad\text{implies}\qquad\bigl(\partial_t-\nabla\cdot\J_m(t)\nabla\bigr)\exp\bigl(\Gamma_m(t):\nabla^2\bigr)Y=0\,.
\end{equation}
The exponential is formal, because~$\Gamma_m$ has no sign. It will act only on functions which are smooth at a length much greater than~$|\Gamma_m|^{\nf12}$, and in Section~\ref{s.lift} it is replaced by its Taylor polynomial of order~$N$. The exponential keeps the coarse equation simple. All oscillations in time are in~$\Gamma_m$, and~$Y$ solves an equation with the constant diffusivity~$\kappa_{m-1}$. In the original coordinates, this is the equation of level $m-1$, and the
argument can be repeated.

The resulting approximation of the solution of level~$m$ is
\begin{equation}\label{e.toylift}
 \bigl(1+\chi\,e_{(k)}\cdot\nabla+\text{correctors of higher order}\bigr)\exp\bigl(\Gamma_m(t):\nabla^2\bigr)Y\,.
\end{equation}
We call it the \emph{lift} of~$Y$. The function~$\Gamma_m$ is $4h_m$-periodic and vanishes at the times $t\equiv-\nf12h_m$ modulo~$4h_m$, which we call the \emph{anchors} of level~$m$. They lie at the ends of blocks, between two quiet
margins.

Each pulse has its own correctors. They start from zero in the empty slot before the pulse, and they are cut off in the empty slot after it, where they are exponentially small. A quiet margin is much longer than a slot, so the correctors vanish before the end of the block. At an anchor, the lift of~$Y$ is therefore~$Y$ itself.

\subsection{One block gives derivatives}\label{ss.toy.block}

The lift~\eqref{e.toylift} is an expansion in~$\ebar_m\nabla$ and in $\Gamma_m:\nabla^2$, applied to~$Y$. It is useful if~$Y$ is smooth at a length much greater than~$\ebar_m$ and~$|\Gamma_m|^{\nf12}$, whereas our datum is only
in~$L^2$. Diffusion with~$\kappa_m$ does not help. During a block it
smooths at the length $(\kappa_mh_m)^{\nf12}$, which is much smaller than~$\ebar_m$: the square of the quotient is comparable with~$\eps_{m-1}^{2q\gamma-6\delta}$, and $8\delta<\gamma$. The pulses are more efficient.

To see this, let~$f$ solve~\eqref{e.toy} with the pulses of a whole block in place of pulse~$k$. The velocity contains only the frequencies~$\pm\eps_m^{-1}e_1$ and~$\pm\eps_m^{-1}e_2$. Hence the Fourier coefficients of~$f$ at the frequencies $\xi+\eps_m^{-1}\Z^2$ evolve
independently of the others. Such a coset has a low frequency~$\xi$, with $|\xi_1|,|\xi_2|\le\nf1{(2\eps_m)}$. Transport conserves the energy of the coset and moves it from the low frequency to the higher ones, where~$\kappa_m$
dissipates it. For $|\xi|\le\ebar_m^{-1}$, the net effect of the two kinds of pulses on the low frequency is Taylor's dispersion, with the rate $\kappa_{m-1}|\xi|^2$. Over the block it is damped by the factor
\begin{equation}\label{e.lowmode}
 \exp\bigl(-c\,\kappa_{m-1}h_m|\xi|^2\bigr)=\exp\bigl(-c\,\rho_m^2|\xi|^2\bigr)\,,\qquad\rho_m=(\kappa_{m-1}h_m)^{\nf12}\,.
\end{equation}
The other frequencies of the coset are refilled as long as the pulses act. They disappear on the quiet margin at the end of the block, where only diffusion is left. There they are damped by the factor
\begin{equation}\label{e.highmodes}
 \exp\Bigl(-\frac{c\,\kappa_m\tau_m'}{\eps_m^2}\Bigr)\le\exp\bigl(-c\,\eps_{m-1}^{-5\delta}\bigr)\,,
\end{equation}
and the low frequencies with $|\xi|>\ebar_m^{-1}$ are damped at least as much. Their rate is $\kappa_{m-1}\ebar_m^{-2}=\kappa_m\eps_m^{-2}$, and it acts during the whole block.

Thus one block turns every function in~$L^2$ into a function with derivatives of every order at the length~$\rho_m$. This length lies between the two wavelengths, and it is larger than the size of the first corrector:
\begin{equation*}
 \eps_m\ll\ebar_m\ll\rho_m\ll\eps_{m-1}\,.
\end{equation*}
Here $a\ll b$ means that~$a/b$ is at most a multiple of a positive power of~$\eps_{m-1}$. More precisely,
\begin{equation*}
 \ebar_m\le C\eps_{m-1}^{3\delta}\rho_m\qquad\text{and}\qquad|\Gamma_m|\le C\eps_{m-1}^\delta\rho_m^2\,.
\end{equation*}
So each order in~\eqref{e.toylift} gains~$\eps_{m-1}^{3\delta}$, each power of $\Gamma_m:\nabla^2$ gains~$\eps_{m-1}^\delta$, and a finite expansion has an error below any given power of~$\eps_{m-1}$.

\begin{table}[!htb]
\centering\small
\renewcommand{\arraystretch}{1.25}
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{clc@{\hspace{2em}}clc}
\hline
\multicolumn{2}{l}{\text{length}}&\text{exponent}&\multicolumn{2}{l}{\text{time}}&\text{exponent}\\\hline
\eps_{m-1}&\text{wavelength of level }m-1&1&\eps_{m-1}^{2-\beta}&\text{time scale of level }m-1&0\\
\lambda_{m-1}&\text{molecular length of level }m-1&1+\nf\gamma2&h_m&\text{block}&2\delta\\
\rho_m&\text{length smoothed by one block}&1+\nf\gamma2+\delta&\tau_m'&\text{quiet margin}&3\delta\\
\ebar_m&\text{size of the first corrector}&1+\nf\gamma2+4\delta&\tau_m&\text{slot}&4\delta\\
\eps_m&\text{wavelength of level }m&q&\eps_m^2/\kappa_m&\text{diffusion across a wavelength}&8\delta\\\hline
\end{array}
\]
\caption{The lengths and times of level~$m$, for $2\le m<M$, in decreasing order. A length with exponent~$a$ is comparable with~$\eps_{m-1}^a$, and a time with exponent~$a$ is comparable with $\eps_{m-1}^{2-\beta}\cdot\eps_{m-1}^a$. The
length~$\lambda_{m-1}$, defined in Section~\ref{s.levels}, is the one at which~$\kappa_{m-1}$ smooths within the time scale of level $m-1$. The exponents follow from~\eqref{e.identities}, and the order of the last two lengths from $q-1=4\delta+(q+\nf12)\gamma$.}
\label{t.sizes}
\end{table}

\subsection{What remains does not accumulate}\label{ss.toy.remains}

The equation of level~$m$ differs from the model~\eqref{e.toy} in two respects. The matrix~$\K$ is not the identity, and the levels finer than~$m$ have left more behind than the diffusivity~$\kappa_m$. Let~$a_m$ be the size of what they
have left, relative to~$\kappa_m\Delta$; the precise meaning is~\eqref{e.perturbation}. Over one block, the two differences change a solution by at most
\begin{equation*}
 C\bigl(\eps_{m-1}^{2\delta}+a_m\bigr)
\end{equation*}
times its norm. So the solution at the end of a block is the sum of a smooth function, as in the model, and a small remainder. From then on, the smooth function follows the coarse
equation, up to an error which is a high power of~$\eps_{m-1}$. The remainder is the datum of another solution, to which the next block does the same. After~$j$ blocks, the remainder is at most
\begin{equation*}
 \bigl(C\eps_{m-1}^{2\delta}+Ca_m\bigr)^j
\end{equation*}
times the norm of the datum. If~$j$ is large enough, this is smaller than any prescribed power of~$\eps_{m-1}$.

The proof uses the power~$8$. The remainder is small in~$L^2$ only, and we need it in~$C^{0,s}$. In Section~\ref{s.onelevel} we interpolate with six derivatives, which halves the power, and then we apply Sobolev's inequality, which gives a factor of at most~$\eps_{m-1}^{-3}$. What is left is~$\eps_{m-1}$.

It remains to see how large~$a_m$ is. The equation for~$Y$ is not exact either, and its error has the same two sources:
\begin{equation*}
 a_{m-1}\le C\bigl(\eps_{m-1}^{2\delta}+a_m\bigr)\,.
\end{equation*}
This recursion alone allows~$a_m$ to grow by a constant factor at every level. But the wavelength changes as well. Suppose that $a_m\le\eps_m^\delta$, which is about~$\eps_{m-1}^{q\delta}$. Then, since $1<q<2$,
\begin{equation}\label{e.closing}
 a_{m-1}\le C\bigl(\eps_{m-1}^{2\delta}+\eps_{m-1}^{q\delta}\bigr)\le C\eps_{m-1}^{q\delta}\le\eps_{m-1}^\delta\,,
\end{equation}
as soon as~$\eps_{m-1}$ is so small that the factor~$\eps_{m-1}^{(q-1)\delta}$ absorbs the constant. This is the same bound, at the wavelength of level $m-1$. Nothing accumulates, however many levels there are.

\subsection{The exponent}\label{ss.toy.exponent}

Finally we read the H\"older norm of~$U$ from that of~$Y$. Suppose that~$Y$ is bounded by one in~$C^{0,s}$ and that its gradient is at most of size~$\eps_{m-1}^{s-1}$, as for a function which is smooth at the wavelength~$\eps_{m-1}$. We carry this bound for the gradient along from level to level, as a part of the norm. The first corrector adds
a function of size $\ebar_m\eps_{m-1}^{s-1}$ which oscillates with the wavelength~$\eps_m$. The H\"older seminorm of such a function is larger than its supremum by the factor~$\eps_m^{-s}$. The first corrector therefore
changes the H\"older norm by at most a multiple of
\begin{equation}\label{e.balance}
 \eps_m^{-s}\,\ebar_m\,\eps_{m-1}^{s-1}=\Bigl(\frac{\eps_m}{\eps_{m-1}}\Bigr)^{1-s}\Bigl(\frac{\kappa_{m-1}}{\kappa_m}\Bigr)^{\nf12}\le C\eps_{m-1}^\mu\,,\qquad\mu=(q-1)(1-s)-q\gamma\,.
\end{equation}
The separation of the wavelengths gains the first factor on the right, and the enhancement of the diffusivity loses the second. The exponential in~\eqref{e.toylift} contains two more derivatives of~$Y$. They are bounded by interpolation between the gradient of~$Y$ and its derivatives of high order, since~$Y$ is smooth at the length~$\rho_m$. The exponential then changes the norm by at most a multiple of~$\eps_{m-1}^{\delta/2}$, whatever~$s$ is. The regularity therefore passes from level $m-1$ to level~$m$ if $\mu>0$. This is the only condition on~$s$ in the proof,
and it is the last bound in~\eqref{e.q}.

To see what it means, we insert $\gamma=(q-1)\beta/(q+1)$ and find
\begin{equation}\label{e.muheur}
 \mu=(q-1)\Bigl(1-\frac{\beta+\gamma}2-s\Bigr)\,,\qquad 1-\frac{\beta+\gamma}2=\frac{1-q\alpha}{1+q}\ \nearrow\ \frac{1-\alpha}2\quad\text{as }q\downarrow1\,.
\end{equation}
So $\mu>0$ for some $q>1$ if and only if~$s$ is less than the Obukhov--Corrsin exponent. The number $1-\nf{(\beta+\gamma)}2$ is the exponent of $\eps_m\kappa_m^{-\nf12}$, which appeared in Subsection~\ref{ss.why}.
\section{One level, all levels}\label{s.levels}

The picture of Section~\ref{s.toy} concerns two neighboring levels, and it reproduces itself: what one level leaves behind is again of the kind with which we began. This section turns it into statements. We define the class of equations to which the argument of Section~\ref{s.toy} applies, state the theorem about one level, and deduce Theorem~\ref{t.A} from it. From now on the levels finer
than~$M$ are included.

\subsection{Constants, lengths and norms}\label{ss.norms}

We fix an integer $\Lambda\ge\Lambda_0$, with the constant~$\Lambda_0$ of Proposition~\ref{p.scales}, which is also that of Theorem~\ref{t.A}. We write
\begin{equation}\label{e.eta}
 \eta=\min\Bigl\{\frac\delta2,\mu\Bigr\}\,,\qquad N=\Bigl\lceil\frac{200}\delta\Bigr\rceil\,.
\end{equation}
The number~$N$ is the order of every expansion below. It is very large, but only its finiteness matters: for $\alpha=\nf15$, $s=\nf3{10}$ and $q=\nf{21}{20}$, it is about~$1.7\cdot10^5$. Constants~$C$ and~$c$ depend on $\alpha,s,q,\zeta,\Lambda$ only. They do not depend on~$M$, on $\kappa\in\Kset_M$, on the level,
on a perturbation, on times or on data.

All statements concern the levels $m\ge m_0$. The coarsest level $m_0\ge3$ depends on the same parameters. The parameters are chosen in this order: the exponents and~$\zeta$, then $N$, $c_0$ and~$\Lambda_0$, then~$\Lambda$, then the constants~$C$ and~$c$, and finally~$m_0$, so that~$\eps_{m_0}$ is small enough for the estimates below.

We use the Euclidean norm for vectors and arrays, and the operator norm for matrices and for linear maps between arrays.

The lengths of Section~\ref{s.toy} are needed at all levels, in a form that is correct above~$M$ as well. With a small constant $c_0(\alpha,q)\in(0,\nf12]$, chosen in Lemma~\ref{l.energy}, let
\begin{equation}\label{e.lengths}
\begin{aligned}
 \lambda_m&=c_0\min\bigl\{\eps_m,(\kappa_m\eps_m^{2-\beta})^{\nf12}\bigr\}\,,&\qquad \ebar_m&=\eps_m\Bigl(\frac{\kappa_{m-1}}{\kappa_m}\Bigr)^{\nf12}&&(m\ge1)\,,\\
 \rho_m&=\min\bigl\{(\kappa_{m-1}h_m)^{\nf12},\lambda_{m-1}\bigr\}\,,& r_m&=\rho_m\eps_{m-1}^{\delta/16}&&(m\ge2)\,.
\end{aligned}
\end{equation}
The \emph{molecular length}~$\lambda_m$ is the length at which~$\kappa_m$ smooths within the time scale of level~$m$. Up to the constant~$c_0$, it is the longest length at which our energy estimate for derivatives holds with the constant one. The constant has to be one, because a factor lost on the time
scale of level~$m$ would be amplified exponentially over a time of order one.

The length~$\rho_m$ is the one at which a block smooths a datum. If~$m_0$ is large enough, it is the length~\eqref{e.lowmode} for $m_0<m\le M$. Above~$M$, the pulses do not smooth, but~$\kappa$ itself smooths at the length~$\lambda_{m-1}$ during one quiet margin. At level~$M$ molecular diffusion dominates as well, but there a quiet margin is too short. During the time~$\tau_M'$ diffusion reaches only the length $(\kappa\tau_M')^{\nf12}\asymp\eps_{M-1}^{1+\nf\gamma2+\nf{3\delta}2}$, which is shorter than~$\rho_M$ and much shorter than~$\eps_{M-1}$. We therefore treat this level like the coarser ones and use a whole block. The length~$r_m$ serves for mollification, by the Fourier multiplier
\begin{equation}\label{e.Sm}
 S_m=\mathsf H\bigl(2-r_m|D|\bigr)\,,\qquad m\ge2\,,
\end{equation}
with the function~$\mathsf H$ of~\eqref{e.cutoff} and $|D|=(-\Delta)^{\nf12}$. It keeps the Fourier modes with $r_m|D|\le1$ and removes those with $r_m|D|\ge2$. On functions which are smooth at the length~$\rho_m$, it is the identity up to the factor
\begin{equation*}
 \Bigl(\frac{r_m}{\rho_m}\Bigr)^N=\eps_{m-1}^{N\delta/16}\le\eps_{m-1}^{12}\,,
\end{equation*}
and this is the reason for the number~$200$ in~\eqref{e.eta}. The length~$r_m$ is only slightly shorter than~$\rho_m$, because every commutator with $\Gamma_m:\nabla^2$ gains~$\eps_{m-1}^\delta$ but loses the factor~$\rho_m/r_m$.

We write~$\|\cdot\|$ for the norm of~$L^2(\T^2)$. Derivatives are measured at a length, and the H\"older norm is read at a wavelength:
\begin{equation}\label{e.norms}
\begin{gathered}
 \|f\|_{H^n_\rho}^2=\sum_{j=0}^n\rho^{2j}\|\nabla^jf\|^2\,,\\
 \|f\|_{\Cs\lambda}=\|f\|_{L^\infty}+[f]_{C^{0,s}}+\lambda^{1-s}\|\nabla f\|_{L^\infty}\,.
\end{gathered}
\end{equation}
The last term of the second norm is the gradient that enters the balance~\eqref{e.balance}.

\subsection{The operators of a level}\label{ss.operators}

When the pulses of a level are homogenized, the equation of the next coarser level contains additional terms, of size~$a_m$ relative to~$\kappa_m\Delta$ in the notation of Subsection~\ref{ss.toy.remains}. We do not treat them as a force. As a
force, a term of relative size~$\eps_{m-1}^{2\delta}$ produces an error of this size, and the comparison needs the accuracy~$\eps_{m-1}^8$. We keep them in the operator. They have the form
\begin{equation*}
 \nabla\cdot\sum_{d=2}^NA_{m,d}\nabla^{d-1}U\,,
\end{equation*}
with coefficients that vary on the wavelengths of the first~$m$ levels. When level~$m$ is homogenized in its turn, these terms are homogenized together with the pulses.

This raises a difficulty. Every level differentiates the coefficients many times, and there is no bound on the number of levels. No finite number of derivatives would suffice. We therefore need a class of coefficients in which a bound for the
function is a bound for all its derivatives, and which is preserved when one level is homogenized.

Such a class exists because homogenization is a local operation. The coefficient at the point $(t,x)$ depends on the velocity field only near the trajectory through this point, and only during a short time around~$t$. Indeed, the correctors of a pulse start from zero shortly before the pulse, and they are cut off after it. What is cut off is exponentially small, because the correctors forget the past. This dependence is analytic. We therefore regard a coefficient as an analytic function of \emph{the velocity field seen from the point~$(t,x)$}. By Cauchy's estimate, a bound for such a function
is a bound for its derivatives of all orders. The estimate needs complex positions. They are available because each
pulse is a sine: the velocity field extends analytically to a complex distance comparable with its wavelength. The following definition describes the velocity fields that can be seen from a point, with this extension.

\begin{definition}[Local fields]\label{d.fields}
For $m\ge0$, $\Bset_m$ is the set of continuous maps
\begin{equation*}
 v:[-h_{m+1},h_{m+1}]\times\bigl\{w\in\C^2:|w|<\tfrac1{16}\eps_m\bigr\}\to\C^2
\end{equation*}
which are holomorphic and divergence free in~$w$ and satisfy
\begin{equation}\label{e.fields}
 v(\cdot,0)=0\qquad\text{and}\qquad|\nabla_wv|\le64\,\eps_m^{\beta-2}\,,
\end{equation}
with the topology of locally uniform convergence. The field~$\b_m$ \emph{seen from} $(t,x)\in\R\times\R^2$ is the map
\begin{equation}\label{e.seen}
 \b_m^{t,x}(\sigma,w)=\b_m\bigl(t+\sigma,X_m(t+\sigma,x,t)+w\bigr)-\b_m\bigl(t+\sigma,X_m(t+\sigma,x,t)\bigr)\,.
\end{equation}
\end{definition}

An observer who moves with the flow of~$\b_m$ through~$(t,x)$ sees the velocities~$\b_m^{t,x}$ at the times~$t+\sigma$ and at the distance~$w$. By Lemma~\ref{l.extension}, this map belongs to~$\Bset_m$. The number~$64$ is large enough for
this to hold at every level.

A continuous family~$(v_\omega)$ in~$\Bset_m$, with~$\omega$ in an open subset of~$\C$, is called \emph{holomorphic} if~$v_\omega(\sigma,w)$ is holomorphic in~$\omega$. A bounded continuous function~$G$ on $\R\times\Bset_m$ is called
\emph{analytic} if it has two properties. First, $\omega\mapsto G(t,v_\omega)$ is holomorphic for every holomorphic family. Secondly, $G(t,v)$ is real if~$v$ is real at all real~$w$.

\begin{definition}[Operators of level~$m$]\label{d.operator}
Let $m\ge1$. A \emph{perturbation} of level~$m$ is a family of analytic functions~$G_d$, $2\le d\le N$, on $\R\times\Bset_m$, with values in the linear maps from arrays of order $d-1$ to~$\C^2$, such that
\begin{equation}\label{e.perturbation}
 \sum_{d=2}^N\Bigl(\frac{\eps_m}{r_{m+1}}\Bigr)^{d-2}\sup|G_d|\le\eps_m^\delta\,.
\end{equation}
Its coefficients are $A_{m,d}(t,x)=\kappa_m\eps_m^{d-2}G_d(t,\b_m^{t,x})$. An \emph{operator of level~$m$} is a perturbation of level~$m$ together with
\begin{equation}\label{e.Lm}
 \Lop_mu=\partial_tu+\b_m\cdot\nabla u-\kappa_m\Delta u-\nabla\cdot\sum_{d=2}^NA_{m,d}\nabla^{d-1}S_{m+1}u\,.
\end{equation}
\end{definition}

By~\eqref{e.perturbation}, the coefficients satisfy
\begin{equation*}
 |A_{m,d}|\le\kappa_m\,\eps_m^\delta\,r_{m+1}^{\,d-2}\,.
\end{equation*}
For $d=2$, this is the size~$\eps_m^\delta$ relative to~$\kappa_m$, as in~\eqref{e.closing}. The terms with $d\ge3$ contain more derivatives. The mollifier~\eqref{e.Sm} turns each additional derivative into a factor of at
most~$C/r_{m+1}$. The whole perturbation is therefore, in an energy estimate, at most~$C\eps_m^\delta$ times the diffusion term.

The mollifier acts in the variable~$x$ and is never exchanged with the coordinates of a pulse. On functions which are smooth at the length~$\rho_{m+1}$, it is the identity up to a high power of~$\eps_m$, and we treat the difference as an error.

For the perturbation zero, $\Lop_m$ is the advection--diffusion operator with the velocity field~$\b_m$ and the diffusivity~$\kappa_m$. For $m\ge m_0$ and every datum in~$L^2(\T^2)$, the equation $\Lop_mu=0$ has exactly one weak
solution, by Lemma~\ref{l.solutions}.

\subsection{One level}\label{ss.one}

The following theorem contains the whole argument of Section~\ref{s.toy}.

\begin{theorem}[One level]\label{t.level}
Let $m>m_0$. For every operator~$\Lop_m$ of level~$m$ there is an operator~$\Lop_{m-1}$ of level $m-1$ with the following property. Let $t'\in\R$ and let $\Lop_mU=0$ on $[t',\infty)$ with $U(t')=g\in L^2(\T^2)$. There are a time
$t_*\in[t'+h_m,t'+Ch_m)$ and a solution~$Y$ of $\Lop_{m-1}Y=0$ on $[t_*,\infty)$ with
\begin{equation}\label{e.level.L2}
 \|Y(t_*)\|\le\bigl(1+C\eps_{m-1}^{q\delta}\bigr)\|g\|
\end{equation}
and, for $t_*\le t\le t'+1$,
\begin{equation}\label{e.level.Cs}
 \|U(t)\|_{\Cs{\eps_m}}\le\bigl(1+C\eps_{m-1}^\eta\bigr)\|Y(t)\|_{\Cs{\eps_{m-1}}}+C\eps_{m-1}\|g\|\,.
\end{equation}
\end{theorem}

The coarse solution~$Y$ starts later than~$U$, by a number of blocks which is bounded uniformly in the level, when the pulses have smoothed the datum, and its norm is at most that of the datum, up to a factor close to one. At every later time, the H\"older norm of~$U$ is bounded by that
of~$Y$ at the same time, up to a factor close to one and a small term. The restriction to $t\le t'+1$ is due to an error which is integrated in time; any fixed length of time would do. The exponent~$\eta$ of~\eqref{e.eta} contains the balance~$\mu$. The operator~$\Lop_{m-1}$ is given by an explicit formula in Section~\ref{s.lift}.

\subsection{All levels}\label{ss.all}

At a fixed level, diffusion alone gives regularity. The next lemma is a consequence of the energy estimate for the operators of level~$m$ and of Sobolev's inequality; its proof is in Section~\ref{s.alllevels}.

\begin{lemma}[Molecular smoothing]\label{l.stop}
Let $m\ge m_0$, let~$\Lop_m$ be an operator of level~$m$ and~$U$ a weak solution of $\Lop_mU=0$ on $[t',\infty)$. For $t\ge t'+\nf12\eps_m^{2-\beta}$,
\begin{equation*}
 \|U(t)\|_{\Cs{\eps_m}}\le C\eps_m^{-(1+s+\gamma)}\,\|U(t')\|\,.
\end{equation*}
\end{lemma}

We now apply Theorem~\ref{t.level} at all levels between a top level~$M'$, which may be as fine as we like, and a level~$m_1$, at which we stop.

\begin{proposition}[All levels]\label{p.all}
Let $m_1\ge m_0$ and $M'\ge\max\{M,m_1\}$, and let~$U$ be a weak solution of $\partial_tU+\b_{M'}\cdot\nabla U-\kappa\Delta U=0$ on $[t',\infty)$. For every $t\ge t'+\eps_{m_1}^{2-\beta}$,
\begin{equation*}
 \|U(t)\|_{C^{0,s}(\T^2)}\le C\eps_{m_1}^{-(1+s+\gamma)}\,\|U(t')\|\,.
\end{equation*}
\end{proposition}

The constant does not depend on~$M'$. The proof is illustrated in Figure~\ref{f.induction}.

\begin{proof}
Since~$\|U(t)\|$ does not increase, we may start later and assume that $t=t'+\eps_{m_1}^{2-\beta}$. In particular $t\le t'+1$. As $\kappa_{M'}=\kappa$, the equation is $\Lop_{M'}U=0$ for the operator of level~$M'$ with perturbation zero.

\emph{Down the levels.} We begin with $U_{M'}=U$ and $t_{M'}=t'$. For $j=M',M'-1,\dots,m_1+1$, Theorem~\ref{t.level} gives an operator~$\Lop_{j-1}$, a time~$t_{j-1}$ and a solution~$U_{j-1}$ of $\Lop_{j-1}U_{j-1}=0$ on $[t_{j-1},\infty)$
with
\begin{equation}\label{e.down}
 t_{j-1}\le t_j+Ch_j\,,\qquad\|U_{j-1}(t_{j-1})\|\le\bigl(1+C\eps_{j-1}^{q\delta}\bigr)\|U_j(t_j)\|\,.
\end{equation}
Since $h_j\le\eps_{j-1}^{2-\beta+2\delta}$ and the wavelengths decrease at least geometrically, we have, if~$m_0$ is large enough,
\begin{equation*}
 t_{m_1}-t'\le C\sum_{j>m_1}h_j\le C\eps_{m_1}^{2\delta}\,\eps_{m_1}^{2-\beta}\le\frac12\eps_{m_1}^{2-\beta}\,.
\end{equation*}

\emph{At level~$m_1$.} The time $t-t_{m_1}\ge\nf12\eps_{m_1}^{2-\beta}$ is left, and Lemma~\ref{l.stop} gives
\begin{equation}\label{e.bottom}
 \|U_{m_1}(t)\|_{\Cs{\eps_{m_1}}}\le C\eps_{m_1}^{-(1+s+\gamma)}\,\|U_{m_1}(t_{m_1})\|\,.
\end{equation}

\emph{Up the levels.} We stay at the time~$t$. It satisfies $t\le t'+1\le t_j+1$ for every~$j$, so that~\eqref{e.level.Cs} applies at every level: for $j=m_1+1,\dots,M'$,
\begin{equation}\label{e.up}
 \|U_j(t)\|_{\Cs{\eps_j}}\le\bigl(1+C\eps_{j-1}^\eta\bigr)\|U_{j-1}(t)\|_{\Cs{\eps_{j-1}}}+C\eps_{j-1}\|U_j(t_j)\|\,.
\end{equation}
The constants in~\eqref{e.down} and~\eqref{e.up} do not depend on~$j$, on~$M'$ or on the operators~$\Lop_j$. Since $\eps_j\le\Lambda^{-j}$,
\begin{equation*}
 \prod_{j\ge1}\bigl(1+C\eps_{j-1}^{q\delta}\bigr)\bigl(1+C\eps_{j-1}^\eta\bigr)\le C\qquad\text{and}\qquad\sum_{j\ge1}\eps_{j-1}\le C\,.
\end{equation*}
By~\eqref{e.down}, all the norms~$\|U_j(t_j)\|$ are therefore at most~$C\|U(t')\|$. By~\eqref{e.up} and~\eqref{e.bottom},
\begin{equation*}
 \|U(t)\|_{\Cs{\eps_{M'}}}\le C\|U_{m_1}(t)\|_{\Cs{\eps_{m_1}}}+C\|U(t')\|\le C\eps_{m_1}^{-(1+s+\gamma)}\,\|U(t')\|\,,
\end{equation*}
and the norm on the left is larger than that of~$C^{0,s}(\T^2)$. If $M'=m_1$, only the second step occurs.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=0.8cm,font=\small,
  blk/.style={line width=3pt,black!45},
  down/.style={densely dashed,-{Stealth[length=1.7mm]}},
  up/.style={thick,-{Stealth[length=1.9mm]}}]
\foreach \y/\l in {4/{level $M'$},3.1/{level $M'-1$},1.3/{level $m_1+1$},0.4/{level $m_1$}} \node[left] at (-0.2,\y) {\l};
\node at (-1.1,2.25) {$\vdots$};
\fill[black!10] (3.7,0.15) rectangle (9.6,0.65);
\draw (0,4) -- (11,4); \draw (0.45,3.1) -- (11,3.1); \draw (2.0,1.3) -- (11,1.3); \draw (3.7,0.4) -- (11,0.4);
\draw[blk] (0,4) -- (0.45,4); \draw[blk] (0.45,3.1) -- (1.1,3.1); \draw[blk] (2.0,1.3) -- (3.7,1.3);
\draw[down] (0.45,4) -- (0.45,3.16); \draw[down] (1.1,3.1) -- (1.1,2.6); \node at (1.55,2.25) {$\ddots$}; \draw[down] (2.0,1.9) -- (2.0,1.36); \draw[down] (3.7,1.3) -- (3.7,0.46);
\node[below] at (6.65,0.15) {molecular smoothing};
\draw[up] (10.3,0.4) -- (10.3,1.24); \draw[up] (10.3,1.3) -- (10.3,1.9); \node at (10.3,2.3) {$\vdots$}; \draw[up] (10.3,2.55) -- (10.3,3.04); \draw[up] (10.3,3.1) -- (10.3,3.94);
\draw[-{Stealth[length=2mm]}] (-0.2,-0.75) -- (11.5,-0.75) node[right] {time};
\foreach \x/\l in {0/{t'},3.7/{t_{m_1}},10.3/{t}} {\draw (\x,-0.83) -- (\x,-0.67); \node[below] at (\x,-0.83) {$\l$};}

\end{tikzpicture}
\caption{The proof of Proposition~\ref{p.all}. Each horizontal line is a solution of an operator of its level, drawn from its starting time. Forward in time (dashed), a number of blocks of each level (thick), bounded uniformly in the level, produce the datum of the next
coarser solution. At the time~$t$ (right), the H\"older norm is read from the coarse levels to the fine ones. The picture is not to scale: the waiting times decrease faster than geometrically toward the fine levels.}
\label{f.induction}
\end{figure}

\subsection{Proof of Theorem~\ref{t.A}}\label{ss.proofA}

Let $t_0>0$, and let~$m_1$ be the least level with $m_1\ge m_0$ and $\eps_{m_1}^{2-\beta}\le t_0$. It does not depend on~$\kappa$. For $M'\ge\max\{M,m_1\}$, let~$\theta_{M'}$ be the weak solution of~\eqref{e.pde} with~$\b_{M'}$ in place
of~$\b$, and with the same diffusivity and the same datum. By Proposition~\ref{p.all}, for $t\ge\tin+t_0$,
\begin{equation}\label{e.truncatedbound}
 \|\theta_{M'}(t)\|_{C^{0,s}(\T^2)}\le C\eps_{m_1}^{-(1+s+\gamma)}\,\|\thetain\|\,.
\end{equation}

The right side does not depend on~$M'$, and we let $M'\to\infty$ while~$\kappa$ is fixed. By Lemma~\ref{l.stable}, which is an energy estimate, and by~\eqref{e.tail},
\begin{equation*}
 \|\theta(t)-\theta_{M'}(t)\|\le\kappa^{-1}\|\phi-\phi_{M'}\|_{L^\infty}\|\thetain\|\le C\kappa^{-1}\eps_{M'+1}^\beta\,\|\thetain\|\longrightarrow0\,.
\end{equation*}
The functions whose norm in~$C^{0,s}(\T^2)$ is at most a given number form a closed subset of~$L^2(\T^2)$. The bound~\eqref{e.truncatedbound} therefore holds for~$\theta(t)$. This is~\eqref{e.mainbound}, with a constant that depends on~$t_0$
through~$m_1$ only.

The dependence is that of~\eqref{e.timedependence}. Let $t_0\le1$ and $m_1>m_0$. By the choice of~$m_1$, $\eps_{m_1-1}^{2-\beta}>t_0$. Since $\eps_{m_1}\ge c\,\eps_{m_1-1}^q$ and $2-\beta=1-\alpha$,
\begin{equation*}
 \eps_{m_1}^{-(1+s+\gamma)}\le C\,t_0^{-q(1+s+\gamma)/(1-\alpha)}\,.
\end{equation*}
If $m_1=m_0$, the left side is a constant. \qed

\subsection{The inside of a level}\label{ss.inside}

Sections~\ref{s.flows} to~\ref{s.onelevel} prove Theorem~\ref{t.level}. Each of them proves one or a few statements, and the later sections use nothing else. The only exception is the proof of Proposition~\ref{p.sharp}, which also uses the estimates~\eqref{e.diffineq} and~\eqref{e.gamma}. In the order of the argument:
\begin{itemize}
\item Section~\ref{s.flows} computes the diffusivities and proves the relations between lengths and times of Table~\ref{t.sizes}, also for the levels from~$M$ on.
\item Section~\ref{s.energy} contains the energy estimate for the operators of a level. It also describes the field~$\b_m$ seen from a point: this is an analytic function of~$\b_{m-1}$ seen from the same point and of one real number, the phase
of the pulse.
\item Section~\ref{s.lift} defines the correctors, the lift and the operator~$\Lop_{m-1}$ by one recursion. The result is an identity: up to a remainder of high order, applying~$\Lop_m$ to a lift is the same as lifting after~$\Lop_{m-1}$
has been applied.
\item Section~\ref{s.closure} shows that~$\Lop_{m-1}$ is an operator of level $m-1$. This is the estimate~\eqref{e.closing}.
\item Section~\ref{s.comparison} compares two solutions which start from the same smooth datum at an anchor. In~$L^2$, the solution of level~$m$ follows the lift of the solution of level $m-1$ up to a relative error of order~$\eps_{m-1}^8$.
\item Section~\ref{s.onelevel} shows that the pulses of a number of blocks, bounded uniformly in the level, replace a datum in~$L^2$ by a smooth one. It then reads the H\"older norm of the lift, as in~\eqref{e.balance}, and proves Theorem~\ref{t.level}.
\end{itemize}
\part{Proofs}
\section{Diffusivities and lengths}\label{s.flows}

The recursion of the effective diffusivities has to be followed over arbitrarily many levels, and an error made at a fine level is not damped at the coarser ones. But the logarithm of the deviation from the power law changes its sign at every step, up to a small error, because the enhancement is inversely proportional to the diffusivity. The deviation therefore does not grow, and only the errors of
the single steps have to be summed. This section computes the effective diffusivities in this way and compares the lengths and times~\eqref{e.scales} of a level. It uses the construction of Section~\ref{s.field} and two results of~\cite{AV}: the bounds for the velocity
fields~$\b_m$, and the formula for one step in the recursion of the diffusivities. The later sections use Proposition~\ref{p.scales}, which extends Table~\ref{t.sizes} to all levels, Lemma~\ref{l.times} on the times of a level, and
Lemma~\ref{l.holder}, by which~$\b$ is H\"older continuous with the exponent~$\alpha$ itself.

\subsection{The statement}\label{ss.scales.statement}

\begin{proposition}[Diffusivities and lengths]\label{p.scales}
There are $\Lambda_0(\alpha,q,\zeta)\ge128$ and $C(\alpha,q,\zeta)$ such that the following hold for every integer $\Lambda\ge\Lambda_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $1\le m\le M$,
\begin{equation}\label{e.kapparec}
 \Bigl|\kappa_{m-1}-\kappa_m-\frac9{80}\,\frac{\eps_m^{2\beta}}{\kappa_m}\Bigr|\le C\eps_{m-1}^\delta\,\frac{\eps_m^{2\beta}}{\kappa_m}\,.
\end{equation}
For $1\le m<M$, $\kappa_m\asymp\eps_m^{\beta+\gamma}$ with this constant. For $m>M$, $\eps_m^\beta\kappa^{-1}\le C\eps_{m-1}^{(q+2)\gamma}$.
\item For every $m\ge2$, below and above~$M$,
\begin{equation}\label{e.lengthbounds}
\begin{gathered}
 \lambda_m\ge C^{-1}\eps_m^{1+\nf\gamma2}\,,\qquad \rho_m\ge C^{-1}\eps_{m-1}^{1+\nf\gamma2+\delta}\,,\\
 \ebar_m\le C\eps_{m-1}^{3\delta}\rho_m\,,\qquad \eps_m^{-s}\,\ebar_m\le C\eps_{m-1}^{1-s+\mu}\,,\qquad \frac{\eps_m^2}{\kappa_m\tau_m}\le C\eps_{m-1}^{4\delta}\,.
\end{gathered}
\end{equation}
\item For every $m\ge2$, $\Gamma_m$ is diagonal and $4h_m$-periodic, vanishes at the anchors, and satisfies $|\Gamma_m|\le C\eps_{m-1}^\delta\rho_m^2$.
\end{enumerate}
\end{proposition}

The bound~\eqref{e.kapparec} is the precise form of~\eqref{e.enhancement}. It implies the power law, which was found by heuristics in Subsection~\ref{ss.diffusivities}. The later sections expand in the two quotients
\begin{equation*}
 \frac{\ebar_m}{\rho_m}\qquad\text{and}\qquad\frac{|\Gamma_m|}{\rho_m^2}\,.
\end{equation*}
By~(b) and~(c), both are at most powers of~$\eps_{m-1}$. Below~$M$, the five bounds in~(b) are equalities up to constants. Part~(c) is a cancellation: over two consecutive pulses, one in each direction, the integral of~$\J_m$ in~\eqref{e.Gamma} is almost that of~$\kappa_{m-1}I$.

The constants do not depend on~$\Lambda$. This matters in the proof of~(a), where~$\Lambda_0$ is chosen after them. In the present section, $C$ and~$c$ denote positive constants that depend on $\alpha,q,\zeta$ only.

\subsection{Exponents and times}\label{ss.scales.times}

We first compare two consecutive wavelengths. Let $m\ge2$ and $x=\Lambda^{q^{m-1}/(q-1)}$. By~\eqref{e.scales}, $\eps_{m-1}^{-1}$ and~$\eps_m^{-1}$ are the numbers~$x$ and~$x^q$, rounded up. Rounding multiplies each of them by a factor between
one and $1+x^{-1}$, and~$x^{-1}$ is at most~$2\eps_{m-1}$. Hence
\begin{equation}\label{e.rounding}
 \Bigl|\frac{\eps_m}{\eps_{m-1}^q}-1\Bigr|\le C\eps_{m-1}\,,\qquad m\ge2\,.
\end{equation}
So a power of~$\eps_m$ is comparable with the power of~$\eps_{m-1}$ whose exponent is~$q$ times larger. The constants in this comparison do not depend on~$\Lambda$, and neither do those in~\eqref{e.times}.

Four identities express the exponents that occur at level~$m$ in terms of level $m-1$:
\begin{equation}\label{e.identities}
\begin{aligned}
 q(\beta-\gamma)&=\beta+\gamma\,,&\qquad q(1-\gamma)&=1+\tfrac\gamma2+4\delta\,,\\
 q(1-s-\gamma)&=1-s+\mu\,,&\qquad q(2-\beta-\gamma)&=2-\beta+8\delta\,.
\end{aligned}
\end{equation}
The first three restate the definitions of~$\gamma$, $\delta$ and~$\mu$ in~\eqref{e.bands}, \eqref{e.exponents} and~\eqref{e.balance}. The fourth is twice the second minus the first. The exponent~$\delta$ is small compared with~$\gamma$. Indeed, the
first identity gives $(q-1)\beta=(q+1)\gamma$, and since $\beta>1$,
\begin{equation}\label{e.gammadelta}
 4\delta=q-1-\bigl(q+\tfrac12\bigr)\gamma<(q+1)\gamma-\bigl(q+\tfrac12\bigr)\gamma=\frac\gamma2\,.
\end{equation}

The following lemma collects what the later sections need about the times of a level.

\begin{lemma}[Times]\label{l.times}
Let $m\ge1$. Then
\begin{equation}\label{e.shorttime}
 \eps_{m-1}^{\beta-2}\,h_m\le2^{-25}\eps_{m-1}^{2\delta}\,.
\end{equation}
For $m\ge2$, $h_m\ge81\,\tau_m$ and $|t-t_{m,k}|\le\nf35h_m$ whenever $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$. For every $c>0$ there is $m(c)$, depending on $c,\alpha,q,\zeta,\Lambda$, with $h_{m+1}\le c\,\tau_m$ for $m\ge m(c)$.
\end{lemma}

The first bound says that the flow of level $m-1$ deforms little during a block of level~$m$. The third says that a pulse, with some room, stays in its block. The number $\nf{61}{48}=\nf43-\nf1{16}$ leaves some room before the next pulse, which begins at the distance~$\nf43\tau_m$. By the last bound, a block of level $m+1$ is much shorter than a pulse of
level~$m$.

\begin{proof}
The first bound is the definition of~$h_m$ in~\eqref{e.scales}. For $m\ge2$ we have $\eps_{m-1}<1$, so that the integer $\lceil\eps_{m-1}^{-\delta}\rceil$ is at least two and $h_m/\tau_m\ge9^2$.

Slot~$k$ lies in the block with center~$t_{m,k}$. Hence the distance between the two centers is at most $\nf12(h_m-\tau_m)$. If $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$, then
\begin{equation*}
 |t-t_{m,k}|\le\frac{h_m}2+\Bigl(\frac{61}{48}-\frac12\Bigr)\tau_m\le\Bigl(\frac12+\frac{37}{48\cdot81}\Bigr)h_m<\frac35h_m\,.
\end{equation*}

For the last statement we use~\eqref{e.times} at the levels $m+1$ and~$m$, and then the fourth identity in~\eqref{e.identities}:
\begin{equation*}
 \frac{h_{m+1}}{\tau_m}\le C\,\frac{\eps_m^{2-\beta+2\delta}}{\eps_{m-1}^{2-\beta+4\delta}}\le C\eps_{m-1}^{q(2-\beta+2\delta)-(2-\beta+4\delta)}=C\eps_{m-1}^{4\delta+2q\delta+q\gamma}\,.
\end{equation*}
The right side tends to zero as $m\to\infty$.
\end{proof}

\subsection{The power law}\label{ss.scales.power}

We now prove part~(a) of Proposition~\ref{p.scales}. The first step is a bound for the error in~\eqref{e.enhancement}, which holds for every value of~$q$: for $1\le m\le M$,
\begin{equation}\label{e.AVrec}
 \Bigl|\kappa_{m-1}-\kappa_m-\frac9{80}\,\frac{\eps_m^{2\beta}}{\kappa_m}\Bigr|\le C\Bigl(\eps_{m-1}^\delta+\frac{\eps_m^2}{\kappa_m\tau_m}\Bigr)\frac{\eps_m^{2\beta}}{\kappa_m}\,,
\end{equation}
where~$C$ does not depend on~$\Lambda$. This is~\cite[Lemma~3.3]{AV}, and the proof is short. The exponential in~\eqref{e.J} decays over the time~$\eps_m^2/(4\pi^2\kappa_m)$, and the cutoff changes over the time~$\tau_m$. If we replace~$\zeta_{m,k}(t')$ by~$\zeta_{m,k}(t)$ in the integral, the error is therefore at most the second one in~\eqref{e.AVrec}. Only the average of~$\zeta_{m,k}^2$ is then left.

If the first two factors in~\eqref{e.cutoff} were equal to one, this average would give the number~$\nf9{80}$ in~\eqref{e.enhancement}. They differ from one only for the pulses within the distance~$3\tau_m'$ of an end of a block. These are a fraction of at most $C\tau_m'/h_m\le C\eps_{m-1}^\delta$ of all
pulses, which is the first error in~\eqref{e.AVrec}.

To absorb the second error into the first, one needs the lower bound in the power law
$\kappa_m\asymp\eps_m^{\beta+\gamma}$. We therefore prove~\eqref{e.kapparec} and the power law together, by induction from level~$M$ down. We write
\begin{equation}\label{e.ell}
 \kappa_m=\Bigl(\frac9{80}\Bigr)^{\nf12}\eps_m^{\beta+\gamma}\,e^{\ell_m}\,,\qquad1\le m<M\,.
\end{equation}
The recursion turns~$\ell_m$ into~$-\ell_m$, up to an error which is summable over the levels. A bound for~$|\ell_m|$ at the first level below~$M$ is therefore preserved, and there it is the condition $\kappa\in\Kset_M$. For the value of~$q$ used
in~\cite{AV}, the power law is~\cite[Lemma~3.4]{AV}. We give the proof for all~$q$, with constants that do not depend on~$\Lambda$.

We also need a bound that holds without any condition on~$\kappa_m$. At each time, at most one term of the sum in~\eqref{e.J} is different from zero. The integral in it is at most $\eps_m^2/(4\pi^2\kappa_m)$. The term is
therefore at most $\eps_m^{2\beta}/(2\kappa_m)$ times the matrix~$e_{(k)}\otimes e_{(k)}$, whose trace is one. Since~$\kappa_{m-1}$ is half the mean of the trace of~$\J_m$, we obtain, for $1\le m\le M$,
\begin{equation}\label{e.Jbound}
 0\le\J_m(t)-\kappa_mI\le\frac{\eps_m^{2\beta}}{2\kappa_m}\,I\qquad\text{and}\qquad\kappa_m\le\kappa_{m-1}\le\kappa_m+\frac{\eps_m^{2\beta}}{4\kappa_m}\,.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{p.scales}\textup{(a)}]
For $m=1$, the bound~\eqref{e.kapparec} follows from~\eqref{e.Jbound}, because $\eps_0=1$. Steps~1 to~3 concern the levels $2\le m\le M$, so that $M\ge2$ there.

\emph{Step 1.} We bound~$\ell_{M-1}$. Since $\kappa\in\Kset_M$, the quotient $\eps_M^{2\beta}/\kappa$ is at most $2\eps_M^{\beta+\gamma}\le2\eps_M^{\beta-\gamma}$. By~\eqref{e.Jbound},
\begin{equation*}
 \frac12\eps_M^{\beta-\gamma}\le\kappa\le\kappa_{M-1}\le\kappa+\frac{\eps_M^{2\beta}}{4\kappa}\le3\eps_M^{\beta-\gamma}\,.
\end{equation*}
The first identity in~\eqref{e.identities} gives $\eps_M^{\beta-\gamma}\asymp\eps_{M-1}^{\beta+\gamma}$. Hence there is a number~$B(\alpha,q)$ with $|\ell_{M-1}|\le B$.

\emph{Step 2.} We pass from level~$m$ to level $m-1$. Let $2\le m<M$ and suppose that $|\ell_m|\le B+1$. We claim that, with a constant~$C(B)$ that depends on~$B$ and on $\alpha,q,\zeta$,
\begin{equation}\label{e.flip}
 \bigl|e^{\ell_{m-1}+\ell_m}-1\bigr|\le C(B)\,\eps_{m-1}^\delta\,.
\end{equation}
We divide~\eqref{e.AVrec} by the enhancement, which is the third term on its left side, and find
\begin{equation}\label{e.quotient}
 \Bigl|\frac{\kappa_{m-1}\kappa_m}{\frac9{80}\,\eps_m^{2\beta}}-1\Bigr|\le C\Bigl(\frac{\kappa_m^2}{\eps_m^{2\beta}}+\eps_{m-1}^\delta+\frac{\eps_m^2}{\kappa_m\tau_m}\Bigr).
\end{equation}
By assumption, $\kappa_m\asymp\eps_m^{\beta+\gamma}$ with constants that depend on~$B$. By~\eqref{e.gammadelta}, the first term on the right is small:
\begin{equation*}
 \frac{\kappa_m^2}{\eps_m^{2\beta}}\le C(B)\,\eps_m^{2\gamma}\le C(B)\,\eps_{m-1}^\delta\,.
\end{equation*}
For the last term, we use~\eqref{e.times} and the fourth identity in~\eqref{e.identities}:
\begin{equation*}
 \frac{\eps_m^2}{\kappa_m\tau_m}\le C(B)\,\frac{\eps_m^{2-\beta-\gamma}}{\tau_m}\le C(B)\,\eps_{m-1}^{4\delta}\,.
\end{equation*}
So the left side of~\eqref{e.quotient} is at most~$C(B)\eps_{m-1}^\delta$. By~\eqref{e.ell} and the first identity in~\eqref{e.identities},
\begin{equation*}
 e^{\ell_{m-1}+\ell_m}=\frac{\kappa_{m-1}\kappa_m}{\frac9{80}\,\eps_m^{2\beta}}\,\Bigl(\frac{\eps_m}{\eps_{m-1}^q}\Bigr)^{\beta-\gamma}\,.
\end{equation*}
By~\eqref{e.rounding}, the last factor differs from one by at most~$C\eps_{m-1}$. This proves~\eqref{e.flip}.

\emph{Step 3.} We choose~$\Lambda_0$ and conclude for $m\le M$. The numbers~$B$ and~$C(B)$ do not depend on~$\Lambda$, and $\eps_j\le\Lambda^{-j}$. We can therefore choose $\Lambda_0(\alpha,q,\zeta)\ge128$ such that, for $\Lambda\ge\Lambda_0$,
\begin{equation*}
 C(B)\sum_{j\ge1}\eps_j^\delta\le C(B)\sum_{j\ge1}\Lambda^{-j\delta}\le\frac12\,.
\end{equation*}
Then the right side of~\eqref{e.flip} is at most~$\nf12$. If $|e^y-1|\le a\le\nf12$, then $|y|\le2a$. Hence, whenever $|\ell_m|\le B+1$,
\begin{equation*}
 |\ell_{m-1}|\le|\ell_m|+2C(B)\,\eps_{m-1}^\delta\,.
\end{equation*}
We start from $|\ell_{M-1}|\le B$ and go down the levels. By induction, for $1\le m<M$,
\begin{equation*}
 |\ell_m|\le B+2C(B)\sum_{j=m}^{M-2}\eps_j^\delta\le B+1\,,
\end{equation*}
and this is the power law.

As in Step~2, the power law bounds the second error in~\eqref{e.AVrec} by~$C\eps_{m-1}^{4\delta}$ for $2\le m<M$. The same bound holds for $m=M$, because $\kappa\ge\nf12\eps_M^{\beta-\gamma}\ge\nf12\eps_M^{\beta+\gamma}$. This
proves~\eqref{e.kapparec}.

\emph{Step 4.} We consider the levels $m>M$. Here~$\kappa$ is at least $\nf12\eps_M^{\beta-\gamma}\ge\nf12\eps_{m-1}^{\beta-\gamma}$, and by the first identity in~\eqref{e.identities},
\begin{equation*}
 \frac{\eps_m^\beta}\kappa\le C\eps_{m-1}^{q\beta-\beta+\gamma}=C\eps_{m-1}^{(q+2)\gamma}\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The lengths and the matrix \texorpdfstring{$\Gamma_m$}{Gamma}}\label{ss.scales.lengths}

Part~(b) follows from part~(a) by comparing exponents. One fact replaces a distinction of the levels below, at and above~$M$: for every $m\ge1$,
\begin{equation}\label{e.kappalow}
 \kappa_m\ge c\,\eps_m^{\beta+\gamma}\qquad\text{and}\qquad\kappa_{m-1}\le C\eps_m^{-2\gamma}\,\kappa_m\,.
\end{equation}
For $m<M$, the first bound is the power law. For $m\ge M$, we have $\kappa_m=\kappa\ge\nf12\eps_M^{\beta-\gamma}$, which is at least~$\nf12\eps_m^{\beta+\gamma}$. The second bound is trivial for $m>M$. For $m\le M$, it follows from the first one
and from~\eqref{e.Jbound}.

\begin{proof}[Proof of Proposition~\ref{p.scales}\textup{(b)}]
Let $m\ge2$. The number~$c_0$ in the definition~\eqref{e.lengths} of~$\lambda_m$ depends on~$\alpha$ and~$q$ only. By~\eqref{e.kappalow},
\begin{equation}\label{e.lambdalow}
 \lambda_m\ge c\min\bigl\{\eps_m,\bigl(\eps_m^{\beta+\gamma}\,\eps_m^{2-\beta}\bigr)^{\nf12}\bigr\}=c\,\eps_m^{1+\nf\gamma2}\,.
\end{equation}
This holds for $m=1$ as well. The length~$\rho_m$ is the smaller one of~$\lambda_{m-1}$ and~$(\kappa_{m-1}h_m)^{\nf12}$. The first is bounded below by~\eqref{e.lambdalow} at level $m-1$. For the second, we use~\eqref{e.kappalow} at level $m-1$
and~\eqref{e.times}:
\begin{equation*}
 (\kappa_{m-1}h_m)^{\nf12}\ge c\,\bigl(\eps_{m-1}^{\beta+\gamma}\,\eps_{m-1}^{2-\beta+2\delta}\bigr)^{\nf12}=c\,\eps_{m-1}^{1+\nf\gamma2+\delta}\,.
\end{equation*}
This is the lower bound for~$\rho_m$.

We turn to the size~$\ebar_m$ of the first corrector. By the second bound in~\eqref{e.kappalow},
\begin{equation}\label{e.ebarup}
 \ebar_m=\eps_m\Bigl(\frac{\kappa_{m-1}}{\kappa_m}\Bigr)^{\nf12}\le C\eps_m^{1-\gamma}\,.
\end{equation}
The second identity in~\eqref{e.identities} and the lower bound for~$\rho_m$ now give
\begin{equation*}
 \ebar_m\le C\eps_{m-1}^{q(1-\gamma)}=C\eps_{m-1}^{3\delta}\,\eps_{m-1}^{1+\nf\gamma2+\delta}\le C\eps_{m-1}^{3\delta}\rho_m\,.
\end{equation*}
In the same way, \eqref{e.ebarup} and the third identity in~\eqref{e.identities} give
\begin{equation*}
 \eps_m^{-s}\,\ebar_m\le C\eps_m^{1-s-\gamma}\le C\eps_{m-1}^{q(1-s-\gamma)}=C\eps_{m-1}^{1-s+\mu}\,.
\end{equation*}
Finally, by~\eqref{e.kappalow}, \eqref{e.times} and the fourth identity,
\begin{equation*}
 \frac{\eps_m^2}{\kappa_m\tau_m}\le C\,\frac{\eps_m^{2-\beta-\gamma}}{\tau_m}\le C\eps_{m-1}^{(2-\beta+8\delta)-(2-\beta+4\delta)}=C\eps_{m-1}^{4\delta}\,.\qedhere
\end{equation*}
\end{proof}

It remains to bound the matrix~$\Gamma_m$, the integral of the deviation of~$\J_m$ from its mean. In~\eqref{e.J}, the term of a pulse contains the cutoff of this pulse only. The matrix~$\J_m$ therefore has no memory from one pulse to the next.
Away from the quiet margins all pulses are equal, and there~$\J_m$ coincides with a matrix of the short period~$4\tau_m$. The integral of such a matrix, minus its mean, is at most a multiple of~$\tau_m$. The main contribution
to~$\Gamma_m$ comes from the quiet margins, which last for a time of order~$\tau_m'$.

\begin{proof}[Proof of Proposition~\ref{p.scales}\textup{(c)}]
For $m>M$ we have $\J_m=\kappa I$ and $\Gamma_m=0$. Let $2\le m\le M$. We first show that~$\J_m$ is $4h_m$-periodic and that its mean over a period is~$\kappa_{m-1}I$.

As we saw in Subsection~\ref{ss.diffusivities}, a translation of time by~$2h_m$ maps blocks to blocks, and it changes the number of every slot by two modulo four, because~$h_m/\tau_m$ is the square of an integer in $4\Z+1$. So it maps every pulse to a
pulse of the other direction, and it exchanges the two entries of the diagonal matrix~$\J_m$. Two such translations leave~$\J_m$ unchanged, and the two entries have the same mean over four blocks, which is~$\kappa_{m-1}$ by~\eqref{e.J}.

Hence~$\Gamma_m$ is diagonal and $4h_m$-periodic. It vanishes at~$-\nf12h_m$ by definition, and so at all anchors.

We compare~$\J_m$ with the matrix which the pulses would produce if there were no quiet margins. If the first two factors in~\eqref{e.cutoff} are equal to one during the whole pulse~$k$, this pulse contributes $g(t-k\tau_m)\,e_{(k)}\otimes e_{(k)}$ to the sum in~\eqref{e.J}, where
\begin{equation*}
 g(t)=2\pi^2\eps_m^{2\beta-2}\,\zeta\Bigl(\frac t{\tau_m}\Bigr)\int_{-\infty}^te^{-4\pi^2\kappa_m(t-t')/\eps_m^2}\,\zeta\Bigl(\frac{t'}{\tau_m}\Bigr)\dd t'
\end{equation*}
is the same function for all pulses. Let
\begin{equation*}
 P(t)=\kappa_mI+\sum_{k\in2\Z+1}g(t-k\tau_m)\,e_{(k)}\otimes e_{(k)}\,.
\end{equation*}
This matrix is $4\tau_m$-periodic. A period contains one pulse of each direction, so that its mean is~$\overline pI$ with a number~$\overline p$. As in~\eqref{e.Jbound}, both $\J_m-\kappa_mI$ and $P-\kappa_mI$ are diagonal with entries between zero
and $\eps_m^{2\beta}/(2\kappa_m)$.

The first two factors in~\eqref{e.cutoff} are equal to one at a distance of at least~$2\tau_m'$ from the ends of the block, and a pulse lasts at most~$\nf43\tau_m$. Since $9\tau_m\le\tau_m'$, the matrices~$\J_m$ and~$P$ differ only within the distance~$3\tau_m'$
from the ends of the blocks. A period of~$\J_m$ consists of four blocks, and thus
\begin{equation}\label{e.JP}
 \int_{-h_m/2}^{7h_m/2}|\J_m(t)-P(t)|\dd t\le24\,\tau_m'\cdot\frac{\eps_m^{2\beta}}{2\kappa_m}\,.
\end{equation}
Since~$4h_m$ is a multiple of~$4\tau_m$, the mean of~$P$ over this interval is~$\overline pI$, and that of~$\J_m$ is~$\kappa_{m-1}I$. Hence~$4h_m|\kappa_{m-1}-\overline p|$ is also bounded by the right side of~\eqref{e.JP}.

The integral of $P-\overline pI$ over a period~$4\tau_m$ vanishes. Over any interval, it is therefore at most
\begin{equation*}
 4\tau_m\cdot\frac{\eps_m^{2\beta}}{2\kappa_m}\,.
\end{equation*}
By periodicity, it suffices to bound~$\Gamma_m(t)$ for $-\nf12h_m\le t\le\nf72h_m$. We split
\begin{equation*}
 \Gamma_m(t)=\int_{-h_m/2}^t(\J_m-P)\dd t'+\int_{-h_m/2}^t(P-\overline pI)\dd t'+\bigl(t+\tfrac12h_m\bigr)(\overline p-\kappa_{m-1})I
\end{equation*}
and add the three bounds:
\begin{equation*}
 |\Gamma_m(t)|\le C\tau_m'\,\frac{\eps_m^{2\beta}}{\kappa_m}\,.
\end{equation*}
By~\eqref{e.kappalow} and the first identity in~\eqref{e.identities}, the last quotient is at most $C\eps_m^{\beta-\gamma}\le C\eps_{m-1}^{\beta+\gamma}$. With~\eqref{e.times} and the lower bound for~$\rho_m$ in~\eqref{e.lengthbounds},
\begin{equation*}
 |\Gamma_m(t)|\le C\eps_{m-1}^{2-\beta+3\delta}\,\eps_{m-1}^{\beta+\gamma}=C\eps_{m-1}^\delta\,\bigl(\eps_{m-1}^{1+\nf\gamma2+\delta}\bigr)^2\le C\eps_{m-1}^\delta\rho_m^2\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The H\"older exponent of the velocity field}\label{ss.holder}

By~\cite[Corollary~2.3]{AV}, the velocity field~$\b$ is H\"older continuous with every exponent smaller than~$\alpha$. The bounds of~\cite{AV} for the velocity fields~$\b_m$ also give the exponent~$\alpha$ itself. To see
this, one splits the levels at the distance of the two points, which lies between two successive wavelengths. For the coarse levels one uses the derivatives, for the fine levels the size.

\begin{lemma}[H\"older continuity]\label{l.holder}
There is $C(\alpha,q,\zeta)$ such that, for all $t,t'\in\R$ and $x,x'\in\R^2$,
\begin{equation*}
 |\b(t,x)-\b(t',x')|\le C\bigl(|t-t'|+|x-x'|\bigr)^\alpha\,.
\end{equation*}
\end{lemma}

\begin{proof}
We use the following bounds of~\cite[Proposition~2.2, (2.62) and~(2.72)]{AV}. They hold for our values of~$q$, by the remark on this parameter in Subsection~\ref{ss.recursion}. For $m\ge1$,
\begin{equation*}
 \|\b_m-\b_{m-1}\|_{L^\infty}\le C\eps_m^\alpha\qquad\text{and}\qquad\|\partial_t\b_m\|_{L^\infty}+\|\nabla\b_m\|_{L^\infty}\le C\eps_m^{\alpha-1}\,.
\end{equation*}
The wavelengths decrease at least geometrically. The first bound therefore implies that $\b_m\to\b$ uniformly, with
\begin{equation*}
 \|\b-\b_{m-1}\|_{L^\infty}\le C\sum_{j\ge m}\eps_j^\alpha\le C\eps_m^\alpha\qquad(m\ge1)\,.
\end{equation*}
For $m=1$, this is a bound for~$\b$ itself, because $\b_0=0$.

Let $a=|t-t'|+|x-x'|$, which we may assume to be positive. If $a\ge1$, the claim follows from the bound for~$\b$. If $a<1$, let $m\ge1$ be the least level with $\eps_m\le a$, so that $\eps_m\le a<\eps_{m-1}$. We use the derivatives of~$\b_{m-1}$, which vanishes if $m=1$,
and the size of $\b-\b_{m-1}$:
\begin{align*}
 |\b(t,x)-\b(t',x')|&\le|\b_{m-1}(t,x)-\b_{m-1}(t',x')|+2\|\b-\b_{m-1}\|_{L^\infty}\\
 &\le C\eps_{m-1}^{\alpha-1}a+C\eps_m^\alpha\le Ca^\alpha\,.
\end{align*}
The last inequality holds because $\alpha-1<0$.
\end{proof}
\section{The energy estimate and the structure of a perturbation}\label{s.energy}

When a level is homogenized, the coefficients of its perturbation are differentiated many times, and at the next level again. A finite number of derivatives would be used up after finitely many levels. The coefficients are therefore analytic functions of the velocity field, as an observer sees it who moves with a particle. This section shows how the
field seen in this way changes from level $m-1$ to level~$m$, and that the coefficients have derivatives of all orders. It also shows that the equation of a level is well posed and satisfies an energy estimate with constant one. Of Section~\ref{s.flows} it uses only Lemma~\ref{l.times}. The results on the velocity field and on the coefficients are used to homogenize one level, in
Sections~\ref{s.lift} and~\ref{s.closure}, and the energy estimate is used from Section~\ref{s.comparison} on.

\subsection{Local flows}\label{ss.localflows}

A coefficient of a perturbation is a function of the velocity field seen from a point. The correctors of Section~\ref{s.lift} follow a particle during a pulse and compare the coefficients at neighboring points. They look at the field from
nearby points at nearby times. We show in this subsection that a field seen from such a point is again of the kind described in Definition~\ref{d.fields}, with the same constant~$64$, on a domain which is smaller but large enough.

The reason is that the coarse flow barely deforms anything during a block, by~\eqref{e.shorttime}: two nearby particles barely change their relative position.

The definition~\eqref{e.seen} has a meaning for real~$w$ only. For complex~$w$, $\b_m^{t,x}$ denotes the holomorphic extension, as far as it exists. The extension is unique, so an identity between such fields can be checked at real~$w$.
Continuity can be checked there as well, because a bounded sequence of holomorphic functions which converges at the real points converges locally uniformly, by Montel's theorem.

For $m\ge1$, let~$\Bset_{m-1}'$ be the set of maps with the properties of the elements of~$\Bset_{m-1}$, but defined only for $|\sigma|\le\nf35h_m$ and $|w|<\nf17\eps_m$, with the same topology. This domain is smaller than that
of~$\Bset_{m-1}$, since $\eps_m\le\nf1{128}\,\eps_{m-1}$. A continuous family of pairs, such as~$(v_\omega,w_\omega)$ with $w_\omega\in\C^2$, is called holomorphic if both components are holomorphic in~$\omega$.

The numbers below only serve to nest such domains into each other; they are collected in Table~\ref{t.domains}.

\begin{table}[!htb]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\hline
radius in space&radius in time&used for\\\hline
$\nf1{16}\,\eps_{m-1}$&$h_m$&the fields in $\Bset_{m-1}$\\
$\nf1{20}\,\eps_{m-1}$&$h_m$&starting points of their trajectories (Lemma~\ref{l.flow})\\
$\nf1{40}\,\eps_{m-1}$&$3\tau_m$&points from which such a field is seen (Lemma~\ref{l.flow}(c))\\
$\nf1{50}\,\eps_{m-1}$, $\nf1{100}\,\eps_{m-1}$&$\nf{61}{48}\,\tau_m$&the variable~$y$ of a chart, and the coefficients in it (Section~\ref{s.lift})\\
$\nf1{200}\,\eps_{m-1}$&&the variable~$x$ (Section~\ref{s.closure})\\
$\nf17\,\eps_m$&$\nf35\,h_m$&the fields in $\Bset_{m-1}'$\\
$\nf1{16}\,\eps_m$&$h_{m+1}$&the fields in $\Bset_m$\\\hline
\end{tabular}
\caption{The domains in the passage from level $m-1$ to level~$m$, ordered by their radius in space. The second column gives the largest distance in time from the center.}
\label{t.domains}
\end{table}

For~$v$ in one of these two sets, we denote by~$X_v(\sigma,w,\sigma')$ the position at time~$\sigma$ of the trajectory of~$v$ which is at~$w$ at time~$\sigma'$. For the field $v=\b_{m-1}^{t,x}$, these are the trajectories of~$\b_{m-1}$ in the
frame which moves with the point~$x$. For real~$w$, as long as the right side is defined,
\begin{equation}\label{e.moving}
 X_{m-1}\bigl(t+\sigma,\,X_{m-1}(t+\sigma',x,t)+w,\,t+\sigma'\bigr)=X_{m-1}(t+\sigma,x,t)+X_v(\sigma,w,\sigma')\,,
\end{equation}
because by~\eqref{e.seen} both sides are trajectories of~$\b_{m-1}$, as functions of~$\sigma$, and they agree at $\sigma=\sigma'$.

An element~$v$ of~$\Bset_{m-1}$ can itself be seen from a particle, which is at the point $w'\in\C^2$ at the time~$\sigma'$. We need this for $|w'|\le\nf1{40}\,\eps_{m-1}$ and $|\sigma'|\le3\tau_m$, the length of the slot of a pulse together
with the two empty slots next to it. The \emph{field~$v$ seen from $(\sigma',w')$} is
\begin{equation*}
 v^{\sigma',w'}(\sigma,w)=v\bigl(\sigma'+\sigma,X_v(\sigma'+\sigma,w',\sigma')+w\bigr)-v\bigl(\sigma'+\sigma,X_v(\sigma'+\sigma,w',\sigma')\bigr)\,.
\end{equation*}

\begin{lemma}[Local flows]\label{l.flow}
Let $m\ge1$ and $v\in\Bset_{m-1}$. In \textup{(a)} and~\textup{(b)}, $|\sigma|,|\sigma'|\le h_m$ and $|w|\le\nf1{20}\,\eps_{m-1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The trajectory exists and stays in the domain of~$v$, $X_v(\sigma,0,\sigma')=0$, $\det\nabla X_v=1$, and
\begin{equation*}
 |\nabla X_v-I|\le2^{-17}\,\eps_{m-1}^{2\delta}\,,\qquad \eps_{m-1}^{j-1}\,|\nabla^jX_v|\le C(j)\,\eps_{m-1}^{2\delta}\quad(j\ge2)\,.
\end{equation*}
\item $X_v$ is continuous in $(\sigma,w,\sigma',v)$, and holomorphic in~$w$ and along holomorphic families~$(v_\omega,w_\omega)$.
\item For $|\sigma'|\le3\tau_m$ and $|w'|\le\nf1{40}\,\eps_{m-1}$, $v^{\sigma',w'}\in\Bset_{m-1}'$. It is continuous in $(\sigma',w',v)$ and holomorphic along holomorphic families~$(v_\omega,w'_\omega)$. For $v=\b_{m-1}^{t,x}$ and $w'\in\R^2$, it is the restriction of
\begin{equation*}
 \b_{m-1}^{t+\sigma',x'}\,,\qquad x'=X_{m-1}(t+\sigma',x,t)+w'\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
The trajectories are the fixed points of a contraction, whose factor is small uniformly in all parameters. Cauchy's estimate then bounds the higher derivatives.

Let $v\in\Bset_{m-1}$. By~\eqref{e.fields}, $v(\sigma,\cdot)$ vanishes at zero and has the Lipschitz constant~$64\,\eps_{m-1}^{\beta-2}$. The times~$\sigma$ and~$\sigma'$ differ by at most~$2h_m$, and by~\eqref{e.shorttime}
\begin{equation*}
 64\,\eps_{m-1}^{\beta-2}\cdot2h_m\le2^{-18}\,\eps_{m-1}^{2\delta}\,.
\end{equation*}
Let $|w|\le\nf1{17}\,\eps_{m-1}$. By this bound, the Picard map
\begin{equation*}
 X(\sigma)\mapsto w+\int_{\sigma'}^\sigma v\bigl(\sigma'',X(\sigma'')\bigr)\dd\sigma''
\end{equation*}
is a contraction with the factor~$2^{-18}$ on the continuous functions $X:[-h_m,h_m]\to\C^2$ with
\begin{equation*}
 |X|\le\bigl(1+2^{-17}\bigr)|w|<\nf1{16}\,\eps_{m-1}\,.
\end{equation*}
Its fixed point is the trajectory. So~$X_v$ exists and stays in the domain of~$v$, and the trajectory through zero is constant.

We prove~(b). Since the factor does not depend on the parameters, the Picard iterates converge uniformly in $(\sigma,w,\sigma',v)$. They are continuous in these variables, and so is~$X_v$. Along a holomorphic family, $v_\omega(\sigma,w)$ is holomorphic
in~$(\omega,w)$, because a continuous function which is holomorphic in each variable is holomorphic. Hence all Picard iterates are holomorphic in~$\omega$, and so is their limit. The holomorphy in~$w$ is a special case.

For~(a), it remains to bound the derivatives. The matrix~$\nabla X_v$ is the identity at $\sigma=\sigma'$ and solves
\begin{equation*}
 \partial_\sigma\nabla X_v=(\nabla v)(\sigma,X_v)\,\nabla X_v\,.
\end{equation*}
Its determinant is constant, since~$v$ is divergence free. By Gronwall's inequality and the first display,
\begin{equation*}
 |\nabla X_v-I|\le\exp\bigl(2^{-18}\,\eps_{m-1}^{2\delta}\bigr)-1\le2^{-17}\,\eps_{m-1}^{2\delta}\,.
\end{equation*}
This holds for all $|w|\le\nf1{17}\,\eps_{m-1}$. For $|w|\le\nf1{20}\,\eps_{m-1}$, Cauchy's estimate for the holomorphic function $\nabla X_v-I$ on balls of radius~$\nf1{200}\,\eps_{m-1}$ gives the bounds for $j\ge2$.

We prove~(c). By~\eqref{e.scales}, $h_m\ge25\tau_m$. For $|\sigma|\le\nf35h_m$, the time $\sigma'+\sigma$ is therefore in $[-h_m,h_m]$. By~(a), for $|w|<\nf17\eps_m$,
\begin{equation*}
 \bigl|X_v(\sigma'+\sigma,w',\sigma')+w\bigr|\le\Bigl(\frac{1+2^{-17}}{40}+\frac1{7\cdot128}\Bigr)\eps_{m-1}<\frac{\eps_{m-1}}{16}\,.
\end{equation*}
So~$v^{\sigma',w'}$ is defined on the domain of~$\Bset_{m-1}'$. It vanishes at $w=0$, and its gradient is that of~$v$ at another point. Hence it is divergence free and satisfies the bound in~\eqref{e.fields}, with the same constant. The
continuity and the holomorphy follow from~(b) by composition.

For the last assertion, \eqref{e.moving}, with~$w'$ in place of~$w$, gives the trajectory of~$\b_{m-1}$ through $(t+\sigma',x')$. We insert it into~\eqref{e.seen} and obtain the assertion for real~$w$. Since~$v^{\sigma',w'}$ is holomorphic in~$w$, it is the extension
of~$\b_{m-1}^{t+\sigma',x'}$ to complex~$w$.
\end{proof}

The fields in~$\Bset_{m-1}'$ have the same bound on a ball whose radius is comparable with~$\eps_m$. Their flow is as close to the identity as before, but on a smaller ball.

\begin{lemma}[Flows near the origin]\label{l.origin}
Let $m\ge1$ and $v\in\Bset_{m-1}'$. For $|\sigma|,|\sigma'|\le\nf35h_m$ and $|w|\le\nf1{10}\,\eps_m$, the assertions \textup{(a)} and~\textup{(b)} of Lemma~\ref{l.flow} hold, with~$\eps_m^{j-1}$ in place of~$\eps_{m-1}^{j-1}$ in the bounds of the derivatives
of order $j\ge2$.
\end{lemma}

\begin{proof}
The times differ by less than~$2h_m$, and the constant in the bound for~$\nabla v$ is the same. So the proof of Lemma~\ref{l.flow} applies, with two other radii. A trajectory with $|w|\le\nf18\eps_m$ stays in the ball of radius~$\nf17\eps_m$, and Cauchy's estimate
is used on balls of radius~$\nf1{40}\,\eps_m$.
\end{proof}

\subsection{From one level to the next}\label{ss.extension}

Within the time~$h_{m+1}$ of a given time, at most one pulse of level~$m$ is active. By~\eqref{e.stream}, the field~$\b_m$ seen from a point is therefore the field~$\b_{m-1}$ seen from this point plus one shear flow. The shear flow is determined
by its number~$k$ and its phase at the point.

We first compute it for the true field. Let $v=\b_{m-1}^{t,x}$, let~$|\sigma|$ and $|t_{m,k}-t|$ be at most~$\nf35h_m$, and suppose that no pulse of level~$m$ except possibly pulse~$k$ is active at the time~$t+\sigma$. The sine in~\eqref{e.stream} is evaluated at the position at the time~$t_{m,k}$. By~\eqref{e.moving}, a particle which is at $X_{m-1}(t+\sigma,x,t)+w$ at the time~$t+\sigma$ has at the time~$t_{m,k}$ the position
\begin{equation*}
 X_{m-1}(t_{m,k},x,t)+X_v(t_{m,k}-t,w,\sigma)\,.
\end{equation*}
The first term determines the phase~$z$ of the pulse at the point~$(t,x)$,
\begin{equation}\label{e.phase}
 z=\frac1{\eps_m}\,e_{(k)}^\perp\cdot X_{m-1}(t_{m,k},x,t)\,.
\end{equation}
The second term depends on~$v$ only. In the frame which moves with~$x$, the stream function of the pulse is thus
\begin{equation}\label{e.pulseseen}
 \psi(\sigma,w)=\eps_m^\beta\,\zeta_{m,k}(t+\sigma)\sin\Bigl(2\pi z+\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot X_v(t_{m,k}-t,w,\sigma)\Bigr)\,,
\end{equation}
and~\eqref{e.stream} and~\eqref{e.seen} give, for real~$w$,
\begin{equation}\label{e.frame}
 \b_m\bigl(t+\sigma,X_{m-1}(t+\sigma,x,t)+w\bigr)=\b_{m-1}\bigl(t+\sigma,X_{m-1}(t+\sigma,x,t)\bigr)+\bigl(v+\nabla^\perp\psi\bigr)(\sigma,w)\,.
\end{equation}

Up to a function of time, the field~$\b_m$ in this frame is $v+\nabla^\perp\psi$. The pulse moves the origin, and~$\b_m$ is seen from the particle which was there at $\sigma=0$. So the point of view has to follow the new trajectory.

This leads to the following map. We treat the phase as an independent complex variable. The stream function~\eqref{e.pulseseen} makes sense for every $v\in\Bset_{m-1}'$ and for every complex number~$z$ with $|\Im z|<\nf1{16}$. Let~$w_0$ be the trajectory of $v+\nabla^\perp\psi$ with $w_0(0)=0$. For
$|\sigma|\le h_{m+1}$ and $|w|<\nf1{16}\eps_m$ we define
\begin{equation}\label{e.E}
 E_{m,k}(t,v,z)(\sigma,w)=\bigl(v+\nabla^\perp\psi\bigr)\bigl(\sigma,w_0(\sigma)+w\bigr)-\bigl(v+\nabla^\perp\psi\bigr)\bigl(\sigma,w_0(\sigma)\bigr)\,.
\end{equation}

\begin{lemma}[Extension]\label{l.extension}
For every $m\ge0$ and $(t,x)\in\R\times\R^2$, $\b_m^{t,x}\in\Bset_m$. Let $m\ge m_0$, let~$k$ be odd and $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$. The formula~\eqref{e.E} defines a map
\begin{equation*}
 E_{m,k}(t,\cdot,\cdot):\ \Bset_{m-1}'\times\{z\in\C:|\Im z|<\tfrac1{16}\}\to\Bset_m\,,
\end{equation*}
continuous in $(t,v,z)$ and $1$-periodic in~$z$, which maps holomorphic families to holomorphic families. For every $x\in\R^2$, with the restriction
of~$\b_{m-1}^{t,x}$ to the domain of~$\Bset_{m-1}'$ on the right side,
\begin{equation}\label{e.extension}
 \b_m^{t,x}=E_{m,k}\Bigl(t,\ \b_{m-1}^{t,x},\ \frac1{\eps_m}\,e_{(k)}^\perp\cdot X_{m-1}(t_{m,k},x,t)\Bigr).
\end{equation}
If~$z$ is real and~$v$ is real at real~$w$, so is $E_{m,k}(t,v,z)$. If $\zeta_{m,k}=0$ on $[t-h_{m+1},t+h_{m+1}]$, then $E_{m,k}(t,v,z)$ is the restriction of~$v$.
\end{lemma}

The map has to reproduce the constant~$64$ of~\eqref{e.fields}. The new pulse contributes at most $53\,\eps_m^{\beta-2}$ to the gradient. The coarse field contributes at most $64\,\eps_{m-1}^{\beta-2}$, which is less than
$3\,\eps_m^{\beta-2}$. 

The map needs the coarse field only on a ball of radius~$\nf17\eps_m$, whereas this field is given on a ball of radius~$\nf1{16}\eps_{m-1}$, which is more than fifty times larger. So the map also applies to the coarse field seen from nearby points, by Lemma~\ref{l.flow}(c). No part of the domain is lost from one level to the next, and this is why infinitely many levels are possible.

\begin{proof}
The crux is the bound for the gradient of the new field. We prove it first, at every level $m\ge1$, and deduce from it by induction that $\b_m^{t,x}\in\Bset_m$. Then we verify the properties of the map~$E_{m,k}$.

\emph{Step 1.} We bound the gradient of the new field. Let $m\ge1$, $v\in\Bset_{m-1}'$ and $|\Im z|<\nf1{16}$, and let~$|\sigma|$ and $|t_{m,k}-t|$ be at most~$\nf35h_m$. We show that, for $|w|\le(\nf1{16}+2^{-22})\eps_m$,
\begin{equation}\label{e.newgradient}
 |\nabla v|+|\nabla\nabla^\perp\psi|\le56\,\eps_m^{\beta-2}\,.
\end{equation}
For the coarse field we use that $\eps_m\le\nf1{128}\,\eps_{m-1}$ and $2-\beta>\nf23$:
\begin{equation*}
 |\nabla v|\le64\,\eps_{m-1}^{\beta-2}\le64\cdot128^{-\frac23}\,\eps_m^{\beta-2}<3\,\eps_m^{\beta-2}\,.
\end{equation*}

For the pulse, let $p=\nabla\bigl(e_{(k)}^\perp\cdot X_v(t_{m,k}-t,\cdot,\sigma)\bigr)$. With the sine and the cosine of the argument in~\eqref{e.pulseseen},
\begin{equation*}
 \nabla^2\psi=\zeta_{m,k}(t+\sigma)\bigl(-4\pi^2\,\eps_m^{\beta-2}\,\sin(\cdot)\,p\otimes p+2\pi\,\eps_m^{\beta-1}\cos(\cdot)\,\nabla p\bigr)\,.
\end{equation*}
By Lemma~\ref{l.origin}, $|p|\le1+2^{-17}$. The second term contains the curvature of the coarse flow. Around~$w$, the disks of radius~$\nf1{30}\,\eps_m$ in all complex directions lie in the ball of Lemma~\ref{l.origin}, since $\nf1{16}+2^{-22}+\nf1{30}<\nf1{10}$. Cauchy's estimate
for $\nabla X_v-I$ on these disks gives
\begin{equation*}
 |\nabla p|\le\frac{30}{\eps_m}\,2^{-17}\le\frac{2^{-12}}{\eps_m}\,.
\end{equation*}
The argument is not real, because~$z$ and~$w$ are not. Its imaginary part is at most
\begin{equation*}
 2\pi\Bigl(\frac1{16}+\bigl(1+2^{-17}\bigr)\Bigl(\frac1{16}+2^{-22}\Bigr)\Bigr)\le\frac\pi4+2^{-17}\,.
\end{equation*}
Hence the sine and the cosine are bounded by $\cosh(\nf\pi4+2^{-17})<1.325$. The matrix~$\nabla\nabla^\perp\psi$ is~$\nabla^2\psi$ up to a rotation. Since $0\le\zeta_{m,k}\le1$, the pulse contributes at most
\begin{equation*}
 |\nabla\nabla^\perp\psi|\le1.325\,\Bigl(4\pi^2\bigl(1+2^{-17}\bigr)^2+2\pi\,2^{-12}\Bigr)\eps_m^{\beta-2}<53\,\eps_m^{\beta-2}\,.
\end{equation*}

\emph{Step 2.} We show by induction on~$m$ that $\b_m^{t,x}\in\Bset_m$ for all~$(t,x)$. This holds for $m=0$, because $\b_0=0$. Let $m\ge1$, and suppose that it holds for $m-1$. By~\eqref{e.seen}, it suffices to extend
$w\mapsto\b_m(t,x+w)$, for every time~$t$ and every real point~$x$, to a holomorphic function on the ball $|w|<\nf1{16}\eps_m$ with a gradient of size at most~$64\,\eps_m^{\beta-2}$. The extension is then divergence free, and it is continuous in time,
because this can be checked at real~$w$.

Pulse~$k$ is active only for $|t-k\tau_m|<\nf23\tau_m$, and only odd slots carry pulses. So at most one pulse is active at the time~$t$. If there is none, then $\b_m=\b_{m-1}$ at this time, and the claim follows from the induction hypothesis. If pulse~$k$ is active,
the time~$t$ lies in its block, so that $|t-t_{m,k}|\le\nf12h_m$. By~\eqref{e.frame} with $\sigma=0$,
\begin{equation*}
 \b_m(t,x+w)=\b_{m-1}(t,x)+\bigl(v+\nabla^\perp\psi\bigr)(0,w)\,,\qquad v=\b_{m-1}^{t,x}\in\Bset_{m-1}\,,
\end{equation*}
with the real phase~\eqref{e.phase}. The right side is holomorphic in~$w$, and Step~1 bounds its gradient. We have used only~\eqref{e.shorttime} and $\eps_m\le\nf1{128}\,\eps_{m-1}$, which hold from the first level on. No condition on~$m_0$ enters
here.

\emph{Step 3.} We show that~$E_{m,k}(t,v,z)$ is defined and belongs to~$\Bset_m$. Let $m\ge m_0$, and let~$t$ and~$k$ be as in the lemma. By Lemma~\ref{l.times}, $|t_{m,k}-t|\le\nf35h_m$ and, if~$m_0$ is large enough,
\begin{equation}\label{e.window}
 h_{m+1}\le\nf1{48}\,\tau_m\,.
\end{equation}
So all the times in~\eqref{e.pulseseen} are in the domain of~$v$. We have to bound the displacement~$w_0$ of the origin. Since~$v$ vanishes at $w=0$ and the trajectory of~$v$ through zero is constant, the field at the origin is at most
\begin{equation*}
 |\nabla^\perp\psi(\sigma,0)|\le2\pi\,\eps_m^{\beta-1}\bigl(1+2^{-17}\bigr)\cosh\Bigl(\frac\pi8\Bigr)<7\,\eps_m^{\beta-1}\,.
\end{equation*}
As long as $|w_0|\le2^{-22}\eps_m$, we have $|w_0'|\le8\,\eps_m^{\beta-1}$ by~\eqref{e.newgradient}. By~\eqref{e.shorttime} at level $m+1$,
\begin{equation*}
 |w_0(\sigma)|\le8\,\eps_m^{\beta-1}\,h_{m+1}\le2^{-22}\,\eps_m^{1+2\delta}<2^{-22}\,\eps_m\,.
\end{equation*}
Hence~$w_0$ never leaves this ball, and it exists for $|\sigma|\le h_{m+1}$. For $|w|<\nf1{16}\eps_m$, the points $w_0(\sigma)+w$ lie in the ball of Step~1. The map~\eqref{e.E} is therefore defined, continuous, and holomorphic and divergence free
in~$w$. It vanishes at $w=0$, and by~\eqref{e.newgradient} its gradient is at most~$56\,\eps_m^{\beta-2}$. So it belongs to~$\Bset_m$.

\emph{Step 4.} We prove the remaining properties. By Lemma~\ref{l.origin}, $\psi$ is continuous in all variables, including~$t$, $v$ and~$z$, and holomorphic along holomorphic families. By~\eqref{e.newgradient}
and~\eqref{e.shorttime}, the Picard iterates of~$w_0$ converge uniformly in all variables. So~$w_0$ inherits both properties, as in the proof of Lemma~\ref{l.flow}(b), and then so does~$E_{m,k}$. The periodicity in~$z$ and the reality can be read from~\eqref{e.pulseseen}. If~$\zeta_{m,k}$ vanishes on $[t-h_{m+1},t+h_{m+1}]$, then $\psi=0$. In this case $w_0=0$, because~$v$ vanishes at the origin, and~\eqref{e.E}
is~$v$.

For~\eqref{e.extension}, let~$v$ be the restriction of~$\b_{m-1}^{t,x}$, and let~$z$ be the phase~\eqref{e.phase}. For $|\sigma|\le h_{m+1}$, by~\eqref{e.window},
\begin{equation*}
 |t+\sigma-k\tau_m|\le\Bigl(\frac{61}{48}+\frac1{48}\Bigr)\tau_m<\frac43\,\tau_m\,.
\end{equation*}
The other odd slots are centered at a distance of at least~$2\tau_m$ from~$k\tau_m$, and their pulses are active for less than~$\nf23\tau_m$ on each side of the center. So only pulse~$k$ can be active at the time~$t+\sigma$, and~\eqref{e.frame} holds.
Here~$v$ and~$\psi$ are real at real~$w$, so~$w_0$ is real,
and $X_{m-1}(t+\sigma,x,t)+w_0(\sigma)$ is the trajectory of~$\b_m$ through~$(t,x)$. If we insert this trajectory and~\eqref{e.frame} into the definition~\eqref{e.seen} of~$\b_m^{t,x}$, the functions of time cancel. The result is~\eqref{e.E} at
real~$w$, and this proves~\eqref{e.extension}.
\end{proof}

\subsection{Charts}\label{ss.charts}

For~$k$ odd and $|t-t_{m,k}|\le\nf35h_m$, the \emph{chart} of pulse~$k$ is the map~$\Psi_k$, and~$\K_k$ is the matrix of the Laplacian in it:
\begin{equation}\label{e.chart}
 \Psi_k(t,y)=X_{m-1}(t,y,t_{m,k})\,,\qquad\K_k=(\nabla\Psi_k)^{-1}(\nabla\Psi_k)^{-\mathsf T}\,.
\end{equation}
The variable~$y$ is the position of a particle at the center of the block, and~$\Psi_k(t,y)$ is its position at time~$t$. Since the flow preserves area, a function~$u$ of~$x$ satisfies
\begin{equation*}
 (\Delta u)\circ\Psi_k=\nabla\cdot\bigl(\K_k\nabla(u\circ\Psi_k)\bigr)\,.
\end{equation*}
By Lemma~\ref{l.times}, the chart is defined for $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$, which is longer than the pulse. The next lemma says that it is close to the identity and varies on the wavelength~$\eps_{m-1}$.

\begin{lemma}[Charts]\label{l.chart}
Let $m\ge m_0$, let~$k$ be odd and $|t-t_{m,k}|\le\nf35h_m$. Then $\Psi_k(t,\cdot)$ is an area-preserving diffeomorphism of~$\R^2$ which commutes with the translations by~$\Z^2$, and
\begin{equation*}
 |\nabla\Psi_k-I|+|\K_k-I|\le C\eps_{m-1}^{2\delta}\,,\qquad\eps_{m-1}^{j-1}|\nabla^j\Psi_k|\le C(j)\,\eps_{m-1}^{2\delta}\quad(j\ge2)\,.
\end{equation*}
The bounds for~$\Psi_k$ also hold for its inverse $x\mapsto\Psi_k(t,\cdot)^{-1}(x)=X_{m-1}(t_{m,k},x,t)$. For $m\ge1$ and $j\ge1$,
\begin{equation}\label{e.bderiv}
 |\nabla^j\b_m|\le C(j)\,\eps_m^{\beta-1-j}\,.
\end{equation}
\end{lemma}

\begin{proof}
The field~$\b_{m-1}$ is divergence free, periodic and smooth in space, so its flow consists of area-preserving diffeomorphisms which commute with the translations by~$\Z^2$. To bound the derivatives of~$\Psi_k$ at a point~$y$, let
$v=\b_{m-1}^{t_{m,k},y}$ be the field seen from it at the center of the block. By Lemma~\ref{l.extension}, $v\in\Bset_{m-1}$. By~\eqref{e.moving}, for small real~$w$,
\begin{equation*}
 \Psi_k(t,y+w)=\Psi_k(t,y)+X_v(t-t_{m,k},w,0)\,.
\end{equation*}
So the derivatives of~$\Psi_k(t,\cdot)$ at~$y$ are those of~$X_v(t-t_{m,k},\cdot,0)$ at zero, and Lemma~\ref{l.flow}(a) bounds them. The bound for~$\K_k$ follows. For the inverse we exchange the roles of the two times and use the field seen
from~$(t,x)$.

For~\eqref{e.bderiv}, we note that $\nabla^j\b_m(t,x)$ is the derivative of order~$j$ of~$\b_m^{t,x}(0,\cdot)$ at zero. By Lemma~\ref{l.extension} and~\eqref{e.fields}, this function is at most~$4\,\eps_m^{\beta-1}$ on
the ball of radius~$\nf1{16}\eps_m$, and the bound is Cauchy's estimate.
\end{proof}

\subsection{The coefficients of a perturbation}\label{ss.coefficients}

We can now show that a bound for the functions~$G_d$ of Definition~\ref{d.operator} is a bound for all derivatives of the coefficients.

\begin{lemma}[Coefficients]\label{l.coefficients}
Let $m\ge m_0$. The coefficients of a perturbation of level~$m$ are $\Z^2$-periodic and continuous in $(t,x)$ with all their derivatives in~$x$, and
\begin{equation*}
 |\nabla^jA_{m,d}|\le C(j)\,\kappa_mr_{m+1}^{d-2}\,\eps_m^{\delta-j}\,.
\end{equation*}
At a time~$t$ with $\b_m=\b_{m-1}$ on $[t-h_{m+1},t+h_{m+1}]$,
\begin{equation*}
 |\nabla^jA_{m,d}|\le C(j)\,\kappa_mr_{m+1}^{d-2}\,\eps_m^\delta\,\eps_{m-1}^{-j}\,.
\end{equation*}
\end{lemma}

The function $x\mapsto G_d(t,\b_m^{t,x})$ extends holomorphically to a complex ball of radius~$c\eps_m$ around every point of~$\R^2$. If no pulse of level~$m$ is active, the radius is~$c\eps_{m-1}$. The bounds are Cauchy's estimates on
these balls.

\begin{proof}
Let $t\in\R$ and $x\in\R^2$, let $v=\b_{m-1}^{t,x}$, and let~$k$ be an odd number with $|t-k\tau_m|\le\tau_m$. For $w'\in\C^2$ with $|w'|<\nf1{40}\,\eps_m$ we consider the field~$v^{0,w'}$ of Lemma~\ref{l.flow}(c) and the number
\begin{equation*}
 z(w')=\frac1{\eps_m}\,e_{(k)}^\perp\cdot\bigl(X_{m-1}(t_{m,k},x,t)+X_v(t_{m,k}-t,w',0)\bigr)\,.
\end{equation*}
For real~$w'$, these are the field~$\b_{m-1}$ seen from~$(t,x+w')$ and the phase of the pulse at this point, by Lemma~\ref{l.flow}(c) and~\eqref{e.moving}. Hence, by~\eqref{e.extension},
\begin{equation*}
 \b_m^{t,x+w'}=E_{m,k}\bigl(t,v^{0,w'},z(w')\bigr)\,.
\end{equation*}

The right side is also defined for complex~$w'$. Indeed, $v^{0,w'}\in\Bset_{m-1}'$, and by Lemma~\ref{l.flow}(a) the imaginary part of~$z(w')$ is at most~$\nf1{39}$. By Lemmas~\ref{l.flow} and~\ref{l.extension}, the right side depends continuously on~$w'$ and holomorphically on
each component of~$w'$. Since~$G_d$ is analytic, the function
\begin{equation*}
 w'\mapsto G_d\bigl(t,E_{m,k}(t,v^{0,w'},z(w'))\bigr)
\end{equation*}
is holomorphic on the ball $|w'|<\nf1{40}\,\eps_m$. It is bounded by~$\sup|G_d|$, and for real~$w'$ it is~$G_d(t,\b_m^{t,x+w'})$. By Cauchy's estimate and~\eqref{e.perturbation},
\begin{equation*}
 |\nabla^jA_{m,d}(t,x)|\le C(j)\,\kappa_m\eps_m^{d-2-j}\,\sup|G_d|\le C(j)\,\kappa_mr_{m+1}^{d-2}\,\eps_m^{\delta-j}\,.
\end{equation*}

Suppose now that $\b_m=\b_{m-1}$ on $[t-h_{m+1},t+h_{m+1}]$. For real~$w'$, the field~$\b_m^{t,x+w'}$ is then the restriction of~$v^{0,w'}$ to the domain of~$\Bset_m$, and the map~$E_{m,k}$ is not needed. By Lemma~\ref{l.flow}(c), this restriction is defined for all complex~$w'$ with $|w'|<\nf1{40}\,\eps_{m-1}$ and is holomorphic in~$w'$. It belongs to~$\Bset_m$, because $\eps_{m-1}^{\beta-2}\le\eps_m^{\beta-2}$. So
$G_d(t,\b_m^{t,x+w'})$ extends holomorphically to the larger ball, with the same bound, and Cauchy's estimate gives the second assertion.

The coefficients are periodic, because $\b_m^{t,x}=\b_m^{t,x+n}$ for $n\in\Z^2$. The map $(t,x)\mapsto\b_m^{t,x}$ into~$\Bset_m$ is continuous. This can be checked at real~$w$, where it follows
from the continuity of~$\b_m$ and its flow. Since~$G_d$ is continuous, so are the coefficients. By interpolation with the bounds for the derivatives, all derivatives in~$x$ are continuous as well.
\end{proof}

\subsection{The energy estimate}\label{ss.energy}

The rest of the section is about solutions. We first compare the perturbation with the diffusion. The mollifier~\eqref{e.Sm} removes the frequencies with $r_m|D|\ge2$ and keeps those with $r_m|D|\le1$. Since $0\le\mathsf H\le1$, Parseval's identity gives, for $m\ge2$,
\begin{equation}\label{e.mollifier}
 \|\nabla^jS_mf\|\le\Bigl(\frac2{r_m}\Bigr)^{j}\|f\|\,,\qquad\|f-S_mf\|\le r_m^{\,j}\,\|\nabla^jf\|\qquad(j\ge0)\,.
\end{equation}
The first bound turns the additional derivatives in the perturbation into the weights of~\eqref{e.perturbation}. For $m\ge m_0$, $0\le n\le12N$ and $0<\rho\le\eps_m$,
\begin{equation}\label{e.smallflux}
 \Bigl\|\sum_{d=2}^NA_{m,d}\nabla^{d-1}S_{m+1}u\Bigr\|_{H^n_\rho}\le C\eps_m^\delta\,\kappa_m\,\|\nabla u\|_{H^n_\rho}\,.
\end{equation}
For $n=0$, both norms are those of~$L^2(\T^2)$. To prove~\eqref{e.smallflux}, we differentiate~$j$ times, $j\le n$, and consider the terms of Leibniz' rule with~$i$ derivatives on the coefficient. By Lemma~\ref{l.coefficients} and~\eqref{e.mollifier}, such a term
satisfies
\begin{equation*}
 \rho^j\,\bigl\|\nabla^iA_{m,d}\bigr\|_{L^\infty}\bigl\|\nabla^{d-2}S_{m+1}\nabla^{j-i}\nabla u\bigr\|\le C\eps_m^\delta\,\kappa_m\Bigl(\frac\rho{\eps_m}\Bigr)^i\rho^{j-i}\,\|\nabla^{j-i}\nabla u\|\,,
\end{equation*}
since the powers of~$r_{m+1}$ cancel. The sum over all terms gives~\eqref{e.smallflux}. At a time~$t$ with $\b_m=\b_{m-1}$ on $[t-h_{m+1},t+h_{m+1}]$, the second bound of Lemma~\ref{l.coefficients} has~$\eps_{m-1}$ in place of~$\eps_m$ here,
and~\eqref{e.smallflux} holds for all $\rho\le\eps_{m-1}$.

A \emph{weak solution} of $\Lop_mu=f$ on $[t_1,t_2]$ is a function $u\in C([t_1,t_2];L^2)$ with $\nabla u\in L^2([t_1,t_2];L^2)$ which satisfies the equation in the sense of distributions.

\begin{lemma}[Solutions]\label{l.solutions}
Let $m\ge m_0$ and let~$\Lop_m$ be an operator of level~$m$. For $g\in L^2(\T^2)$ and $f\in L^1([t_1,t_2];L^2)$ there is exactly one weak solution $u\in C([t_1,t_2];L^2)$ of $\Lop_mu=f$ with $u(t_1)=g$. If $f=0$, $n\ge2$ and
$g\in H^n(\T^2)$, then $u\in C([t_1,t_2];H^n)$ and $\partial_tu\in C([t_1,t_2];H^{n-2})$.
\end{lemma}

\begin{proof}
The operator~$\Lop_m$ is an advection--diffusion operator plus a bounded one, and the lemma is an application of the theorem of J.-L.~Lions on parabolic equations~\cite[Theorem~10.9]{Brezis11}. In this proof, constants~$C$ may also depend on~$\Lop_m$, on~$n$ and on $[t_1,t_2]$.

On the torus, $S_{m+1}$ removes all but finitely many Fourier modes, and the coefficients~$A_{m,d}$ are smooth in~$x$. For every $n\ge0$, the perturbation therefore satisfies
\begin{equation*}
 \Bigl\|\nabla\cdot\sum_{d=2}^NA_{m,d}\nabla^{d-1}S_{m+1}u\Bigr\|_{H^n}\le C\|u\|\,.
\end{equation*}
So the bilinear form of~$\Lop_m$ in the inner product of~$H^n(\T^2)$ is measurable in time, bounded on~$H^{n+1}(\T^2)$ and coercive up to a multiple of the norm of~$H^n(\T^2)$. We apply the theorem in the spaces $H^{n+1}\subset H^n\subset H^{n-1}$. For $g\in H^n(\T^2)$ and $f\in L^2([t_1,t_2];H^n)$, there is exactly one solution with
\begin{equation*}
 u\in C([t_1,t_2];H^n)\cap L^2([t_1,t_2];H^{n+1})\,,\qquad\partial_tu\in L^2([t_1,t_2];H^{n-1})\,.
\end{equation*}
For $n=0$, these are the weak solutions. By uniqueness, the solutions for different~$n$ are the same. If $f=0$ and $n\ge2$, the equation gives the continuity of~$\partial_tu$ in~$H^{n-2}(\T^2)$.

Let now~$f$ be only integrable in time. The difference of two weak solutions is a weak solution with $f=0$ and $g=0$, and it vanishes. For the existence we approximate~$f$ by functions which are square integrable in time. By the
energy identity~\cite[Section~5.9.2, Theorem~3]{Evans10}, the coercivity and Gronwall's inequality,
\begin{equation*}
 \sup_{t_1\le t\le t_2}\|u(t)\|^2+\kappa_m\int_{t_1}^{t_2}\|\nabla u\|^2\dd t\le C\Bigl(\|g\|+\int_{t_1}^{t_2}\|f\|\dd t\Bigr)^2\,.
\end{equation*}
Applied to differences, this bound shows that the solutions converge, and the limit is a weak solution for~$f$.
\end{proof}

By uniqueness, a solution of $\Lop_mu=0$ extends to all times $t\ge t_1$. The next lemma measures the solutions.

\begin{lemma}[Energy estimate]\label{l.energy}
Let $m\ge m_0$, let~$\Lop_m$ be an operator of level~$m$, $0\le n\le12N$ and $0<\rho\le\lambda_m$. Let~$u$ be the solution of $\Lop_mu=f$ on $[t_1,t_2]$ with $u(t_1)=g\in L^2(\T^2)$ and $f\in L^1([t_1,t_2];H^n)$. For $t\in[t_1,t_2]$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item we have
\begin{equation*}
 \|u(t)\|_{H^n_\rho}\le\|g\|_{H^n_\rho}+\int_{t_1}^t\|f(t')\|_{H^n_\rho}\dd t'\,;
\end{equation*}
\item if $f=0$ and $t-t_1\ge\rho^2/\kappa_m$, then $\|u(t)\|_{H^n_\rho}\le C\|g\|$;
\item if $f=0$, then
\begin{equation*}
 \|u(t)\|^2+\kappa_m\int_{t_1}^t\|\nabla u(t')\|^2\dd t'\le\|g\|^2\,.
\end{equation*}
\end{enumerate}
If $m>M$ and $\b_m=\b_{m-1}$ on $[t_1-h_{m+1},t_2+h_{m+1}]$, then \textup{(a)} and \textup{(b)} hold for $0<\rho\le\lambda_{m-1}$.
\end{lemma}

The crux is the constant one in~(a). A loss of a constant factor over the time scale of level~$m$ would be amplified exponentially over a time of order one. The constant is one because the dissipation absorbs all other terms: the commutators with~$\b_m$ by the
choice of~$\lambda_m$ in~\eqref{e.lengths}, and the perturbation by~\eqref{e.smallflux}. For~(b), we let the length~$\rho$ grow with time, as fast as the dissipation permits.

\begin{proof}
\emph{Step 1.} Let $f=0$, and let~$g$ be smooth. We show that, for every $\rho\in(0,\lambda_m]$,
\begin{equation}\label{e.diffineq}
 \frac{\mathrm d}{\mathrm dt}\,\|u\|_{H^n_\rho}^2+\kappa_m\|\nabla u\|_{H^n_\rho}^2\le0\,.
\end{equation}
By Lemma~\ref{l.solutions}, $u$ is continuous in time with values in~$H^{n+2}(\T^2)$, and~$\partial_tu$ with values in~$H^n(\T^2)$. So we may differentiate the norm and integrate by parts. The diffusion contributes
$-2\kappa_m\|\nabla u\|_{H^n_\rho}^2$ to the derivative of the square of the norm. We have to absorb the transport and the perturbation in one half of it.

We begin with the transport. Since~$\b_m$ is divergence free, the terms in which all derivatives fall on~$u$ vanish:
\begin{equation*}
 \int_{\T^2}\nabla^j(\b_m\cdot\nabla u):\nabla^ju=\int_{\T^2}\Bigl(\nabla^j(\b_m\cdot\nabla u)-\b_m\cdot\nabla\nabla^ju\Bigr):\nabla^ju\,.
\end{equation*}
For $j=0$ the right side is zero. For $j\ge1$, consider the terms with~$i$ derivatives on~$\b_m$, where $1\le i\le j$. In both of the other factors at least one derivative falls on~$u$. We use~\eqref{e.bderiv} and distribute the powers of~$\rho$ accordingly:
\begin{equation*}
 \rho^{2j}\,\eps_m^{\beta-1-i}\,\|\nabla^{j-i}\nabla u\|\,\|\nabla^{j-1}\nabla u\|=\rho^2\eps_m^{\beta-2}\Bigl(\frac\rho{\eps_m}\Bigr)^{i-1}\,\rho^{j-i}\|\nabla^{j-i}\nabla u\|\;\rho^{j-1}\|\nabla^{j-1}\nabla u\|\,.
\end{equation*}
Since $\rho\le\lambda_m\le\eps_m$, the transport therefore contributes at most
\begin{equation}\label{e.transport}
 C\rho^2\eps_m^{\beta-2}\,\|\nabla u\|_{H^n_\rho}^2\le Cc_0^2\,\kappa_m\,\|\nabla u\|_{H^n_\rho}^2\,,
\end{equation}
by the definition of~$\lambda_m$ in~\eqref{e.lengths}. The constant depends on $n\le12N$ and on the constants of~\eqref{e.bderiv} with $j\le12N$. The latter are absolute, because the numbers~$64$ and~$\nf1{16}$ in Definition~\ref{d.fields} are. Since~$N$ depends on~$\alpha$ and~$q$
only, we can choose $c_0(\alpha,q)\in(0,\nf12]$ such that the right side of~\eqref{e.transport} is at most $\nf12\kappa_m\|\nabla u\|_{H^n_\rho}^2$. This fixes~$c_0$.

For the perturbation we integrate by parts once and use~\eqref{e.smallflux}. It contributes at most
\begin{equation*}
 2\,\Bigl\|\sum_{d=2}^NA_{m,d}\nabla^{d-1}S_{m+1}u\Bigr\|_{H^n_\rho}\|\nabla u\|_{H^n_\rho}\le C\eps_m^\delta\,\kappa_m\,\|\nabla u\|_{H^n_\rho}^2\le\frac12\kappa_m\|\nabla u\|_{H^n_\rho}^2\,,
\end{equation*}
if~$m_0$ is large enough. This proves~\eqref{e.diffineq}.

\emph{Step 2.} We prove~(a) and~(c). For $f=0$ and smooth~$g$, (a) follows from~\eqref{e.diffineq}, and~(c) from its integral with $n=0$. Let now $g\in L^2(\T^2)$ be general. We approximate it by smooth functions, in~$H^n(\T^2)$ if it
belongs to this space, and in~$L^2(\T^2)$ otherwise. In the second case, the right side of~(a) is infinite, and only~(c) has to be proved. By~(c) for differences, the solutions converge in $C([t_1,t_2];L^2)$, and their gradients converge in
$L^2([t_1,t_2];L^2)$. The limit is a weak solution, and by uniqueness it is~$u$. The norms in~(a) and~(c) are lower semicontinuous, so the bounds pass to the limit.

For $f\ne0$ we use Duhamel's formula. Let~$u_0$ be the solution with the same datum and with $f=0$, and for almost every~$t'$ let~$u_{t'}$ be the solution of $\Lop_mu_{t'}=0$ on $[t',t_2]$ with $u_{t'}(t')=f(t')$. Then
\begin{equation*}
 u(t)=u_0(t)+\int_{t_1}^tu_{t'}(t)\dd t'\,.
\end{equation*}
Indeed, by~(c) and Minkowski's inequality, the right side is continuous in time with values in~$L^2(\T^2)$, and its gradient is square integrable. It is a weak solution of $\Lop_mu=f$ with the datum~$g$, and by uniqueness it is~$u$. We apply the bound for $f=0$
to~$u_0$ and to every~$u_{t'}$ and obtain~(a).

\emph{Step 3.} We prove~(b). By~(a), it suffices to consider the time $t=t_1+\rho^2/\kappa_m$, and $n\ge1$. As in Step~2 we may assume that~$g$ is smooth. We measure~$u(t')$ at a length~$r$ which grows with the time~$t'$,
\begin{equation*}
 r^2=\frac{\kappa_m}n\,(t'-t_1)\,,\qquad t_1\le t'\le t\,.
\end{equation*}
Then $r\le\rho\le\lambda_m$, and~\eqref{e.diffineq} holds with~$r$ in place of~$\rho$ at every time~$t'>t_1$. The derivative of the weights adds the term
\begin{equation*}
 \sum_{j=1}^n\frac{\mathrm d r^{2j}}{\mathrm dt'}\,\|\nabla^ju\|^2=\sum_{j=1}^n\frac jn\,\kappa_m\,r^{2(j-1)}\,\|\nabla^{j-1}\nabla u\|^2\le\kappa_m\|\nabla u\|_{H^n_r}^2\,.
\end{equation*}
This is at most the dissipation in~\eqref{e.diffineq}. So the norm of~$u(t')$ in~$H^n_r$ does not increase, and at $t'=t_1$ it is~$\|g\|$. At the time~$t$ we have $r=\rho/\sqrt n$, and
\begin{equation*}
 \|u(t)\|_{H^n_\rho}\le n^{\nf n2}\,\|u(t)\|_{H^n_{\rho/\sqrt n}}\le n^{\nf n2}\,\|g\|\,.
\end{equation*}

\emph{Step 4.} We prove the last assertion. Let $m>M$ and $\b_m=\b_{m-1}$ on $[t_1-h_{m+1},t_2+h_{m+1}]$. Then~\eqref{e.smallflux} holds for all $\rho\le\eps_{m-1}$ at the times in $[t_1,t_2]$. For the transport, we use~\eqref{e.bderiv} at level $m-1\ge M\ge1$.
Now~$\eps_{m-1}$ replaces~$\eps_m$ in~\eqref{e.transport}, and for $\rho\le\lambda_{m-1}$ the bound is
\begin{equation*}
 C\rho^2\eps_{m-1}^{\beta-2}\,\|\nabla u\|_{H^n_\rho}^2\le Cc_0^2\,\kappa_{m-1}\,\|\nabla u\|_{H^n_\rho}^2=Cc_0^2\,\kappa_m\,\|\nabla u\|_{H^n_\rho}^2\,,
\end{equation*}
because $\kappa_j=\kappa$ for all $j\ge M$. So~\eqref{e.diffineq} holds for all $\rho\le\lambda_{m-1}$, with the same~$c_0$, and Steps~2 and~3 apply with~$\lambda_{m-1}$ in place of~$\lambda_m$.
\end{proof}
\section{The lift}\label{s.lift}

A shear flow acting on a slowly varying scalar produces a small oscillation, which we computed in Subsection~\ref{ss.toy.taylor}. If we try to improve the approximation by a second oscillation, we meet a difficulty. The error that the first one leaves has an average over a wavelength which is not zero, and diffusion across the shear flow does nothing to an
average. To remove it, we must change the equation of the slowly varying scalar itself. At this step, the change is Taylor's additional diffusivity. At the later steps, it is the perturbation of the coarse equation. The same computation thus gives the oscillations and the equation of the function to which they are added.

This section carries it out up to the order~$N$. We fix $m>m_0$ and an operator~$\Lop_m$ of level~$m$, and we define the correctors, the lift and the operator of level $m-1$. The result is the identity between two levels in Theorem~\ref{t.lift}. The bound~\eqref{e.residual} in this theorem is proved in Section~\ref{s.comparison}, with the help of
Section~\ref{s.closure}, which does not use the theorem.

\subsection{The equation in the chart of a pulse}\label{ss.chart}

Let~$k$ be odd and $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$. We describe a function~$U$ of~$(t,x)$ in the chart~$\Psi_k$ of~\eqref{e.chart}:
\begin{equation*}
 u(t,y)=U(t,\Psi_k(t,y))\,,\qquad\Psi_k(t,y)=X_{m-1}(t,y,t_{m,k})\,.
\end{equation*}
The chart moves with the flow of~$\b_{m-1}$ and preserves area. For a vector field~$f$, the chain rule therefore gives
\begin{equation}\label{e.chain}
\begin{gathered}
 (\partial_tU+\b_{m-1}\cdot\nabla U)\circ\Psi_k=\partial_tu\,,\qquad(\nabla U)\circ\Psi_k=(\nabla\Psi_k)^{-\mathsf T}\nabla u\,,\\
 (\nabla\cdot f)\circ\Psi_k=\nabla\cdot\bigl((\nabla\Psi_k)^{-1}f\circ\Psi_k\bigr)\,.
\end{gathered}
\end{equation}
In the chart, the transport by~$\b_{m-1}$ disappears, and the Laplacian becomes $\nabla\cdot(\K_k\nabla u)$ with the matrix $\K_k=(\nabla\Psi_k)^{-1}(\nabla\Psi_k)^{-\mathsf T}$. Pulse~$k$ is the only one that is active at these times. By~\eqref{e.stream}, its stream function in the chart depends on~$y$ only through $e_{(k)}^\perp\cdot y$. An area-preserving map does not change
the expression $\nabla^\perp\phi\cdot\nabla U$. The pulse is therefore the shear flow~\eqref{e.pulse}:
\begin{equation*}
 \bigl((\b_m-\b_{m-1})\cdot\nabla U\bigr)\circ\Psi_k=2\pi\eps_m^{\beta-1}\,\zeta_{m,k}\cos\Bigl(\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot y\Bigr)\,e_{(k)}\cdot\nabla u\,.
\end{equation*}

The perturbation keeps its form, with new coefficients. Its coefficient~$A_{m,d}$ at the point~$\Psi_k(t,y)$ is a function of the field~$\b_m$ seen from this point. By~\eqref{e.extension}, this field is determined by two things: the coarse field~$\b_{m-1}$ seen from the same point, which varies slowly with~$y$, and the phase of the pulse there, which is
$\eps_m^{-1}e_{(k)}^\perp\cdot y$. We treat the phase as an independent variable~$z$.

Coefficients of $d-1$ derivatives are always chosen symmetric in the derivatives, so that the operator determines them. Let~$A^{(k)}_{m,d}(t,y,z)$ be the coefficients in
\begin{equation}\label{e.chartcoef}
\begin{aligned}
 &\sum_{d=2}^NA^{(k)}_{m,d}\nabla^{d-1}\\
 &\quad=(\nabla\Psi_k)^{-1}\sum_{d=2}^N\kappa_m\eps_m^{d-2}\,G_d\Bigl(t,E_{m,k}\bigl(t,\b_{m-1}^{t,\Psi_k(t,y)},z\bigr)\Bigr)\bigl((\nabla\Psi_k)^{-\mathsf T}\nabla\bigr)^{d-1}\,.
\end{aligned}
\end{equation}
By~\eqref{e.extension} and~\eqref{e.chain}, this is the flux of the perturbation in the chart if $z=\eps_m^{-1}e_{(k)}^\perp\cdot y$. The chart does not depend on~$z$. The coefficients are therefore the same when, as below, $\nabla$ also contains a derivative in~$z$.

We separate the two scales in the usual way and consider functions $u(t,y,z)$ which are $1$-periodic in the independent variable~$z$. At the end, $z=\eps_m^{-1}e_{(k)}^\perp\cdot y$. Accordingly,
$\nabla=\nabla_y+\eps_m^{-1}e_{(k)}^\perp\partial_z$. Sorted by the number of derivatives in~$y$, the operator of the model~\eqref{e.toy} is $P_0+P_1+P_2$ with
\begin{equation*}
\begin{gathered}
 P_0=\partial_t-\frac{\kappa_m}{\eps_m^2}\,\partial_z^2\,,\qquad P_2=-\kappa_m\Delta_y\,,\\
 P_1=2\pi\eps_m^{\beta-1}\zeta_{m,k}\cos(2\pi z)\,e_{(k)}\cdot\nabla_y-\frac{2\kappa_m}{\eps_m}\,\partial_z\,e_{(k)}^\perp\cdot\nabla_y\,.
\end{gathered}
\end{equation*}

The true equation contains two more terms, the deviation of~$\K_k$ from the identity and the perturbation. For $j\ge0$, let~$B_j$ be the part with~$j$ derivatives~$\nabla_y$ of the flux
\begin{equation*}
 u\mapsto\kappa_m(\K_k-I)\nabla u+\sum_{d=2}^NA^{(k)}_{m,d}\nabla^{d-1}u\,,
\end{equation*}
and let~$Q_j$ be the part with~$j$ derivatives~$\nabla_y$ of the divergence of this flux. With $B_{-1}=0$,
\begin{equation}\label{e.Q}
 Q_ju=\eps_m^{-1}e_{(k)}^\perp\cdot\partial_zB_ju+\nabla_y\cdot B_{j-1}u\,,\qquad j\ge0\,.
\end{equation}
Up to the mollifier, the equation $\Lop_mU=0$ then reads
\begin{equation}\label{e.inchart}
 (P_0+P_1+P_2)\,u=\sum_{j\ge0}Q_j\,u\,.
\end{equation}

\subsection{Two correctors of the model}\label{ss.example}

The model~\eqref{e.toy} shows what the correctors have to do. There $B_j=Q_j=0$, and we look for a solution~$u$ of~\eqref{e.inchart} which is close to a given slowly varying function~$F$ of~$y$. The largest error of~$F$ itself is~$P_1F$. It is removed by the
first corrector~$V_1F$, the solution of
\begin{equation*}
 P_0V_1F=-P_1F=-2\pi\eps_m^{\beta-1}\zeta_{m,k}\cos(2\pi z)\,e_{(k)}\cdot\nabla F\,,\qquad V_1F=\chi\,e_{(k)}\cdot\nabla F\,,
\end{equation*}
with the function~$\chi$ of~\eqref{e.corrector}.

The remaining terms with two derivatives of~$F$ are $-P_1V_1F-P_2F$. They do not oscillate around zero. For $m\le M$, their average over a period in~$z$ is, by~\eqref{e.J},
\begin{equation*}
 \kappa_m\Delta F-2\pi\eps_m^{\beta-1}\zeta_{m,k}\,\Bigl(\int_0^1\cos(2\pi z)\,\chi\dd z\Bigr)(e_{(k)}\cdot\nabla)^2F=\nabla\cdot(\J_m\nabla F)\,.
\end{equation*}
The operator~$P_0$ cannot remove an average, because diffusion in~$z$ does not act on it. The solution would be the integral in time. During the pulse it grows to the size~$\kappa_{m-1}\tau_m$ times the second derivatives of~$F$, and by~\eqref{e.lengthbounds} this is much larger than the square of the first corrector:
\begin{equation*}
 \kappa_{m-1}\tau_m=\frac{\kappa_m\tau_m}{\eps_m^2}\,\ebar_m^{\,2}\ge c\,\eps_{m-1}^{-4\delta}\,\ebar_m^{\,2}\,.
\end{equation*}
Instead we let~$F$ depend on time and satisfy
\begin{equation*}
 \partial_tF=\nabla\cdot(\J_m\nabla F)\,.
\end{equation*}
Then~$\partial_tF$ cancels the average. The flux~$\J_m\nabla F$ is the \emph{second mean flux}, and the averaged equation of Subsection~\ref{ss.toy.taylor} has appeared.

What is left has average zero, and the second corrector~$V_2F$ removes it. For a pulse which is never switched off, it is
\begin{equation*}
 V_2F=\frac{\eps_m^{2\beta+2}}{32\pi^2\kappa_m^2}\cos(4\pi z)\,(e_{(k)}\cdot\nabla)^2F+\frac{\eps_m^{\beta+2}}{2\pi^2\kappa_m}\,\sin(2\pi z)\,(e_{(k)}^\perp\cdot\nabla)(e_{(k)}\cdot\nabla)F\,.
\end{equation*}
Both~$\eps_m$ and~$\eps_m^{\beta+1}\kappa_m^{-1}$ are at most~$C\ebar_m$, by Proposition~\ref{p.scales}(a). Hence
\begin{equation*}
 |V_1F|\le C\ebar_m\,|\nabla F|\qquad\text{and}\qquad|V_2F|\le C\ebar_m^{\,2}\,|\nabla^2F|\,.
\end{equation*}
This is the general rule: every derivative of~$F$ comes with a factor~$\ebar_m$.

The next average is that of $\cos(2\pi z)V_2F$, and here it is zero. With $\K_k-I$ and the perturbation, averages occur at every order. All of them go into the equation of~$F$.

\subsection{The recursion}\label{ss.correctors}

In general we look for solutions of the form $\sum_nV_nF$, where~$F$ is a function of~$y$. The \emph{corrector}~$V_n$ is a differential operator in~$y$ with coefficients that depend on~$(t,y,z)$. Its index~$n$ counts the derivatives in~$y$ and
the uses of~$B_j$ and~$Q_j$. We let $V_0F=F$, and $V_n=0$ for $n<0$ and for $n>N$.

Let~$\langle\cdot\rangle$ be the average over a period in~$z$. As in the model, $P_0$ cannot remove an average. The mean fluxes are therefore chosen so that the right side of the equation for~$V_nF$ has average zero, and~$F$ has to solve the averaged equation $\partial_tF=\nabla_y\cdot\sum_i\Mflux_iF$, up to a remainder. For $2\le i\le2N+1$, the \emph{mean fluxes} are
\begin{equation}\label{e.meanflux}
\begin{aligned}
 \Mflux_iF={}&\mathbf 1_{\{i=2\}}\kappa_m\nabla_yF-2\pi\eps_m^{\beta-1}\zeta_{m,k}\bigl\langle\cos(2\pi z)\,V_{i-1}F\bigr\rangle e_{(k)}\\&+\sum_{n=0}^{i-2}\bigl\langle B_{i-2-n}V_nF\bigr\rangle\,.
\end{aligned}
\end{equation}
Only the operators~$V_n$ with $n<i$ occur in~$\Mflux_i$. For $1\le n\le N$, let~$V_nF$ be the solution of average zero in~$z$, which is zero at $t=(k-\nf{61}{48})\tau_m$, of
\begin{equation}\label{e.recursion}
\begin{aligned}
 P_0V_nF={}&-P_1V_{n-1}F-P_2V_{n-2}F+\sum_{j=0}^{n-1}Q_jV_{n-1-j}F\\&-\sum_{i=2}^{n}V_{n-i}\bigl[\nabla_y\cdot\Mflux_iF\bigr]\,,
\end{aligned}
\end{equation}
where~$P_0$ acts on the coefficients of~$V_n$ only. The last sum accounts for the time derivative of~$F$. For $n=2$, for instance, the equation is
\begin{equation*}
 P_0V_2F=-P_1V_1F-P_2F+Q_0V_1F+Q_1F-\nabla_y\cdot\Mflux_2F\,.
\end{equation*}

Let~$W_nF$ be the right side of~\eqref{e.recursion}, for every $n\ge1$. For $n>N$ it is not removed by a corrector, and it will be a part of the residual. The operators~$B_j$ and~$Q_{j+1}$ vanish for $j\ge N$, and with them the right side of~\eqref{e.meanflux} for $i>2N+1$. We therefore let $\Mflux_i=0$ for these~$i$. Then $W_n=0$ for $n>3N+1$.

The recursion can be solved because~$W_nF$ has average zero. To see this, we use that $\langle V_nF\rangle=0$ for $n\ge1$ and that a derivative in~$z$ has average zero. In the last sum of~\eqref{e.recursion}, only the term $i=n$ has a nonzero average. By~\eqref{e.Q},
\begin{equation*}
\begin{aligned}
 \langle W_nF\rangle=\nabla_y\cdot\Bigl(&-2\pi\eps_m^{\beta-1}\zeta_{m,k}\bigl\langle\cos(2\pi z)V_{n-1}F\bigr\rangle e_{(k)}+\mathbf 1_{\{n=2\}}\kappa_m\nabla_yF\\
 &+\sum_{j=1}^{n-1}\bigl\langle B_{j-1}V_{n-1-j}F\bigr\rangle-\Mflux_nF\Bigr)=0\,,\qquad n\ge2\,,
\end{aligned}
\end{equation*}
which is the definition~\eqref{e.meanflux}. For $n=1$, $W_1F=-P_1F$, because every term of~$B_0$ contains a derivative in~$z$ and so $Q_0F=0$. In particular, $V_1F=\chi\,e_{(k)}\cdot\nabla_yF$ as in the model.

The correctors of the different pulses are glued together during the empty slots; see Figure~\ref{f.windows}. With a smooth partition of unity $(\pi_k)_{k\in2\Z+1}$ in time, $\pi_k=0$ for $|t-k\tau_m|\ge\nf54\,\tau_m$ and $|\pi_k'|\le C\tau_m^{-1}$, the \emph{corrector operator} is
\begin{equation}\label{e.corr}
 \corr_mF(t,x)=\sum_k\pi_k(t)\sum_{n=0}^N\bigl(V_n[F\circ\Psi_k(t,\cdot)]\bigr)\bigl(t,y,\eps_m^{-1}e_{(k)}^\perp\cdot y\bigr)\,,\qquad x=\Psi_k(t,y)\,.
\end{equation}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[black!10] (5.0,0) rectangle (8.6,1.35);
\draw[-{Stealth[length=2mm]}] (-0.4,0) -- (13.6,0) node[right] {$t$};
\draw[thick] (0,1.05) .. controls (1.5,1.05) and (1.6,0) .. (2.6,0);
\draw[thick] (13.2,1.05) .. controls (11.9,1.05) and (11.9,0) .. (11.0,0);
\node[left] at (1.35,0.42) {$\zeta_{m,k}$}; \node[right] at (12.0,0.42) {$\zeta_{m,k+2}$};
\draw[dashed] (0,1.35) -- (5.0,1.35) .. controls (6.4,1.35) and (7.2,0) .. (8.6,0);
\draw[dashed] (13.2,1.35) -- (8.6,1.35) .. controls (7.2,1.35) and (6.4,0) .. (5.0,0);
\node[above] at (4.2,1.35) {$\pi_k$}; \node[above] at (9.4,1.35) {$\pi_{k+2}$};
\foreach \x/\l in {0/{0},2.6/{\nf23},3.4/{\nf{17}{24}},4.2/{\nf{35}{48}},5.0/{\nf34},8.6/{\nf54},9.6/{\nf{61}{48}},11.0/{\nf43},13.2/{2}} {\draw (\x,-0.08) -- (\x,0.08); \node[below] at (\x,-0.1) {$\l$};}
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (4.2,-0.75) -- (9.6,-0.75) node[midway,below=4pt] {both charts are defined};
\end{tikzpicture}
\caption{From one pulse to the next. The numbers are the times $(t-k\tau_m)/\tau_m$; the drawing is not to scale. Pulse~$k$ ends at~$\nf23$. After~$\nf{17}{24}$, the coefficients in its chart no longer depend on the phase. The chart of pulse $k+2$ begins at~$\nf{35}{48}$, and that of pulse~$k$ ends at~$\nf{61}{48}$, before pulse
$k+2$ begins at~$\nf43$. The correctors are glued between~$\nf34$ and~$\nf54$ (shaded).}
\label{f.windows}
\end{figure}

We write~$\Mtot_m$ for the total mean flux~$\sum_i\Mflux_i$ in the original coordinates. By~\eqref{e.chain}, this is the operator
\begin{equation}\label{e.totalflux}
 \Mtot_mF(t,x)=\nabla\Psi_k(t,y)\sum_{i=2}^{2N+1}\bigl(\Mflux_i[F\circ\Psi_k(t,\cdot)]\bigr)(t,y)\,,\qquad x=\Psi_k(t,y)\,.
\end{equation}

Both operators map $\Z^2$-periodic functions to $\Z^2$-periodic functions. Indeed, $\b_{m-1}$ is periodic and~$\Psi_k(t,\cdot)$ commutes with the translations by~$\Z^2$, by Lemma~\ref{l.chart}. The coefficients in~\eqref{e.chartcoef} are therefore periodic in~$y$. A translation of~$y$ changes $\eps_m^{-1}e_{(k)}^\perp\cdot y$ by an integer, since~$\eps_m^{-1}$ is an integer by~\eqref{e.scales}.

Where two charts overlap, $\Mtot_m$ does not depend on~$k$. To see this, let $|t-k\tau_m|\ge\nf{17}{24}\,\tau_m$. By Lemma~\ref{l.times}, $h_{m+1}\le\nf1{24}\,\tau_m$ if~$m_0$ is large enough, so that~$\zeta_{m,k}$ vanishes on the interval $[t-h_{m+1},t+h_{m+1}]$. By Lemma~\ref{l.extension}, the
coefficients in~\eqref{e.chartcoef} do not depend on~$z$. For $n\ge1$, the average of~$B_jV_nF$ is then zero, like that of~$V_nF$, and~\eqref{e.meanflux} becomes
\begin{equation}\label{e.quietflux}
 \Mflux_iF=\mathbf 1_{\{i=2\}}\kappa_m\nabla_yF+B_{i-2}F\,,\qquad |t-k\tau_m|\ge\nf{17}{24}\,\tau_m\,.
\end{equation}
The sum over~$i$ is the flux of~$\Lop_m$ in the chart, without the mollifier. In the original coordinates it is
\begin{equation*}
 \Mtot_mF=\kappa_m\nabla F+\sum_{d=2}^NA_{m,d}\nabla^{d-1}F\,,
\end{equation*}
whatever~$k$ is. Two charts overlap only for $|t-k\tau_m|\ge\nf{35}{48}\,\tau_m$, and there both give this operator.

\subsection{Counting derivatives}\label{ss.counting}

The size of every term of the recursion follows from one count. A derivative of~$F$ is measured at the length~$\ebar_m$. The coefficients vary only at the length~$\eps_{m-1}$, which is longer by a power of~$\eps_{m-1}$. The count uses the bounds
\begin{equation}\label{e.units}
\begin{gathered}
 \eps_m^{\beta-1}\le C\,\frac{\kappa_m\ebar_m}{\eps_m^2}=C\,\frac{\kappa_{m-1}}{\ebar_m}\,,\qquad \eps_m^\delta+\eps_{m-1}^{2\delta}\le C\eps_{m-1}^{q\delta}\,,\\
 \eps_m\le\ebar_m\le C\eps_{m-1}^{q\delta}\rho_m\le C\eps_{m-1}^{1+q\delta}\,.
\end{gathered}
\end{equation}
For $m\le M$, \eqref{e.kapparec} gives $\kappa_{m-1}\ge c\,\eps_m^{2\beta}\kappa_m^{-1}$ and $\kappa_{m-1}\ge\kappa_m$, if~$m_0$ is large enough. The first bound follows from the definition of~$\ebar_m$ in~\eqref{e.lengths}. For $m>M$, $\ebar_m=\eps_m$, and it is the last
bound of Proposition~\ref{p.scales}(a). The others follow from~\eqref{e.lengthbounds}, because $q<2$ and $\rho_m\le\lambda_{m-1}\le\eps_{m-1}$.

\begin{definition}[Index and size]\label{d.index}
Let~$P$ be a finite sum of operators $c_{d,l}(y,z)\nabla_y^d\partial_z^l$. The coefficients are holomorphic in $y\in\C^2$, $|y|<\nf1{100}\,\eps_{m-1}$, and smooth and $1$-periodic in $z\in\R$. We say that~$P$ has \emph{index}~$n$ and \emph{size}~$a$ if $c_{d,l}=0$ for $d>n$ and, for all $i,j\ge0$,
\begin{equation*}
 \eps_{m-1}^i\,|\nabla_y^i\partial_z^jc_{d,l}|\le C(i,j)\,a\,\ebar_m^{\,d}\,\eps_{m-1}^{q\delta(n-d)}\,,\qquad 0\le d\le n\,.
\end{equation*}
\end{definition}

The constants~$C(i,j)$ depend on~$i$, $j$, the order of~$P$ in both variables and the parameters of Subsection~\ref{ss.norms} only. The orders below never depend on the level.

A unit of the index is thus either a derivative, with the factor~$\ebar_m$, or a small factor~$\eps_{m-1}^{q\delta}$. The operator~$\nabla_y$ has index~$1$ and size~$\ebar_m^{-1}$, and~$\partial_z$ has index~$0$ and size~$1$.

Here are two more examples. The first corrector $V_1=\chi\,e_{(k)}\cdot\nabla_y$ has index~$1$ and size~$1$, because $|\chi|\le C\ebar_m$. The operator $\nabla_y\cdot\kappa_m(\K_k-I)\nabla_y$ has two derivatives and one small factor, and hence index~$3$ and size~$\kappa_m\ebar_m^{-2}$.

\begin{lemma}[Counting]\label{l.index}
Let~$P$ have index~$n$ and size~$a$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If~$P'$ has index~$n'$ and size~$a'$, then~$PP'$ has index $n+n'$ and size~$aa'$.
\item Let~$\Psi$ be a holomorphic change of variables on $|y|<\nf1{100}\,\eps_{m-1}$, with $\Psi(0)=0$ and
\begin{equation*}
 |\nabla\Psi-I|\le\frac12\qquad\text{and}\qquad|\nabla^j\Psi|\le C(j)\,\eps_{m-1}^{1-j}\quad(j\ge2)\,.
\end{equation*}
In the variable $x=\Psi(y)$, the bounds for~$P$ hold with the same index and size for $|x|<\nf1{200}\,\eps_{m-1}$.
\item Let $n\le12N$, and let $\sum_{d\le n}c_d\nabla^d$ be an operator on~$\T^2$ with $|c_d|\le a\,\ebar_m^{\,d}\,\eps_{m-1}^{q\delta(n-d)}$. Then
\begin{equation*}
 \Bigl\|\sum_{d=0}^nc_d\nabla^df\Bigr\|\le C a\,\eps_{m-1}^{q\delta n}\,\|f\|_{H^n_{\rho_m}}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
In~(a), a derivative~$\nabla_y$ of~$P$ which falls on a coefficient of~$P'$ is lost as a derivative of~$F$, and produces a factor~$C\eps_{m-1}^{-1}$ instead. By~\eqref{e.units},
\begin{equation*}
 \eps_{m-1}^{-1}\le C\,\ebar_m^{-1}\,\eps_{m-1}^{q\delta}\,.
\end{equation*}
The derivative has thus been replaced by one small factor, and the index is unchanged. A derivative~$\partial_z$ which falls on a coefficient changes neither. In~(b), the points with $|x|<\nf1{200}\,\eps_{m-1}$ come from $|y|<\nf1{100}\,\eps_{m-1}$, and~$\Psi^{-1}$ satisfies bounds of the same form as~$\Psi$. Composition with~$\Psi^{-1}$ therefore preserves the bounds for the coefficients. The operator~$\nabla_y^d$ becomes a sum of operators $c\,\nabla_x^{d'}$ with $d'\le d$ and
\begin{equation*}
 |c|\le C\eps_{m-1}^{-(d-d')}\,,
\end{equation*}
so that lost derivatives are again replaced by small factors. For~(c), the bound
$\ebar_m\le C\eps_{m-1}^{q\delta}\rho_m$ in~\eqref{e.units} gives
\begin{equation*}
 \ebar_m^{\,d}\,\eps_{m-1}^{q\delta(n-d)}\,\|\nabla^df\|\le C\eps_{m-1}^{q\delta n}\,\rho_m^d\,\|\nabla^df\|\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The size of the correctors}\label{ss.sizes}

Section~\ref{s.closure} needs the mean fluxes as functions of the coarse velocity field. The recursion uses this field only near one trajectory, and it makes sense for every local field $v\in\Bset_{m-1}$ in place of~$\b_{m-1}$. We therefore state the bounds for all of them.

Let $v\in\Bset_{m-1}$, regarded as a velocity field seen at the time~$t$, and let~$k$ be odd with $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$. The trajectory of the point from which~$v$ is seen is now the origin, and its label in the chart is $y=0$. For $|t'-k\tau_m|\le\nf{61}{48}\,\tau_m$ and $y\in\C^2$ with $|y|<\nf1{50}\,\eps_{m-1}$, the chart
of~$v$ is
\begin{equation}\label{e.localchart}
 \Psi_v(t',y)=X_v(t'-t,\,y,\,t_{m,k}-t)\,,
\end{equation}
with the flow~$X_v$ of Lemma~\ref{l.flow}. The \emph{correctors and mean fluxes of~$v$} at the time~$t'$ are defined by the formulas above with the following replacements:
\begin{equation*}
 \Psi_k\ \to\ \Psi_v\,,\qquad \K_k\ \to\ \K_v=(\nabla\Psi_v)^{-1}(\nabla\Psi_v)^{-\mathsf T}\,,\qquad \b_{m-1}^{t',\Psi_k(t',y)}\ \to\ v^{t'-t,\,\Psi_v(t',y)}\,.
\end{equation*}
In the last one, $v$ is seen from the particle with the label~$y$ at the time~$t'$. Lemma~\ref{l.flow}(c) applies, since
\begin{equation*}
 |t'-t|\le\nf{61}{24}\,\tau_m\le3\tau_m\qquad\text{and}\qquad|\Psi_v(t',y)|\le\nf1{40}\,\eps_{m-1}\,.
\end{equation*}

For $v=\b_{m-1}^{t,x}$, let $y_x=X_{m-1}(t_{m,k},x,t)$ be the label of the point~$x$. For real~$y$, \eqref{e.moving} gives
\begin{equation}\label{e.label}
 \Psi_v(t',y)=\Psi_k(t',y_x+y)-X_{m-1}(t',x,t)\,.
\end{equation}
By Lemma~\ref{l.flow}(c), the correctors and mean fluxes of~$\b_{m-1}^{t,x}$ at~$(t',y,z)$ are then those of Subsection~\ref{ss.correctors} at $(t',y_x+y,z)$. The following bounds therefore hold for the latter at every point of~$\R^2$.

\begin{proposition}[Correctors]\label{p.correctors}
Let~$v$, $t$, $k$ and~$t'$ be as above.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The indices and sizes are:
\begin{equation*}
\setlength{\arraycolsep}{11pt}
\begin{array}{lccc}
\hline
&V_n&W_n&\Mflux_i\\\hline
\text{index}&n&n&i-1\\
\text{size}&1&\kappa_m\eps_m^{-2}&\kappa_{m-1}\ebar_m^{-1}\\\hline
\end{array}
\end{equation*}
Except for~$V_0$, they vanish on constants.
\item If $m\le M$, then $\Mflux_2=\J_m\nabla_y$. If $m>M$, the coefficients of $\Mflux_2-\J_m\nabla_y$ depend on~$t'$ only and are at most $C\kappa_{m-1}\eps_{m-1}^{2\delta}$.
\item Let $n\ge1$. If $t'\le(k-\nf34)\tau_m$ or if~$\zeta_{m,k}$ is identically zero, then $V_n=0$. If $t'\ge(k+\nf34)\tau_m$, then~$V_n$ has size
\begin{equation*}
 \exp\bigl(-c\,\eps_{m-1}^{-4\delta}\bigr)\,.
\end{equation*}
\item The coefficients and their derivatives in $(y,z)$ are continuous in $(t,t',y,z,v)$, holomorphic in~$y$ and along holomorphic families, and real at real points if~$v$ is.
\end{enumerate}
\end{proposition}

The proof is an induction over the recursion, with one estimate for~$P_0^{-1}$. The bounds in~(c) hold because the coefficients do not depend on~$z$ when the pulse is not active. All terms of~\eqref{e.recursion} without a corrector then cancel.

\begin{proof}
\emph{Step 1.} We bound the coefficients of~$B_j$. By Lemma~\ref{l.flow}(a), the derivatives of $\K_v-I$ of order~$i$ are at most $C(i)\eps_{m-1}^{2\delta-i}$. We turn to the perturbation. By~\eqref{e.perturbation}, $\kappa_m\eps_m^{d-2}G_d$ is at most $\kappa_mr_{m+1}^{d-2}\eps_m^\delta$. In~\eqref{e.chartcoef}, derivatives may fall on~$\nabla\Psi_v$. The term of order~$d$ then contributes to the coefficients of order $d'\le d$, with a factor of at most~$C\eps_{m-1}^{-(d-d')}$. Since $r_{m+1}\le\eps_{m-1}$,
\begin{equation*}
 r_{m+1}^{d-2}\,\eps_{m-1}^{-(d-d')}\le r_{m+1}^{d'-2}\,,
\end{equation*}
and the bound keeps its form.

The coefficients are holomorphic for $|y|<\nf1{50}\,\eps_{m-1}$ and $|\Im z|<\nf1{16}$. By Cauchy's estimate,
\begin{equation*}
 \eps_{m-1}^i\,|\nabla_y^i\partial_z^jA^{(k)}_{m,d}|\le C(i,j)\,\kappa_m\,r_{m+1}^{d-2}\,\eps_m^\delta\,,\qquad|y|<\nf1{100}\,\eps_{m-1}\,,\ z\in\R\,.
\end{equation*}

In~$B_j$, the coefficient~$A^{(k)}_{m,d}$ stands with~$j$ derivatives~$\nabla_y$ and $d-1-j$ factors $\eps_m^{-1}\partial_z$. Since $r_{m+1}\le\eps_m$, its contribution to~$B_j$ is at most
\begin{equation*}
 C\kappa_m\,\eps_m^{d-2}\,\eps_m^\delta\,\eps_m^{-(d-1-j)}=C\,\frac{\kappa_m}{\eps_m}\,\eps_m^{j}\,\eps_m^\delta\le C\,\frac{\kappa_m}{\eps_m}\,\ebar_m^{\,j}\,\eps_{m-1}^{q\delta}\,.
\end{equation*}
The same bound holds for the contribution of $\K_v-I$, where $j\le1$ and~$\eps_{m-1}^{2\delta}$ replaces~$\eps_m^\delta$. So~$B_j$ has index $j+1$ and size~$\kappa_m\eps_m^{-1}$.

\emph{Step 2.} We invert~$P_0$, with a weight that decreases after the pulse:
\begin{equation*}
 \mathsf w(t')=\exp\Bigl(-\frac{\kappa_m}{\eps_m^2}\bigl(t'-(k+\nf{17}{24})\tau_m\bigr)_+\Bigr)\,.
\end{equation*}
Let~$f(t',z)$ be $1$-periodic in~$z$ with average zero and $|f|\le\mathsf w$, and let $P_0u=f$ with $u=0$ at the initial time. The heat semigroup on functions of average zero decays like $e^{-4\pi^2t}$ in the supremum norm, up to a constant. Hence
\begin{equation*}
 |u(t')|\le C\int_{(k-\nf{61}{48})\tau_m}^{t'}\exp\Bigl(-\frac{4\pi^2\kappa_m}{\eps_m^2}(t'-t'')\Bigr)\,\mathsf w(t'')\dd t''\le C\,\frac{\eps_m^2}{\kappa_m}\,\mathsf w(t')\,,
\end{equation*}
since $\mathsf w(t'')\le\mathsf w(t')\exp(\kappa_m\eps_m^{-2}(t'-t''))$. The operator~$P_0$ commutes with the derivatives in~$y$ and~$z$. If~$W_n$ has index~$n$ and size~$\kappa_m\eps_m^{-2}\mathsf w$, then~$V_n$ has index~$n$ and size~$\mathsf w$.

\emph{Step 3.} We prove~(a). The operators in the recursion have the following indices and sizes, by~\eqref{e.units}, \eqref{e.Q}, Step~1 and Lemma~\ref{l.index}(a):
\begin{equation*}
\setlength{\arraycolsep}{9pt}
\begin{array}{lccccc}
\hline
&P_1&P_2&B_j&Q_j&\nabla_y\cdot\Mflux_i\\\hline
\text{index}&1&2&j+1&j+1&i\\
\text{size}&\kappa_m\eps_m^{-2}&\kappa_m\eps_m^{-2}&\kappa_m\eps_m^{-1}&\kappa_m\eps_m^{-2}&\kappa_m\eps_m^{-2}\\\hline
\end{array}
\end{equation*}
For~$Q_j$, both terms of~\eqref{e.Q} have these values, since $\eps_m\le\ebar_m$. The last column holds as soon as the operators~$V_n$ with $n<i$ have index~$n$ and size~$1$. The three terms of~\eqref{e.meanflux} then have index $i-1$, and their sizes are at most a multiple of
\begin{equation*}
 \frac{\kappa_m}{\ebar_m}\,,\qquad\eps_m^{\beta-1}\qquad\text{and}\qquad\frac{\kappa_m}{\eps_m}\,.
\end{equation*}
By~\eqref{e.units}, all three are at most~$C\kappa_{m-1}\ebar_m^{-1}$.

Every term on the right side of~\eqref{e.recursion} is a product with total index~$n$ and size~$\kappa_m\eps_m^{-2}$. By induction on~$n$ and by Step~2, the assertions of~(a) about index and size follow. Applied to a constant, $P_1$, $P_2$ and~$B_j$ give zero, and the same induction shows
that the correctors with $n\ge1$ and the mean fluxes do as well.

\emph{Step 4.} We prove~(b). Since $V_1=\chi\,e_{(k)}\cdot\nabla_y$ for every~$v$, and $B_0F=0$, the computation of Subsection~\ref{ss.example} applies to~$\Mflux_2$, and $\Mflux_2=\J_m\nabla_y$ for $m\le M$. For $m>M$, the matrix~$\J_m$ is~$\kappa I$, and the difference is the enhancement by the pulse.
By~\eqref{e.corrector}, its coefficient is at most
\begin{equation*}
 C\eps_m^{\beta-1}\,\sup|\chi|\le C\,\frac{\eps_m^{2\beta}}\kappa\le C\kappa\,\eps_{m-1}^{2(q+2)\gamma}\le C\kappa\,\eps_{m-1}^{2\delta}\,.
\end{equation*}
The second bound is Proposition~\ref{p.scales}(a). The third holds because $(q+1)\gamma=(q-1)\beta\ge q-1\ge4\delta$, by~\eqref{e.exponents}.

\emph{Step 5.} We prove~(c). At first, let~$t'$ be at a distance of at least~$\nf{17}{24}\,\tau_m$ from~$k\tau_m$, or let~$\zeta_{m,k}$ be identically zero. As before~\eqref{e.quietflux}, the coefficients of the operators~$B_j$ do not depend on~$z$ at the time~$t'$. Here we use that the last assertion of Lemma~\ref{l.extension}
holds for every local field and every complex~$z$.

Consider the terms of~$W_nF$ in which no corrector has acted on~$F$. For $n=1$ this is~$-P_1F$, which is zero without the pulse. For $n\ge2$ their sum is
\begin{equation*}
 \mathbf 1_{\{n=2\}}\kappa_m\Delta_yF+\nabla_y\cdot B_{n-2}F-\nabla_y\cdot\Mflux_nF\,,
\end{equation*}
and it vanishes by~\eqref{e.quietflux}. Every other term of~$W_n$ contains one of the operators $V_1,\dots,V_{n-1}$ as a factor.

Before the pulse, and if there is no pulse, it follows by induction that $W_n=0$ and $V_n=0$. After the time $(k+\nf{17}{24})\tau_m$, it follows by induction, starting from~(a) and from $\mathsf w=1$ at the earlier times, that~$W_n$ has size $\kappa_m\eps_m^{-2}\mathsf w$ and~$V_n$ has size~$\mathsf w$, by Step~2. For $t'\ge(k+\nf34)\tau_m$, \eqref{e.lengthbounds} gives
\begin{equation*}
 \mathsf w(t')\le\exp\Bigl(-\frac{\kappa_m\tau_m}{24\,\eps_m^2}\Bigr)\le\exp\bigl(-c\,\eps_{m-1}^{-4\delta}\bigr)\,.
\end{equation*}

\emph{Step 6.} We prove~(d). The coefficients of~$B_j$ have these properties by Lemma~\ref{l.flow}, by Lemma~\ref{l.extension} and by the analyticity of the functions~$G_d$. Sums, products, derivatives in $(y,z)$ and averages in~$z$ preserve them. It remains to pass from~$W_n$ to~$V_n$. At the time~$t'$, $V_n$ is the integral over the earlier times~$t''$ of
\begin{equation*}
 \exp\Bigl(\frac{\kappa_m}{\eps_m^2}\,(t'-t'')\,\partial_z^2\Bigr)W_n(t'')\,.
\end{equation*}
For each $t''<t'$, this function has the properties in~(d), since the heat kernel in~$z$ is smooth. As in Step~2, it is bounded uniformly in~$t''$ and in the variables of~(d). By dominated convergence, the integral has the same properties.
\end{proof}

\subsection{The lift and the coarse operator}\label{ss.lift}

We write $\Delta_\Gamma=\Gamma_m:\nabla^2$ for the exponent in~\eqref{e.conjugation}, and $\ad(P)=\Delta_\Gamma P-P\Delta_\Gamma$ for the commutator of~$\Delta_\Gamma$ with an operator~$P$. The \emph{lift} is
\begin{equation}\label{e.lift}
 \lift_m=\corr_m\sum_{i=0}^N\frac1{i!}\,\Delta_\Gamma^i\,.
\end{equation}

The coarse operator is obtained from the averaged equation by conjugation with the exponential. With the total mean flux, this equation is
\begin{equation}\label{e.averagedop}
 \overline{\Lop}_mF=0\,,\qquad\overline{\Lop}_m=\partial_t+\b_{m-1}\cdot\nabla-\nabla\cdot\Mtot_m\,.
\end{equation}
Formally, we insert $F=e^{\Delta_\Gamma}Y$ and apply~$e^{-\Delta_\Gamma}$:
\begin{equation*}
 e^{-\Delta_\Gamma}\,\overline{\Lop}_m\,e^{\Delta_\Gamma}=\sum_{n\ge0}\frac{(-\ad)^n}{n!}\,\overline{\Lop}_m\,.
\end{equation*}
The first commutator with~$\partial_t$ replaces the leading part $\nabla\cdot\J_m\nabla$ of $\nabla\cdot\Mtot_m$ by~$\kappa_{m-1}\Delta$, as in~\eqref{e.conjugation}. The first commutator with the transport by~$\b_{m-1}$ is the divergence of a flux with the matrix $\nabla\b_{m-1}\Gamma_m+\Gamma_m(\nabla\b_{m-1})^{\mathsf T}$.

We truncate the sum. What is left besides~$\kappa_{m-1}\Delta$ is the new
perturbation. Let~$A_{m-1,d}$, $d\ge2$, be the coefficients in
\begin{equation}\label{e.flux}
\begin{aligned}
 \sum_{d\ge2}A_{m-1,d}\nabla^{d-1}={}&\sum_{n=0}^N\frac{(-\ad)^n}{n!}\bigl[\Mtot_m-\J_m\nabla\bigr]\\&+\sum_{n=0}^{N-1}\frac{(-\ad)^n}{(n+1)!}\bigl[\bigl(\nabla\b_{m-1}\Gamma_m+\Gamma_m(\nabla\b_{m-1})^{\mathsf T}\bigr)\nabla\bigr]\,.
\end{aligned}
\end{equation}
The factor $1/(n+1)!$ appears because one commutator has been carried out. The mean fluxes contain at most~$2N$ derivatives, and each commutator adds one. Hence $A_{m-1,d}=0$ for $d>3N+1$. Let~$\Lop_{m-1}$ be given by~\eqref{e.Lm}, with $m-1$ in place of~$m$ and with these coefficients for $2\le d\le N$. By Theorem~\ref{t.closure}, they are the coefficients of a
perturbation, with which~$\Lop_{m-1}$ is an operator of level $m-1$.

\Needspace{9\baselineskip}
\begin{theorem}[The lift]\label{t.lift}
Let $m>m_0$ and let~$\Lop_m$ be an operator of level~$m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At every anchor~$t$ of level~$m$, $\lift_m(t)$ is the identity.
\item For $i\ge0$, smooth~$F$ and every $(t,x)$,
\begin{equation*}
 \eps_m^i\bigl|\nabla^i(\corr_mF-F)(t,x)\bigr|\le C(i)\sum_{d=1}^{N+i}\ebar_m^{\,d}\,|\nabla^dF(x)|\,.
\end{equation*}
\item Let $Y\in C([t_1,t_2];H^{12N})$ with $\partial_tY\in C([t_1,t_2];H^{12N-2})$. Then~$\lift_mY$ is continuous in time with values in~$H^2$, its time derivative is continuous with values in~$L^2$, and
\begin{equation}\label{e.identity}
 \Lop_m\lift_mY=\lift_m\Lop_{m-1}Y+\Res_mY\,,
\end{equation}
where~$\Res_mY$ is also continuous with values in~$L^2$ and
\begin{equation}\label{e.residual}
 \|\Res_mY(t)\|\le C\eps_{m-1}^8\,\|Y(t)\|_{H^{12N}_{\rho_m}}\,.
\end{equation}
\end{enumerate}
\end{theorem}

The identity~\eqref{e.identity} is algebraic. If we sum~\eqref{e.recursion} over all indices, every product of operators occurs once, and only the right sides with $n>N$ do not cancel. The conjugation is exact in the same sense, up to
products with more than~$N$ factors~$\Gamma_m$. The residual consists of these terms, of the terms of~\eqref{e.flux} with $d>N$, and of those which contain the difference between a mollifier and the identity or the time
derivative of a cutoff~$\pi_k$.

We prove~(a), (b) and the identity~\eqref{e.identity} here, with an explicit residual. The bound~\eqref{e.residual} needs the size of the coefficients~$A_{m-1,d}$. It is proved in Subsection~\ref{ss.residual}, after Section~\ref{s.closure}, which does not use it.

\begin{proof}[Proof of Theorem~\ref{t.lift}\textup{(a)} and~\textup{(b)}]
An anchor~$t$ is the common end of two blocks, and the quiet margins on both sides of it have the length $\tau_m'\ge5\tau_m$. If $\pi_k(t)\ne0$, then $|t-k\tau_m|<\nf54\,\tau_m$. The third factor in~\eqref{e.cutoff} then vanishes at all times whose distance from~$t$ is at least~$2\tau_m$. At the other times one of the
first two factors is zero, because they vanish on the quiet margins and outside the block of~$k$. So~$\zeta_{m,k}$ is identically zero. By Proposition~\ref{p.correctors}(c), no corrector with $n\ge1$ is left in~\eqref{e.corr}, and~$\corr_m(t)$ is the identity. Since $\Gamma_m(t)=0$ by Proposition~\ref{p.scales}(c), so is~$\lift_m(t)$.

For~(b), we differentiate~\eqref{e.corr} in the chart of a pulse. On functions of~$(y,z)$ at $z=\eps_m^{-1}e_{(k)}^\perp\cdot y$, the derivative~$\eps_m\nabla_x$ is, by~\eqref{e.chain},
\begin{equation*}
 \eps_m\nabla_x=(\nabla\Psi_k)^{-\mathsf T}\bigl(\eps_m\nabla_y+e_{(k)}^\perp\partial_z\bigr)\,.
\end{equation*}
Both terms have size~$1$, because $\eps_m\le\ebar_m$. The first has index one, the second index zero. By Lemma~\ref{l.index}(a) and Proposition~\ref{p.correctors}(a), the operator $(\eps_m\nabla_x)^iV_n$ is therefore a sum of operators of size~$1$ whose indices lie between~$n$ and $n+i$. For $n\ge1$ they vanish on
constants.

We pass to the variable~$x$ by Lemma~\ref{l.index}(b), with the chart~\eqref{e.localchart} of the field seen from~$(t,x)$, which maps~$0$ to~$0$. The result of applying the operators to~$F$ is at most
\begin{equation*}
 C(i)\sum_{d=1}^{n+i}\ebar_m^{\,d}\,|\nabla^dF(x)|\,.
\end{equation*}
We sum over $1\le n\le N$ and over the at most two pulses with $\pi_k(t)\ne0$.
\end{proof}

\subsection{The identity between two levels}\label{ss.identity}

We prove~\eqref{e.identity}. The mollifiers are put aside until the end. Without them, we work with the averaged operator~$\overline{\Lop}_m$ of~\eqref{e.averagedop} and with the truncated exponential
\begin{equation*}
 \mathcal E=\sum_{i=0}^N\frac1{i!}\,\Delta_\Gamma^i\,,
\end{equation*}
so that $\lift_m=\corr_m\mathcal E$. We first exchange~$\Lop_m$ and~$\corr_m$, then~$\overline{\Lop}_m$ and~$\mathcal E$. All functions below have the derivatives that occur, since fewer than~$12N$ are used. By Proposition~\ref{p.correctors}(d), $W_n$ and~$\partial_z^2V_n$ are
continuous. By~\eqref{e.recursion}, so is~$\partial_tV_n$. The charts, their inverses and~$\Gamma_m$ are continuously differentiable in time as well.

\begin{proof}[Proof of Theorem~\ref{t.lift}\textup{(c)}, the identity]
\emph{Step 1.} We sum the recursion in the chart of one pulse. Let~$F$ be a function of~$(t,y)$. Since~$P_0$ in~\eqref{e.recursion} acts on the coefficients only,
\begin{equation*}
 P_0(V_nF)=W_nF+V_n\partial_tF\quad(1\le n\le N)\,,\qquad P_0(V_0F)=\partial_tF\,.
\end{equation*}
In the sum of~$W_nF$ over all $n\ge1$, every product of one of the operators $P_1$, $P_2$, $Q_j$ with one of the correctors occurs exactly once, and so does every product $V_l[\nabla_y\cdot\Mflux_iF]$. Hence
\begin{equation}\label{e.sumchart}
 \Bigl(P_0+P_1+P_2-\sum_jQ_j\Bigr)\sum_{n=0}^NV_nF=\sum_{n=0}^NV_n\Bigl[\partial_tF-\nabla_y\cdot\sum_i\Mflux_iF\Bigr]-\sum_{n>N}W_nF\,.
\end{equation}

\emph{Step 2.} We return to the original coordinates and glue. Let~$\corr^{(k)}$ and~$W^{(k)}_n$ be the operators~$\sum_nV_n$ and~$W_n$ of pulse~$k$ in the original coordinates, so that $\corr_m=\sum_k\pi_k\corr^{(k)}$. By~\eqref{e.inchart} and~\eqref{e.chain}, the left side of~\eqref{e.sumchart} is the operator~$\Lop_m$
without its mollifier, and the bracket on the right is~$\overline{\Lop}_mF$. We multiply by~$\pi_k$ and sum. Since $\sum_k\pi_k'=0$,
\begin{equation}\label{e.glued}
\begin{aligned}
 &\Bigl(\partial_t+\b_m\cdot\nabla-\kappa_m\Delta-\nabla\cdot\sum_{d=2}^NA_{m,d}\nabla^{d-1}\Bigr)\corr_mF\\
 &\qquad=\corr_m\overline{\Lop}_mF-\sum_k\pi_k\sum_{n>N}W^{(k)}_nF+\sum_k\pi_k'\bigl(\corr^{(k)}F-F\bigr)\,.
\end{aligned}
\end{equation}

\emph{Step 3.} We conjugate with~$\mathcal E$. For every operator~$P$ we have $P\Delta_\Gamma=\Delta_\Gamma P-\ad(P)$, and by induction
\begin{equation*}
 P\,\frac{\Delta_\Gamma^l}{l!}=\sum_{i+n=l}\frac{\Delta_\Gamma^i}{i!}\,\frac{(-\ad)^n}{n!}\,P\,,\qquad l\ge0\,.
\end{equation*}
The sum over $l\le N$ contains the products with $i+n\le N$. We complete it to all $i,n\le N$:
\begin{equation}\label{e.conjugated}
 \overline{\Lop}_m\mathcal E=\mathcal E\sum_{n=0}^N\frac{(-\ad)^n}{n!}\,\overline{\Lop}_m-\sum_{\substack{i,n\le N\\i+n>N}}\frac{\Delta_\Gamma^i}{i!}\,\frac{(-\ad)^n}{n!}\,\overline{\Lop}_m\,.
\end{equation}

We compute the first sum. The commutator with~$\partial_t$ is $\ad(\partial_t)=-(\partial_t\Gamma_m):\nabla^2$, and $\partial_t\Gamma_m=\J_m-\kappa_{m-1}I$ by~\eqref{e.Gamma}. For the transport, with $b=\b_{m-1}$ and $\Gamma=\Gamma_m$,
\begin{equation*}
 \ad(b\cdot\nabla)=\sum_{i,j,l}\Gamma_{jl}\bigl((\partial_j\partial_lb_i)\,\partial_i+2\,(\partial_jb_i)\,\partial_i\partial_l\bigr)=\nabla\cdot\bigl(\nabla b\,\Gamma+\Gamma(\nabla b)^{\mathsf T}\bigr)\nabla\,,
\end{equation*}
because~$b$ is divergence free. Together,
\begin{equation}\label{e.firstcomm}
 -\ad(\partial_t+\b_{m-1}\cdot\nabla)=\nabla\cdot\bigl(\J_m-\kappa_{m-1}I-\nabla\b_{m-1}\Gamma_m-\Gamma_m(\nabla\b_{m-1})^{\mathsf T}\bigr)\nabla\,.
\end{equation}
The matrices~$\J_m$ and~$\Gamma_m$ do not depend on~$x$. So~$\Delta_\Gamma$ commutes with~$\nabla$, with $\nabla\cdot\J_m\nabla$ and with $\kappa_{m-1}\Delta$. In the sum over~$n$, the term $\nabla\cdot\J_m\nabla$ of~\eqref{e.firstcomm} cancels the leading part of~$\Mtot_m$. By the definition~\eqref{e.flux},
\begin{equation*}
 \sum_{n=0}^N\frac{(-\ad)^n}{n!}\,\overline{\Lop}_m=\partial_t+\b_{m-1}\cdot\nabla-\kappa_{m-1}\Delta-\nabla\cdot\sum_{d=2}^{3N+1}A_{m-1,d}\nabla^{d-1}\,.
\end{equation*}

\emph{Step 4.} We insert the mollifiers. The last operator is~$\Lop_{m-1}$, except that it contains all coefficients with $d>N$ and no mollifier~$S_m$. On the left side of~\eqref{e.glued}, the mollifier~$S_{m+1}$ is missing. With $F=\mathcal EY$, the
identities~\eqref{e.glued} and~\eqref{e.conjugated} give~\eqref{e.identity} with the residual
\begin{equation}\label{e.fiveterms}
\begin{aligned}
 \Res_mY={}&-\sum_k\pi_k\sum_{n>N}W^{(k)}_n\mathcal EY+\sum_k\pi_k'\bigl(\corr^{(k)}-1\bigr)\mathcal EY\\
 &-\corr_m\sum_{\substack{i,n\le N\\i+n>N}}\frac{\Delta_\Gamma^i}{i!}\,\frac{(-\ad)^n}{n!}\,\overline{\Lop}_mY\\
 &-\lift_m\,\nabla\cdot\Bigl(\sum_{d=2}^NA_{m-1,d}\nabla^{d-1}(1-S_m)Y+\sum_{d=N+1}^{3N+1}A_{m-1,d}\nabla^{d-1}Y\Bigr)\\
 &+\nabla\cdot\sum_{d=2}^NA_{m,d}\nabla^{d-1}(1-S_{m+1})\lift_mY\,.
\end{aligned}
\end{equation}
All coefficients are continuous in~$(t,x)$ with their derivatives in~$x$, and the lift uses at most~$3N$ derivatives of~$Y$. Hence
\begin{equation*}
 \lift_mY\in C([t_1,t_2];H^2)\qquad\text{and}\qquad\partial_t\lift_mY,\ \Res_mY\in C([t_1,t_2];L^2)\,.
\end{equation*}
So~\eqref{e.identity} holds in~$L^2$ at every time, and~$\lift_mY$ is also a weak solution of this equation.
\end{proof}

For $m>M$, the matrix~$\Gamma_m$ is zero. Then $\mathcal E=1$, the third term of the residual vanishes, and the lift is~$\corr_m$.
\section{The perturbation of the next level}\label{s.closure}

The coefficients of level~$m$ depend on the coarse field and on the phase of the pulse. Averaging over a wavelength removes the phase. What remains is a function of the coarse field alone, and it is of the same kind as before. This section proves that homogenizing one level thus preserves the class of operators in Definition~\ref{d.operator}. As in Section~\ref{s.lift}, we fix $m>m_0$ and an operator~$\Lop_m$ of level~$m$. We use Proposition~\ref{p.scales}, Lemmas~\ref{l.flow} and~\ref{l.extension}, and Proposition~\ref{p.correctors} on the
recursion of Section~\ref{s.lift}. The theorem is used in Sections~\ref{s.comparison} and~\ref{s.onelevel}. Proposition~\ref{p.newcoef} and Lemma~\ref{l.comm} are used in the estimate of the residual in Subsection~\ref{ss.residual}.

\begin{theorem}[Closure]\label{t.closure}
Let $m>m_0$ and let~$\Lop_m$ be an operator of level~$m$. There is a perturbation of level $m-1$ whose coefficients are the~$A_{m-1,d}$, $2\le d\le N$, of~\eqref{e.flux}. For it, the sum
in~\eqref{e.perturbation}, with $m-1$ in place of~$m$, is at most $C\eps_{m-1}^{q\delta}\le\eps_{m-1}^\delta$.
\end{theorem}

We have to write~$A_{m-1,d}(t,x)$ as an analytic function of the field~$\b_{m-1}$ seen from~$(t,x)$. This field and the variable~$z$ determine the matrix~\eqref{e.chart}, the perturbation of level~$m$ and the solutions of~\eqref{e.recursion}, through the
map~$E_{m,k}$, and the average over~$z$ removes the phase. The formulas make sense for every element of~$\Bset_{m-1}$, not only for the fields that occur.

The size is as in~\eqref{e.closing}. The deformation by the coarse flow contributes at most~$C\eps_{m-1}^{2\delta}$ to the sum in~\eqref{e.perturbation}. The perturbation of level~$m$ is inherited with its size $\eps_m^\delta\le C\eps_{m-1}^{q\delta}$. The exponents~$2\delta$ and~$q\delta$ are larger than~$\delta$, and
this absorbs the constant.

\subsection{The coefficients of a local field}\label{ss.localcoef}

Let $v\in\Bset_{m-1}$ and $t\in\R$. We repeat the definition~\eqref{e.flux} with~$v$ in place of~$\b_{m-1}$. Let~$k$ be odd with $|t-k\tau_m|\le\nf{61}{48}\,\tau_m$, and let~$\Mflux_i^v$ be the mean fluxes of~$v$, defined in Subsection~\ref{ss.sizes}, at the time $t'=t$. As in~\eqref{e.totalflux}, the total mean flux of~$v$ is
the operator
\begin{equation}\label{e.localflux}
 \Mtot^vF(x)=\nabla\Psi_v(t,y)\sum_{i=2}^{2N+1}\bigl(\Mflux_i^v[F\circ\Psi_v(t,\cdot)]\bigr)(y)\,,\qquad x=\Psi_v(t,y)\,,
\end{equation}
for $x\in\C^2$ with $|x|<\nf1{200}\,\eps_{m-1}$. By Lemma~\ref{l.flow}(a), the point $y=X_v(t_{m,k}-t,x,0)$ then satisfies $|y|<\nf1{100}\,\eps_{m-1}$. If two values of~$k$ are possible, both give the same operator, by~\eqref{e.quietflux}. That formula holds for every local field, by the last assertion of Lemma~\ref{l.extension}.

Let~$A_d^v(t,x)$ be the coefficients defined by the right side of~\eqref{e.flux}, with $\Mtot^v$ in place of~$\Mtot_m$ and with the matrix $\nabla v(0,x)$ in place of~$\nabla\b_{m-1}$. The new perturbation consists of the functions
\begin{equation}\label{e.newG}
 G_{m-1,d}(t,v)=\kappa_{m-1}^{-1}\,\eps_{m-1}^{2-d}\,A_d^v(t,0)\,,\qquad 2\le d\le N\,.
\end{equation}

They have the right coefficients. Indeed, let $v=\b_{m-1}^{t,x_0}$ be the field seen from a point~$(t,x_0)$, and let~$x$ be real. Then $\nabla v(0,x)=\nabla\b_{m-1}(t,x_0+x)$, by~\eqref{e.seen}. By~\eqref{e.label} at $t'=t$, the chart~$\Psi_v$ and the mean fluxes of~$v$ are those of~$\b_{m-1}$, translated by the label of~$x_0$ in the
variable~$y$ and by~$x_0$ in the variable~$x$. Hence
\begin{equation}\label{e.translate}
 A_d^v(t,x)=A_{m-1,d}(t,x_0+x)\,,\qquad v=\b_{m-1}^{t,x_0}\,,\quad x\in\R^2\,,\quad|x|<\nf1{200}\,\eps_{m-1}\,,
\end{equation}
and the coefficients of~$\Mtot^v$ and~$\Mtot_m$ are related in the same way.
At $x=0$, this and~\eqref{e.newG} give the formula of Definition~\ref{d.operator}:
\begin{equation*}
 A_{m-1,d}(t,x_0)=\kappa_{m-1}\,\eps_{m-1}^{d-2}\,G_{m-1,d}\bigl(t,\b_{m-1}^{t,x_0}\bigr)\,.
\end{equation*}

\subsection{Their size}\label{ss.newsize}

Let $\sum_dc_d\nabla^{d-1}$ be a flux whose coefficients are smooth on an open set. We say that it \emph{has the bound}~$a$ if, on this set,
\begin{equation}\label{e.fluxbound}
 |\nabla^jc_d|\le C(j)\,a\,\kappa_{m-1}\,r_m^{\,d-2}\,\eps_{m-1}^{-j}\qquad\text{for all }d\ge2\text{ and }j\ge0\,.
\end{equation}
For $a=\eps_{m-1}^{q\delta}$ this is the size that Theorem~\ref{t.closure} asserts. The next proposition contains all coefficients of~\eqref{e.flux}, also those with $d>N$, which~$\Lop_{m-1}$ omits.

\begin{proposition}[Size of the new coefficients]\label{p.newcoef}
Let $v\in\Bset_{m-1}$ and $t\in\R$. For $|x|<\nf1{200}\,\eps_{m-1}$, the fluxes
\begin{equation*}
 \Mtot^v-\J_m\nabla\,,\qquad\bigl(\nabla v(0,\cdot)\Gamma_m+\Gamma_m(\nabla v(0,\cdot))^{\mathsf T}\bigr)\nabla\,,\qquad\sum_{d=2}^{3N+1}A_d^v(t,\cdot)\nabla^{d-1}
\end{equation*}
have the bound~$\eps_{m-1}^{q\delta}$. In particular, at every time and on all of~$\R^2$, so do the three fluxes in~\eqref{e.flux}, with~$\Mtot_m$ and~$\nabla\b_{m-1}$. For $2\le d\le3N+1$ and $j\ge0$, this means that
\begin{equation}\label{e.newbound}
 |\nabla^jA_{m-1,d}|\le C(j)\,\kappa_{m-1}\,r_m^{\,d-2}\,\eps_{m-1}^{q\delta-j}\,.
\end{equation}
\end{proposition}

The third flux arises from the first two by commutators with~$\Delta_\Gamma$, and these gain a power of~$\eps_{m-1}$.

\begin{lemma}[Commutators]\label{l.comm}
If a flux of order at most~$4N$ has the bound~$a$, then its commutator with~$\Delta_\Gamma$ has the bound~$\eps_{m-1}^{\delta/2}a$.
\end{lemma}

\begin{proof}
Since~$\Gamma_m$ does not depend on~$x$,
\begin{equation*}
 \ad(c_d\nabla^{d-1})=(\Delta_\Gamma c_d)\,\nabla^{d-1}+2\,(\Gamma_m\nabla c_d)\cdot\nabla\,\nabla^{d-1}\,.
\end{equation*}
By Proposition~\ref{p.scales}(c) and $\rho_m\le\eps_{m-1}$, the bound for the coefficient of the first term is that of~$c_d$ times
\begin{equation*}
 C\,|\Gamma_m|\,\eps_{m-1}^{-2}\le C\eps_{m-1}^\delta\,.
\end{equation*}
The second term contains one derivative more. In~\eqref{e.fluxbound} it is therefore compared with~$r_m^{\,d-1}$, and the factor is
\begin{equation*}
 C\,\frac{|\Gamma_m|}{\eps_{m-1}\,r_m}\le C\,\eps_{m-1}^\delta\,\frac{\rho_m}{r_m}=C\eps_{m-1}^{\delta-\delta/16}\,.
\end{equation*}
Every further derivative of the coefficients gives the factor~$\eps_{m-1}^{-1}$ that~\eqref{e.fluxbound} allows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.newcoef}]
We estimate the first two fluxes. By Lemma~\ref{l.comm}, applied at most~$N$ times to each of them, the third is then bounded as well, and~\eqref{e.newbound} is~\eqref{e.translate} at $x=0$.

\emph{Step 1.} We consider the mean fluxes~$\Mflux_i^v$ with $i\ge3$. By Proposition~\ref{p.correctors}(a) and Lemma~\ref{l.index}(b), in the variable~$x$ they have index $i-1$ and size~$\kappa_{m-1}\ebar_m^{-1}$. The matrix~$\nabla\Psi_v$ in~\eqref{e.localflux} is bounded, with derivatives as in Lemma~\ref{l.flow}(a). So the
coefficient of~$\nabla^{d-1}$ is at most
\begin{equation*}
 C\kappa_{m-1}\,\ebar_m^{\,d-2}\,\eps_{m-1}^{q\delta(i-d)}\,,\qquad 2\le d\le i\,.
\end{equation*}
For $d=2$ the last factor is at most~$\eps_{m-1}^{q\delta}$. For $d\ge3$ we use the distance between the lengths~$\ebar_m$ and~$r_m$. By~\eqref{e.lengthbounds} and~\eqref{e.lengths},
\begin{equation*}
 \frac{\ebar_m}{r_m}=\frac{\ebar_m}{\rho_m}\,\eps_{m-1}^{-\delta/16}\le C\eps_{m-1}^{2\delta}\,,
\end{equation*}
so that $\ebar_m^{\,d-2}\le C\eps_{m-1}^{2\delta}r_m^{\,d-2}$. Each derivative in~$x$ gives a factor~$C\eps_{m-1}^{-1}$, by Definition~\ref{d.index}.

\emph{Step 2.} We consider~$\Mflux_2^v$. By Proposition~\ref{p.correctors}(b), it is $\J_m\nabla_y$ up to a term~$R\nabla_y$, where the matrix~$R$ depends on time only and $|R|\le C\kappa_{m-1}\eps_{m-1}^{2\delta}$. In the variable~$x$, by the chain rule as in~\eqref{e.chain}, the flux~$\J_m\nabla_y$ becomes
\begin{equation*}
 \nabla\Psi_v\,\J_m\,(\nabla\Psi_v)^{\mathsf T}\,\nabla\,.
\end{equation*}
Since $|\J_m|\le C\kappa_{m-1}$ by Proposition~\ref{p.correctors}, and~$\nabla\Psi_v$ differs from the identity by at most~$C\eps_{m-1}^{2\delta}$, the difference from~$\J_m\nabla$ satisfies
\begin{equation*}
 \bigl|\nabla\Psi_v\,\J_m\,(\nabla\Psi_v)^{\mathsf T}-\J_m\bigr|\le C\kappa_{m-1}\,\eps_{m-1}^{2\delta}\,.
\end{equation*}
The flux~$R\nabla_y$ becomes $\nabla\Psi_v\,R\,(\nabla\Psi_v)^{\mathsf T}\nabla$, and the same bound holds. The derivatives of both matrices satisfy the corresponding bounds, by Lemma~\ref{l.flow}(a). Together with Step~1, $\Mtot^v-\J_m\nabla$ has the bound~$\eps_{m-1}^{q\delta}$.

\emph{Step 3.} We consider the second flux, where only $d=2$ occurs. By~\eqref{e.fields}, $|\nabla v|\le64\,\eps_{m-1}^{\beta-2}$, with Cauchy's estimate for the derivatives, and $\rho_m^2\le\kappa_{m-1}h_m$ by~\eqref{e.lengths}. Proposition~\ref{p.scales}(c) and Lemma~\ref{l.times} give
\begin{equation*}
 |\Gamma_m|\,|\nabla v|\le C\eps_{m-1}^\delta\,\rho_m^2\,\eps_{m-1}^{\beta-2}\le C\eps_{m-1}^\delta\,\kappa_{m-1}\,h_m\,\eps_{m-1}^{\beta-2}\le C\kappa_{m-1}\,\eps_{m-1}^{3\delta}\,.
\end{equation*}
Since $3\delta>q\delta$, this is more than required.
\end{proof}

\subsection{Proof of Theorem~\ref{t.closure}}\label{ss.closureproof}

By~\eqref{e.newG} and Proposition~\ref{p.newcoef} with $j=0$ and $x=0$,
\begin{equation*}
 \sup|G_{m-1,d}|\le C\Bigl(\frac{r_m}{\eps_{m-1}}\Bigr)^{d-2}\eps_{m-1}^{q\delta}\,.
\end{equation*}
The weights in~\eqref{e.perturbation}, with $m-1$ in place of~$m$, are the inverse powers. The sum over $2\le d\le N$ is therefore at most
\begin{equation*}
 C\eps_{m-1}^{q\delta}=C\eps_{m-1}^{(q-1)\delta}\,\eps_{m-1}^\delta\le\eps_{m-1}^\delta\,,
\end{equation*}
because the first factor is at most one if~$m_0$ is large enough. Here the constant depends neither on the level nor on the perturbation of level~$m$. The choice of~$m_0$ is therefore the same for all levels, and nothing accumulates.

It remains to show that the functions~$G_{m-1,d}$ are analytic in the sense of Subsection~\ref{ss.operators}. By Proposition~\ref{p.correctors}(d), the coefficients of the mean fluxes~$\Mflux_i^v$ are continuous in $(t,y,v)$, holomorphic in~$y$, and holomorphic along holomorphic families~$(v_\omega)$. By~\eqref{e.localchart} and
Lemma~\ref{l.flow}, the same holds for the chart and for its inverse
\begin{equation*}
 x\mapsto X_v(t_{m,k}-t,\,x,\,0)\,.
\end{equation*}
The coefficients of~$\Mtot^v$ in the variable~$x$ and those of~\eqref{e.flux} are obtained from these functions and from $\nabla v(0,x)$ by sums, products, compositions and derivatives in~$x$. We check that these operations preserve the three properties.

For compositions, consider a coefficient of~$\Mflux_i^v$ along a holomorphic family~$(v_\omega)$. It is a continuous function of~$(y,\omega)$, holomorphic in~$y$ and in~$\omega$ separately, and therefore holomorphic in both variables together, by Osgood's lemma. It remains holomorphic in~$\omega$ if we insert for~$y$ the point given by the inverse chart of~$v_\omega$. A derivative in~$x$ is given by Cauchy's integral formula over small circles, which preserves continuity and holomorphy.

The matrices~$\J_m$ and~$\Gamma_m$ are continuous functions of time. Hence the functions $A_d^v(t,x)$ are continuous in $(t,x,v)$, first for~$t$ in the open interval $|t-k\tau_m|<\nf{61}{48}\,\tau_m$. These intervals cover~$\R$, and where two of them overlap, both values of~$k$ give the same functions. At $x=0$ we obtain a bounded continuous function~$G_{m-1,d}$ on $\R\times\Bset_{m-1}$ which is holomorphic along holomorphic families.

If~$v$ is real at real points, then all the functions above are real at real points, and~$G_{m-1,d}(t,v)$ is real. So the functions~$G_{m-1,d}$, $2\le d\le N$, form a perturbation of level $m-1$. Its coefficients are those of~\eqref{e.flux}, by~\eqref{e.translate}. \qed

\medskip
The proof is the same above level~$M$. There $\Gamma_m=0$, the commutators vanish, and the enhancement by the pulses, which is not counted as a diffusivity, is the matrix~$R$ in Step~2 of the proof of Proposition~\ref{p.newcoef}.
\section{Comparison of two levels}\label{s.comparison}

At an anchor there are no oscillations, and the lift is the identity. Two solutions of neighboring levels can therefore start from the same smooth datum at this time, without an error. This section shows that afterwards the solution of level~$m$ follows the lift of the solution of level $m-1$. It uses the identity of Theorem~\ref{t.lift}, Section~\ref{s.closure} and Lemmas~\ref{l.solutions} and~\ref{l.energy}. The result is used in Section~\ref{s.onelevel}, where
smooth data are constructed, and again in Subsection~\ref{ss.sharp}.

\begin{theorem}[Comparison]\label{t.comparison}
Let $m>m_0$, let~$\Lop_m$ be an operator of level~$m$, and let~$\Lop_{m-1}$ and~$\lift_m$ be as in Theorem~\ref{t.lift}. Let~$t_*$ be an anchor of level~$m$, let $F\in H^{12N}(\T^2)$, and let
\begin{equation*}
 \Lop_mU=0\quad\text{and}\quad\Lop_{m-1}Y=0\quad\text{on }[t_*,t_*+1]\,,\qquad U(t_*)=Y(t_*)=F\,.
\end{equation*}
For $t_*\le t\le t_*+1$,
\begin{equation}\label{e.comparison}
 \|U(t)-\lift_mY(t)\|\le C\eps_{m-1}^8\|F\|_{H^{12N}_{\rho_m}}
\end{equation}
and
\begin{equation}\label{e.returned}
 \|Y(t)\|_{H^{12N}_{\rho_m}}\le\|F\|_{H^{12N}_{\rho_m}}\,,\qquad \|\lift_mY(t)\|_{H^6_{\lambda_m}}\le C\|F\|_{H^{12N}_{\rho_m}}\,.
\end{equation}
\end{theorem}

Since the lift is the identity at the anchor, the difference vanishes at the beginning. From then on, $U-\lift_mY$ solves the equation of level~$m$ with the force~$-\Res_mY$, and the energy estimate does not amplify it.

Section~\ref{s.onelevel} uses the theorem in two ways, and these explain the numbers in it. The power~$8$ is large enough to turn the error in~$L^2$ into a small error in the H\"older norm, by interpolation with the six derivatives in~\eqref{e.returned}. The
norm of~$Y$ is that of the datum, with the same number of derivatives and with constant one. The comparison can therefore be repeated from one anchor to the next without a loss.

\subsection{The residual}\label{ss.residual}

We prove the bound~\eqref{e.residual} for the five terms of~\eqref{e.fiveterms}. Each of them contains a large factor, the inverse of a time, and a small factor, which is a high power because~$N$ is large. The large factors are bounded by
\begin{equation}\label{e.losses}
 \frac{\kappa_m}{\eps_m^2}+\frac{\kappa_{m-1}}{\rho_m^2}+\frac1{\tau_m}\le C\eps_{m-1}^{-3}\,.
\end{equation}
The diffusivities are bounded. For the first factor, the bound follows from $\eps_m^{-2}\le C\eps_{m-1}^{-2q}$ and $2q<3$. By~\eqref{e.lengths}, the second is at most $h_m^{-1}+C(\eps_{m-1}^{-2}+\eps_{m-1}^{\beta-2})$. The times are given in~\eqref{e.times}, and their exponents are less than~$2$.

Three estimates express that the operators of Section~\ref{s.lift} are bounded on functions which are smooth at the length~$\rho_m$. By Proposition~\ref{p.scales}(c), for $n+2i\le12N$,
\begin{equation}\label{e.gamma}
 \|\Delta_\Gamma^if\|_{H^n_{\rho_m}}\le C\eps_{m-1}^{\delta i}\,\|f\|_{H^{n+2i}_{\rho_m}}\,.
\end{equation}
The second estimate is for the lift. By Theorem~\ref{t.lift}(b), which extends to~$f$ by approximation, and since $\eps_m\le\ebar_m\le C\rho_m$, the operator~$\corr_m$ uses at most~$N$ derivatives, and by~\eqref{e.gamma} the exponential uses at most~$2N$. Hence
\begin{equation}\label{e.liftbound}
 \eps_m^i\,\|\nabla^i\lift_mf\|\le C\,\|f\|_{H^{3N+i}_{\rho_m}}\,,\qquad 0\le i\le 9N\,.
\end{equation}
Thirdly, let~$\Phi$ be a flux of order at most~$3N$ which has the bound~$a$ in the sense of~\eqref{e.fluxbound}. Since $r_m\le\rho_m\le\eps_{m-1}$, every derivative gives a factor of at most~$\rho_m^{-1}$, and
\begin{equation}\label{e.fluxnorm}
 \|\nabla\cdot\Phi f\|_{H^n_{\rho_m}}\le C\,a\,\frac{\kappa_{m-1}}{\rho_m^2}\,\|f\|_{H^{n+3N+1}_{\rho_m}}\,,\qquad n\le 9N-1\,.
\end{equation}

\begin{proof}[Proof of~\eqref{e.residual}]
Table~\ref{t.gains} lists the factors that we prove for each term, and the number of derivatives of~$Y$ that are used. This number is at most~$12N$. Since $\delta N\ge200$, all the factors in the third column are at most~$C\eps_{m-1}^{12}$. With~\eqref{e.losses}, this proves~\eqref{e.residual}, even with the power~$9$.

\begin{table}[!htb]
\centering\small
\renewcommand{\arraystretch}{1.3}
\[
\setlength{\arraycolsep}{9pt}
\begin{array}{lccc}
\hline
\text{term of }\eqref{e.fiveterms}&\text{large factor}&\text{small factor}&\text{derivatives}\\\hline
W_n\text{ with }n>N&\kappa_m\eps_m^{-2}&\eps_{m-1}^{q\delta(N+1)}&5N+1\\
\text{derivatives of the cutoffs}&\tau_m^{-1}&\exp(-c\,\eps_{m-1}^{-4\delta})&3N\\
\text{products with }i+n>N&\kappa_{m-1}\rho_m^{-2}&\eps_{m-1}^{\delta N/2}&6N+1\\
A_{m-1,d}\text{ with }d>N&\kappa_{m-1}\rho_m^{-2}&\eps_{m-1}^{\delta(N-1)/16}&6N+1\\
1-S_m&\kappa_{m-1}\rho_m^{-2}&\eps_{m-1}^{\delta N/16}&4N+2\\
1-S_{m+1}&\kappa_m\eps_m^{-2}&\eps_m^{\delta N/16}&4N+2\\\hline
\end{array}
\]
\caption{The terms of the residual. Each is at most a multiple of the product of the two factors and of the norm of~$Y$ in~$H^{12N}_{\rho_m}$.}
\label{t.gains}
\end{table}

\emph{The recursion.} By Proposition~\ref{p.correctors}(a) and Lemma~\ref{l.index}(b),~(c), for $N<n\le3N+1$,
\begin{equation*}
 \|W^{(k)}_n\mathcal EY\|\le C\,\frac{\kappa_m}{\eps_m^2}\,\eps_{m-1}^{q\delta n}\,\|\mathcal EY\|_{H^n_{\rho_m}}\,,
\end{equation*}
and~\eqref{e.gamma} bounds the norm of~$\mathcal EY$. At a time with $\pi_k'(t)\ne0$, we have $\nf34\,\tau_m\le|t-k\tau_m|\le\nf54\,\tau_m$. There $\corr^{(k)}-1$ is zero or exponentially small, by Proposition~\ref{p.correctors}(c), and $|\pi_k'|\le C\tau_m^{-1}$.

\emph{The conjugation.} In the third term of~\eqref{e.fiveterms}, $n\ge1$. By~\eqref{e.firstcomm}, and since $\J_m\nabla$ commutes with~$\Delta_\Gamma$,
\begin{equation*}
 -\ad\,\overline{\Lop}_m=\nabla\cdot\Bigl(\bigl(\J_m-\kappa_{m-1}I-\nabla\b_{m-1}\Gamma_m-\Gamma_m(\nabla\b_{m-1})^{\mathsf T}\bigr)\nabla+\ad\bigl(\Mtot_m-\J_m\nabla\bigr)\Bigr)\,.
\end{equation*}
By Proposition~\ref{p.newcoef} and Lemma~\ref{l.comm}, and since $|\J_m|\le C\kappa_{m-1}$, the flux in the large bracket has a constant as its bound. Every further commutator gains~$\eps_{m-1}^{\delta/2}$. The operator~$\corr_m$ in front is bounded by Theorem~\ref{t.lift}(b), and uses~$N$ derivatives. By~\eqref{e.gamma} and~\eqref{e.fluxnorm}, the product with the indices~$i$ and~$n$ therefore has the small factor
\begin{equation*}
 \eps_{m-1}^{\delta i}\,\eps_{m-1}^{\delta(n-1)/2}\le\eps_{m-1}^{\delta N/2}\,,\qquad i+n\ge N+1\,.
\end{equation*}

\emph{The coarse flux.} By Proposition~\ref{p.newcoef}, the coefficient~$A_{m-1,d}$ contains the factor~$r_m^{\,d-2}$. The derivatives of~$Y$ are measured at the longer length~$\rho_m$. For $d>N$ this gives
\begin{equation*}
 \|\nabla\cdot A_{m-1,d}\nabla^{d-1}Y\|_{H^{3N}_{\rho_m}}\le C\,\frac{\kappa_{m-1}}{\rho_m^2}\,\Bigl(\frac{r_m}{\rho_m}\Bigr)^{d-2}\,\|Y\|_{H^{6N+1}_{\rho_m}}\,,
\end{equation*}
and the power of $r_m/\rho_m=\eps_{m-1}^{\delta/16}$ is at least $N-1$. The lift is applied to this function, and~\eqref{e.liftbound} with $i=0$ bounds the result.

For $d\le N$, the mollifier produces the missing powers. By~\eqref{e.mollifier}, for $n\ge d-1$,
\begin{equation*}
 r_m^{\,d-2}\,\|\nabla^n(1-S_m)Y\|\le r_m^{\,N}\,\|\nabla^{n+N+2-d}\,Y\|=\eps_{m-1}^{\delta N/16}\,\rho_m^N\,\|\nabla^{n+N+2-d}\,Y\|\,.
\end{equation*}
In the norm of~$H^{3N}_{\rho_m}$, some of the derivatives may fall on the coefficient. By~\eqref{e.newbound}, each of them gives a factor $C\eps_{m-1}^{-1}\le C\rho_m^{-1}$, which is what a derivative of~$Y$ gives. Hence
\begin{equation*}
 \|\nabla\cdot A_{m-1,d}\nabla^{d-1}(1-S_m)Y\|_{H^{3N}_{\rho_m}}\le C\,\frac{\kappa_{m-1}}{\rho_m^2}\,\eps_{m-1}^{\delta N/16}\,\|Y\|_{H^{4N+2}_{\rho_m}}\,,
\end{equation*}
and we apply~\eqref{e.liftbound} again.

\emph{The fine mollifier.} By~\eqref{e.liftbound}, $\lift_mY$ is smooth at the length~$\eps_m$ only. This suffices, because $r_{m+1}\le\lambda_m\eps_m^{\delta/16}\le\eps_m^{1+\delta/16}$. By Lemma~\ref{l.coefficients} and~\eqref{e.mollifier}, the last term is at most
\begin{equation*}
 C\kappa_m\,r_{m+1}^{N}\,\sum_{i=1}^2\eps_m^{i-2}\,\|\nabla^{N+i}\lift_mY\|\le C\,\frac{\kappa_m}{\eps_m^2}\,\Bigl(\frac{r_{m+1}}{\eps_m}\Bigr)^N\,\|Y\|_{H^{4N+2}_{\rho_m}}\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Proof of Theorem~\ref{t.comparison}}\label{ss.comparisonproof}

By Theorem~\ref{t.closure}, $\Lop_{m-1}$ is an operator of level $m-1\ge m_0$. Since $\rho_m\le\lambda_{m-1}$, Lemma~\ref{l.energy}(a) at level $m-1$ gives the first bound in~\eqref{e.returned}. For the second, we use~\eqref{e.liftbound} with $i\le6$. Since $\lambda_m\le\eps_m$,
\begin{equation*}
 \|\lift_mY(t)\|_{H^6_{\lambda_m}}\le C\,\|Y(t)\|_{H^{3N+6}_{\rho_m}}\le C\,\|F\|_{H^{12N}_{\rho_m}}\,.
\end{equation*}

We turn to~\eqref{e.comparison}. By Lemma~\ref{l.solutions}, $Y$ has the regularity that Theorem~\ref{t.lift}(c) requires. As we saw at the end of Subsection~\ref{ss.identity}, $\lift_mY$ is a weak solution of~\eqref{e.identity}. Since $\Lop_{m-1}Y=0$ and~$\lift_m(t_*)$ is the identity, the difference $U-\lift_mY$ is the weak solution of
\begin{equation*}
 \Lop_m(U-\lift_mY)=-\Res_mY\,,\qquad(U-\lift_mY)(t_*)=0\,.
\end{equation*}
Lemma~\ref{l.energy}(a) with $n=0$, the bound~\eqref{e.residual} and the first bound in~\eqref{e.returned} give
\begin{equation*}
 \|U(t)-\lift_mY(t)\|\le\int_{t_*}^t\|\Res_mY(t')\|\dd t'\le C\eps_{m-1}^8\,\|F\|_{H^{12N}_{\rho_m}}\,,\qquad t_*\le t\le t_*+1\,.
\end{equation*}
This is~\eqref{e.comparison}. \qed
\section{One level}\label{s.onelevel}

The comparison of two levels needs a smooth datum, and we are given one in~$L^2$. In the energy, the smoothing by the pulses cannot be seen directly, because transport conserves the energy. It couples the low frequencies to the high ones, where diffusion is strong, and this becomes visible in the product of neighboring Fourier coefficients. This section shows in this way that the pulses turn a datum
in~$L^2$ into a smooth one, after a number of blocks which is bounded uniformly in the level. Then it reads the H\"older norm of a solution of level~$m$ from that of the coarse solution, and this proves Theorem~\ref{t.level}. The section uses the lift, the closure and the comparison of Sections~\ref{s.lift}--\ref{s.comparison}, and the scales, the charts and the energy estimate of Sections~\ref{s.flows} and~\ref{s.energy}. The other sections use only Theorem~\ref{t.level}.

\subsection{One block}\label{ss.block}

We first consider the model of Subsection~\ref{ss.toy.block} on a block $[t_a,t_b]$ of a level~$m$ with $m_0<m\le M$, now for all pulses of the block together:
\begin{equation}\label{e.model}
 \partial_tf+2\pi\eps_m^{\beta-1}\sum_{k\in2\Z+1}\zeta_{m,k}\cos\Bigl(\frac{2\pi}{\eps_m}\,e_{(k)}^\perp\cdot y\Bigr)\,e_{(k)}\cdot\nabla f=\kappa_m\Delta f\,.
\end{equation}
The Fourier coefficients of~$f$ are
\begin{equation*}
 \hat f(t,\xi')=\int_{\T^2}f(t,y)\,e^{-2\pi i\xi'\cdot y}\dd y\,,\qquad\xi'\in\Z^2\,.
\end{equation*}
Since~$\eps_m^{-1}$ is an integer, those at the frequencies $\xi+\eps_m^{-1}\Z^2$ evolve independently of the others. For a low frequency $\xi\in\Z^2$, $|\xi_1|,|\xi_2|\le\nf1{(2\eps_m)}$, we denote the energy of its coset by
\begin{equation*}
 \mathsf E_\xi(t)=\sum_{\xi'\in\xi+\eps_m^{-1}\Z^2}|\hat f(t,\xi')|^2\,.
\end{equation*}

\begin{lemma}[Decay of the pulses]\label{l.coset}
Let $m_0<m\le M$, let~$f$ solve~\eqref{e.model} on a block $[t_a,t_b]$ of level~$m$, and let~$\xi$ be a low frequency. Then
\begin{equation*}
 \mathsf E_\xi(t_b-\tau_m')\le\exp\Bigl(-c\,h_m\sum_{i=1,2}\min\Bigl\{\kappa_{m-1}\xi_i^2,\frac{\kappa_m}{\eps_m^2}\Bigr\}\Bigr)\,\mathsf E_\xi(t_a)\,.
\end{equation*}
\end{lemma}

The energy itself does not reveal the decay, because transport conserves it. As long as the energy sits in the low mode, it decreases only at the slow rate of molecular diffusion. But the pulse carries the low mode to its two neighbors, the frequencies $\xi\pm\eps_m^{-1}e_{(k)}^\perp$, where diffusion is
strong. This motion is visible in the product of the low mode with its neighbors: the derivative of the product in time contains the energy of the low mode, with a sign. As in the theory of hypocoercivity~\cite{Villani09}, we add a small multiple of this product to the energy. The multiple contains the third power of the
cutoff~$\zeta_{m,k}$, so that the functional returns to the energy between two pulses.

\begin{proof}
We derive the equations of the low mode and of its neighbors, show that the functional decays while a pulse acts, and integrate over the block. The function~$f$ is smooth for $t>t_a$ and continuous on $[t_a,t_b]$ with values in~$L^2(\T^2)$, so that the functions of time below can be differentiated.

\emph{Step 1.} We write the equation in Fourier variables. Let
\begin{equation*}
 \nu=\frac{4\pi^2\kappa_m}{\eps_m^2}
\end{equation*}
be the rate at which~$\kappa_m$ damps a wave of length~$\eps_m$. While pulse~$k$ acts, the cosine in~\eqref{e.model} connects each frequency with two others, at the distance~$\eps_m^{-1}$ in the direction~$e_{(k)}^\perp$. The component along~$e_{(k)}$ is the same for all the frequencies $\xi'\in\xi+\eps_m^{-1}\Z e_{(k)}^\perp$ which are connected in this way, and
\begin{equation}\label{e.modes}
\begin{gathered}
 \frac{\mathrm d}{\mathrm dt}\hat f(\xi')=-\nu\,\eps_m^2|\xi'|^2\hat f(\xi')-\frac{i\nu\Omega}{\sqrt2}\,\zeta_{m,k}\Bigl(\hat f\bigl(\xi'+\eps_m^{-1}e_{(k)}^\perp\bigr)+\hat f\bigl(\xi'-\eps_m^{-1}e_{(k)}^\perp\bigr)\Bigr)\,,\\
 \Omega=\frac1{\sqrt2}\,\frac{\eps_m^\beta}{\kappa_m}\;\eps_m\,e_{(k)}\cdot\xi\,.
\end{gathered}
\end{equation}
The number~$\Omega$ is the P\'eclet number times the frequency along the pulse, in units of~$1/\eps_m$. It compares the transport between neighboring frequencies with diffusion, and it may be small or large.

Let $f_0=\hat f(\xi)$ be the low mode, and let~$f_\perp$ be the family of all the other Fourier coefficients of its coset. Then $\mathsf E_\xi=|f_0|^2+|f_\perp|^2$. The frequencies of~$f_\perp$ have a component of size at least~$\nf1{(2\eps_m)}$. Since transport conserves the energy of the coset,
\begin{equation}\label{e.cosetenergy}
 \frac{\mathrm d}{\mathrm dt}\mathsf E_\xi\le-2\nu\,\eps_m^2|\xi|^2\,|f_0|^2-\frac\nu2\,|f_\perp|^2\,.
\end{equation}
The two neighbors of the low mode enter through the combination
\begin{equation*}
 f_1=\frac1{\sqrt2}\Bigl(\hat f\bigl(\xi+\eps_m^{-1}e_{(k)}^\perp\bigr)+\hat f\bigl(\xi-\eps_m^{-1}e_{(k)}^\perp\bigr)\Bigr)\,,\qquad|f_1|\le|f_\perp|\,.
\end{equation*}
We differentiate its product with the low mode. By~\eqref{e.modes}, transport contributes to the derivative of $\Im(\overline{f_0}f_1)$ the terms
\begin{equation*}
 -\nu\Omega\,\zeta_{m,k}\Bigl(|f_0|^2-|f_1|^2+\frac12\Re\Bigl(\overline{f_0}\,\Bigl(\hat f\bigl(\xi+2\eps_m^{-1}e_{(k)}^\perp\bigr)+\hat f\bigl(\xi-2\eps_m^{-1}e_{(k)}^\perp\bigr)\Bigr)\Bigr)\Bigr)\,.
\end{equation*}
Diffusion damps the low mode at a rate of at most~$\nf\nu2$, and each of its neighbors at a rate of at most~$\nf{5\nu}2$. By the Cauchy--Schwarz inequality,
\begin{equation}\label{e.product}
 \Bigl|\frac{\mathrm d}{\mathrm dt}\Im\bigl(\overline{f_0}f_1\bigr)+\nu\Omega\,\zeta_{m,k}|f_0|^2\Bigr|\le\nu|\Omega|\,\zeta_{m,k}\bigl(|f_\perp|^2+|f_0||f_\perp|\bigr)+3\nu\,|f_0||f_\perp|\,.
\end{equation}
The term with~$|f_0|^2$ on the left side is what the pulse takes from the low mode. All the terms on the right side contain a factor~$|f_\perp|$, and the dissipation in~\eqref{e.cosetenergy} can absorb them.

\emph{Step 2.} We define the functional and show that it decays. While pulse~$k$ acts, let
\begin{equation*}
 \mathsf F=\mathsf E_\xi+\frac1{200}\,\frac\Omega{1+\Omega^2}\,\zeta_{m,k}^3\,\Im\bigl(\overline{f_0}f_1\bigr)\,,\qquad \mathsf p=\frac{|\Omega|}{(1+\Omega^2)^{\nf12}}\,\zeta_{m,k}^2\,,
\end{equation*}
and let $\mathsf F=\mathsf E_\xi$ and $\mathsf p=0$ at the other times. The claim is that
\begin{equation}\label{e.functional}
 \frac{\mathrm d}{\mathrm dt}\mathsf F\le-\frac\nu4\Bigl(\eps_m^2|\xi|^2+\frac{\mathsf p^2}{200}\Bigr)\mathsf F\,.
\end{equation}

We differentiate the second term of~$\mathsf F$. By~\eqref{e.product}, the main contribution is a negative multiple of~$\mathsf p^2|f_0|^2$. We compare the others with it, beginning with the derivative of the cutoff. By~\eqref{e.cutoff} and the last bound in~\eqref{e.lengthbounds}, for~$m_0$ large enough,
\begin{equation*}
 |\zeta_{m,k}'|\le\frac C{\tau_m}\le C\eps_{m-1}^{4\delta}\,\frac{\kappa_m}{\eps_m^2}\le\nu\,.
\end{equation*}
A pulse is long compared with the time of diffusion across a wavelength. Hence
\begin{equation*}
 \frac{|\Omega|}{1+\Omega^2}\cdot3\zeta_{m,k}^2|\zeta_{m,k}'|\,|f_0||f_1|\le3\nu\,\mathsf p\,|f_0||f_\perp|\,,
\end{equation*}
and by Young's inequality the main contribution absorbs this term. This is the reason for the third power. With the square of the cutoff in the functional, the main contribution would contain~$\zeta_{m,k}^3|f_0|^2$ and this term $\zeta_{m,k}|f_0||f_\perp|$. The bound for~$\zeta_{m,k}'$ alone would not
suffice at the beginning and at the end of a pulse, where~$\zeta_{m,k}$ is small.

The diffusion term in~\eqref{e.product} satisfies the same bound, since $\zeta_{m,k}\le1$. The remaining two terms are~$\nu\mathsf p^2|f_\perp|^2$ and $\nu\mathsf p^2|f_0||f_\perp|$, and $\mathsf p\le1$. Together,
\begin{equation*}
\begin{aligned}
 \frac{\mathrm d}{\mathrm dt}\Bigl(\frac\Omega{1+\Omega^2}\,\zeta_{m,k}^3\,\Im\bigl(\overline{f_0}f_1\bigr)\Bigr)&\le\nu\Bigl(-\mathsf p^2|f_0|^2+7\,\mathsf p|f_0||f_\perp|+|f_\perp|^2\Bigr)\\
 &\le\nu\Bigl(-\frac34\,\mathsf p^2|f_0|^2+50\,|f_\perp|^2\Bigr)\,.
\end{aligned}
\end{equation*}
We divide by~$200$ and add~\eqref{e.cosetenergy}. Half of the dissipation of~$f_\perp$ remains:
\begin{equation*}
 \frac{\mathrm d}{\mathrm dt}\mathsf F\le-\nu\Bigl(2\eps_m^2|\xi|^2+\frac{3\,\mathsf p^2}{800}\Bigr)|f_0|^2-\frac\nu4\,|f_\perp|^2\,.
\end{equation*}
Since $\eps_m^2|\xi|^2\le\nf12$ and $\mathsf p\le1$, and since~$\mathsf F$ differs from~$\mathsf E_\xi$ by at most~$\nf{\mathsf E_\xi}{800}$, this implies~\eqref{e.functional}.

\emph{Step 3.} We integrate over the block. At most one pulse acts at a time, and none at the times~$t_a$ and $t_b-\tau_m'$. So~$\mathsf F$ is continuous and equal to~$\mathsf E_\xi$ at these two times, and by~\eqref{e.functional}
\begin{equation}\label{e.cosetint}
 \mathsf E_\xi(t_b-\tau_m')\le\exp\Bigl(-c\,\nu\int_{t_a}^{t_b-\tau_m'}\bigl(\eps_m^2|\xi|^2+\mathsf p(t)^2\bigr)\dd t\Bigr)\,\mathsf E_\xi(t_a)\,.
\end{equation}
By Lemma~\ref{l.times}, $h_m\ge81\tau_m$, and hence $h_m\ge9\tau_m'$ by~\eqref{e.scales}. So the interval $[t_a+2\tau_m',t_b-2\tau_m']$ has at least half the length of the block. In this interval, by~\eqref{e.zeta} and~\eqref{e.cutoff}, the cutoff~$\zeta_{m,k}$ is equal to one for $|t-k\tau_m|\le\nf{\tau_m}3$. Every fourth slot serves the same direction. For $i=1,2$, there is therefore a set of times, of total length at least~$c\,h_m$, at which a pulse with $e_{(k)}=\pm e_i$ acts and its cutoff is equal to one. At these times,
\begin{equation*}
 \nu\,\mathsf p^2\ge\frac\nu2\min\{\Omega^2,1\}\ge c\,\min\Bigl\{\frac{\eps_m^{2\beta}}{\kappa_m}\,\xi_i^2,\,\frac{\kappa_m}{\eps_m^2}\Bigr\}\,.
\end{equation*}
As long as~$\Omega$ is small, this is the rate of Taylor's dispersion. The first term of the integral in~\eqref{e.cosetint} adds molecular diffusion. By~\eqref{e.kapparec}, $\kappa_{m-1}$ is at most a multiple of $\kappa_m+\eps_m^{2\beta}/\kappa_m$. Therefore~$\nu$ times the integral is at least
\begin{equation*}
 c\,h_m\sum_{i=1,2}\Bigl(\kappa_m\xi_i^2+\min\Bigl\{\frac{\eps_m^{2\beta}}{\kappa_m}\,\xi_i^2,\,\frac{\kappa_m}{\eps_m^2}\Bigr\}\Bigr)\ge c\,h_m\sum_{i=1,2}\min\Bigl\{\kappa_{m-1}\xi_i^2,\frac{\kappa_m}{\eps_m^2}\Bigr\}\,.\qedhere
\end{equation*}
\end{proof}

Thus the low frequencies are damped at the length~$\rho_m$, as in~\eqref{e.lowmode}. The other frequencies disappear on the quiet margin at the end of the block, as in~\eqref{e.highmodes}.

\begin{lemma}[Smoothing by the model]\label{l.smoothing}
Let $m_0<m\le M$, and let~$f$ solve~\eqref{e.model} on a block $[t_a,t_b]$ of level~$m$. Then
\begin{equation*}
 \|f(t_b)\|_{H^{12N}_{\rho_m}}\le C\|f(t_a)\|\,.
\end{equation*}
\end{lemma}

\begin{proof}
Every frequency in~$\Z^2$ belongs to the coset of a low frequency. By Parseval's identity, it therefore suffices to prove for every low frequency~$\xi$ that
\begin{equation}\label{e.cosetsmooth}
 \sum_{\xi'\in\xi+\eps_m^{-1}\Z^2}\bigl(1+\rho_m^2|\xi'|^2\bigr)^{12N}|\hat f(t_b,\xi')|^2\le C\,\mathsf E_\xi(t_a)\,.
\end{equation}

We begin with the low mode $\xi'=\xi$, and suppose that $\kappa_{m-1}\xi_i^2\le\kappa_m/\eps_m^2$ for $i=1,2$. The energy of a coset does not increase, and $\rho_m^2\le\kappa_{m-1}h_m$. Lemma~\ref{l.coset} gives
\begin{equation*}
 |\hat f(t_b,\xi)|^2\le\mathsf E_\xi(t_b-\tau_m')\le\exp\bigl(-c\,\rho_m^2|\xi|^2\bigr)\,\mathsf E_\xi(t_a)\,,
\end{equation*}
and the exponential absorbs the weight in~\eqref{e.cosetsmooth}.

All the other terms are much smaller. On the quiet margin $[t_b-\tau_m',t_b]$, equation~\eqref{e.model} is the heat equation. If $\xi'\ne\xi$, then~$|\xi'|$ is at least~$\nf1{(2\eps_m)}$, and
\begin{equation*}
 |\hat f(t_b,\xi')|^2=\exp\bigl(-8\pi^2\kappa_m\tau_m'|\xi'|^2\bigr)\,|\hat f(t_b-\tau_m',\xi')|^2\,.
\end{equation*}
If $\xi'=\xi$ and one of the two inequalities above fails, Lemma~\ref{l.coset} gives
\begin{equation*}
 |\hat f(t_b,\xi)|^2\le\exp\Bigl(-c\,\frac{\kappa_mh_m}{\eps_m^2}\Bigr)\,\mathsf E_\xi(t_a)\,,
\end{equation*}
and $|\xi|\le1/\eps_m$. In both cases, by the last bound in~\eqref{e.lengthbounds}, the exponential is at most
\begin{equation*}
 \exp\Bigl(-c\,\frac{\kappa_m\tau_m'}{\eps_m^2}\bigl(1+\eps_m^2|\xi'|^2\bigr)\Bigr)\le\exp\Bigl(-c\,\eps_{m-1}^{-4\delta}\bigl(1+\eps_m^2|\xi'|^2\bigr)\Bigr)\,.
\end{equation*}
It absorbs every power of~$\eps_{m-1}^{-1}$ and of $1+\eps_m^2|\xi'|^2$. The weight in~\eqref{e.cosetsmooth} is at most a product of such powers, since $\rho_m\le\eps_{m-1}\le C\eps_{m-1}^{1-q}\eps_m$:
\begin{equation*}
 \bigl(1+\rho_m^2|\xi'|^2\bigr)^{12N}\le C\eps_{m-1}^{-24N(q-1)}\bigl(1+\eps_m^2|\xi'|^2\bigr)^{12N}\,.
\end{equation*}
At the time $t_b-\tau_m'$, the coefficients of the coset have the total energy $\mathsf E_\xi(t_b-\tau_m')\le\mathsf E_\xi(t_a)$. We sum over~$\xi'$ and obtain~\eqref{e.cosetsmooth}.
\end{proof}

\begin{proposition}[One block]\label{p.block}
Let $m>m_0$, let~$\Lop_m$ be an operator of level~$m$ and $[t_a,t_b]$ a block of level~$m$. There is a linear operator~$\Pi$ on~$L^2(\T^2)$ with
\begin{equation*}
 \|\Pi g\|\le\|g\|\,,\qquad \|\Pi g\|_{H^{12N}_{\rho_m}}\le C\|g\|\,,\qquad \|U(t_b)-\Pi U(t_a)\|\le C\eps_{m-1}^{q\delta}\|U(t_a)\|
\end{equation*}
for every $g\in L^2(\T^2)$ and every solution~$U$ of $\Lop_mU=0$ on $[t_a,t_b]$.
\end{proposition}

For $m\le M$, $\Pi$ is the solution operator of~\eqref{e.model}, carried to the original coordinates. One energy estimate, with the dissipation bound of Lemma~\ref{l.energy}(c), bounds the difference between~$U$ and the model. For $m>M$, $\Pi$ is the solution operator of~$\Lop_m$ itself, since molecular diffusion smooths at the
length~$\rho_m$ during the quiet margin.

\begin{proof}
Let first $m\le M$. All the pulses of the block have the same center~$t_{m,k}$, and therefore the same chart~\eqref{e.chart}. We omit the index~$k$ and write~$\Psi$ and~$\K$. By Lemma~\ref{l.chart}, $\Psi(t,\cdot)$ is an area-preserving diffeomorphism of the torus at every time of the block. We define
\begin{equation*}
 \Pi g=f(t_b,\cdot)\circ\Psi(t_b,\cdot)^{-1}\,,\qquad\text{where~$f$ solves~\eqref{e.model} with }f(t_a,\cdot)=g\circ\Psi(t_a,\cdot)\,.
\end{equation*}
Neither the changes of variables nor equation~\eqref{e.model} increases the norm of~$L^2(\T^2)$, and this gives the first bound. By Lemma~\ref{l.chart}, the derivatives of order~$i$ of $\Psi(t_b,\cdot)^{-1}$ are at most $C\eps_{m-1}^{1-i}$ for $1\le i\le12N$. Since $\rho_m\le\eps_{m-1}$, the chain rule gives, for $1\le j\le12N$,
\begin{equation*}
 \rho_m^j\,\bigl|\nabla^j(\Pi g)\bigr|\le C\sum_{i=1}^j\rho_m^i\,\bigl|\nabla^if(t_b,\cdot)\bigr|\circ\Psi(t_b,\cdot)^{-1}\,,
\end{equation*}
and the second bound follows from Lemma~\ref{l.smoothing}.

For the third bound, let $\Lop_mU=0$ on the block with $U(t_a)=g$, and let $u(t,y)=U(t,\Psi(t,y))$. In the chart, the transport by~$\b_{m-1}$ disappears, and by~\eqref{e.stream} the pulses are the shear flows~\eqref{e.pulse}. Hence $u-f$ vanishes at the time~$t_a$, and it solves~\eqref{e.model} with the additional term
\begin{equation*}
 \nabla\cdot\Bigl(\kappa_m(\K-I)\nabla u+(\nabla\Psi)^{-1}\Bigl(\sum_{d=2}^NA_{m,d}\nabla^{d-1}S_{m+1}U\Bigr)\circ\Psi\Bigr)
\end{equation*}
on the right side. By Lemma~\ref{l.chart}, $\|\nabla u(t)\|$ is at most $C\|\nabla U(t)\|$. By the same lemma and~\eqref{e.smallflux}, and since $q<2$, the norm of the vector field in the outer parentheses is at most
\begin{equation*}
 C\bigl(\eps_{m-1}^{2\delta}+\eps_m^\delta\bigr)\,\kappa_m\|\nabla U(t)\|\le C\eps_{m-1}^{q\delta}\,\kappa_m\|\nabla U(t)\|\,.
\end{equation*}
We test the equation of $u-f$ with $u-f$, absorb its gradient in the dissipation, and use Lemma~\ref{l.energy}(c) for~$U$:
\begin{equation*}
 \|U(t_b)-\Pi g\|^2=\|(u-f)(t_b)\|^2\le\frac C{\kappa_m}\int_{t_a}^{t_b}\Bigl(\eps_{m-1}^{q\delta}\,\kappa_m\|\nabla U(t)\|\Bigr)^2\dd t\le C\eps_{m-1}^{2q\delta}\,\|g\|^2\,.
\end{equation*}

Let now $m>M$, and let~$\Pi$ be the solution operator of~$\Lop_m$ on the block. The left side of the third bound is then zero, and the first bound is Lemma~\ref{l.energy}(a) with $n=0$. For the second bound we use the quiet margin. No pulse of level~$m$ acts within the time~$\tau_m'$ of~$t_b$, since the next block begins with a
quiet margin as well. So $\b_m=\b_{m-1}$ at all times within the distance~$h_{m+1}$ of the interval
\begin{equation*}
 [t_1,t_b]\,,\qquad t_1=t_b-\tau_m'+h_{m+1}\,.
\end{equation*}
By its last sentence, Lemma~\ref{l.energy} applies there with $n=12N$ and the length $\rho_m\le\lambda_{m-1}$. We show that this interval is long enough for part~(b) of the lemma. Since $\kappa\in\Kset_M$ and $m-1\ge M$, we have $\kappa_m=\kappa$ and $2\kappa\ge\eps_{m-1}^{\beta-\gamma}$. Hence, for~$m_0$ large enough,
\begin{equation*}
 \frac{\rho_m^2}{\kappa_m}\le\frac{\eps_{m-1}^2}\kappa\le2\eps_{m-1}^{2-\beta+\gamma}\le\frac12\,\tau_m'\le t_b-t_1\,.
\end{equation*}
The third inequality holds because $\tau_m'\asymp\eps_{m-1}^{2-\beta+3\delta}$ and because~\eqref{e.exponents} gives $\gamma-8\delta=2(q-1)\alpha>0$. The last one holds because $2h_{m+1}\le\tau_m'$, by Lemma~\ref{l.times}. Lemma~\ref{l.energy}(b) bounds the solution at the time~$t_b$ by its norm in~$L^2(\T^2)$ at the time~$t_1$, which is at most~$\|g\|$. This is the second bound.
\end{proof}

\subsection{A smooth datum}\label{ss.datum}

\begin{proposition}[A smooth datum]\label{p.datum}
Let $\Lop_m$, $t'$, $g$ and~$U$ be as in Theorem~\ref{t.level}. There are an anchor $t_*\in[t'+h_m,t'+Ch_m)$ of level~$m$ and $F\in H^{12N}(\T^2)$ with
\begin{equation*}
 \|F\|\le\bigl(1+C\eps_{m-1}^{q\delta}\bigr)\|g\|\,,\qquad \|F\|_{H^{12N}_{\rho_m}}\le C\|g\|\,,\qquad \|U(t_*)-F\|\le C\eps_{m-1}^8\|g\|\,.
\end{equation*}
\end{proposition}

One application of Proposition~\ref{p.block} gives such a function with the error~$C\eps_{m-1}^{q\delta}$ instead of~$C\eps_{m-1}^8$. We repeat it. From one anchor to the next, the smooth part follows the coarse equation, by Theorem~\ref{t.comparison}. The rest is a solution of level~$m$, and the last block before the
next anchor makes it smooth up to the factor~$C\eps_{m-1}^{q\delta}$. After $\lceil8/(q\delta)\rceil$ steps the rest is as small as required. The number of steps does not depend on the level.

\begin{proof}
Let~$\Lop_{m-1}$ be the operator of level $m-1$ given by~\eqref{e.flux} and Theorem~\ref{t.closure}. Let $K=\lceil8/(q\delta)\rceil$, let~$t_1$ be the first anchor of level~$m$ with $t_1\ge t'+h_m$, and let $t_j=t_1+4(j-1)h_m$ be the following ones. Since $t_1<t'+5h_m$, the anchor $t_*=t_K$ satisfies
\begin{equation*}
 t'+h_m\le t_*<t'+(4K+1)h_m\,.
\end{equation*}
Every anchor is the end of a block. We denote by~$\Pi_j$ the operator of Proposition~\ref{p.block} for the block $[t_j-h_m,t_j]$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x in {-1.1,2.9,6.9} \fill[black!10] (\x,-1.35) rectangle (\x+1.1,1.75);
\draw[-{Stealth[length=2mm]}] (-1.6,-1.35) -- (11.7,-1.35) node[below left] {time};
\foreach \x/\i in {0/1,4/2,8/3} {\draw (\x,-1.43) -- (\x,-1.27); \node[below] at (\x,-1.43) {$t_\i$};}
\node[left] at (-1.7,1.2) {smooth part}; \node[left] at (-1.7,-0.55) {rest};
\foreach \x/\i in {0/1,4/2} {\draw[thick] (\x,1.2) -- (\x+4,1.2); \node[above] at (\x+1.7,1.2) {$Y_\i$};}
\draw[thick] (8,1.2) -- (11.4,1.2); \node[above] at (9.7,1.2) {$Y_3$};
\foreach \x/\i in {0/1,4/2,8/3} {\fill (\x,1.2) circle (2pt); \node[above left=0pt] at (\x,1.2) {$F_\i$};}
\draw[semithick] (-1.6,-0.55) -- (-1.1,-0.55); \node[above] at (-1.45,-0.55) {$U$};
\draw plot[domain=0:4,samples=90] (\x,{-0.55+0.22*sin(1500*\x)}); \node[above] at (1.7,-0.32) {$Z_1$};
\draw plot[domain=4:8,samples=90] (\x,{-0.55+0.1*sin(1500*(\x-4))}); \node[above] at (5.7,-0.42) {$Z_2$};
\draw[thin] plot[domain=8:11.4,samples=70] (\x,{-0.55+0.035*sin(1500*(\x-8))}); \node[above] at (9.7,-0.48) {$Z_3$};
\draw[semithick] (-1.1,-0.55) -- (0,-0.55);
\foreach \x/\i in {-1.1/1,2.9/2,6.9/3} \draw[dashed,-{Stealth[length=1.8mm]}] (\x,-0.45) -- (\x+1.04,1.1) node[pos=0.55,left=1pt] {$\Pi_\i$};
\end{tikzpicture}
\caption{The construction of a smooth datum. The anchors~$t_j$ are four blocks apart. During the last block before each anchor (shaded), the operator~$\Pi_j$ makes the rest smooth, up to a small remainder. The smooth function is added to the smooth part. The remainder, together with the error in the comparison of~$Y_j$ with the solution of level~$m$, is the new rest.}
\label{f.datum}
\end{figure}

We construct functions $F_1,\dots,F_K$ in~$H^{12N}(\T^2)$ which approximate~$U$ at the anchors; see Figure~\ref{f.datum}. The first is $F_1=\Pi_1U(t_1-h_m)$. Given~$F_j$, Lemma~\ref{l.solutions} provides the solutions~$Y_j$ and~$Z_j$ on $[t_j,\infty)$ of
\begin{equation*}
 \Lop_{m-1}Y_j=0\,,\quad Y_j(t_j)=F_j\,,\qquad\text{and}\qquad\Lop_mZ_j=0\,,\quad Z_j(t_j)=U(t_j)-F_j\,.
\end{equation*}
The solution~$Y_j$ continues the smooth part, and~$Z_j$ is the rest. At the next anchor, we add to the smooth part what the last block has made of the rest:
\begin{equation*}
 F_{j+1}=Y_j(t_{j+1})+\Pi_{j+1}Z_j(t_{j+1}-h_m)\,.
\end{equation*}
The new error has two parts,
\begin{equation*}
 U(t_{j+1})-F_{j+1}=\bigl(U-Z_j-Y_j\bigr)(t_{j+1})+\bigl(Z_j(t_{j+1})-\Pi_{j+1}Z_j(t_{j+1}-h_m)\bigr)\,.
\end{equation*}
The function $U-Z_j$ is the solution of level~$m$ with the datum~$F_j$ at the time~$t_j$. At the anchor~$t_{j+1}$, the lift of~$Y_j$ is~$Y_j$ itself, by Theorem~\ref{t.lift}(a). Since $4h_m\le1$ by~\eqref{e.scales}, Theorem~\ref{t.comparison} bounds the first part by the last term of~\eqref{e.threenumbers} below. Proposition~\ref{p.block} bounds the second part.

The operators~$\Pi_j$ and the solution operators of both levels do not increase the norm of~$L^2(\T^2)$, by Proposition~\ref{p.block} and Lemma~\ref{l.energy}(a). The norm of~$Y_j$ in~$H^{12N}_{\rho_m}$ does not increase either, by~\eqref{e.returned}. The norms of the smooth part and of the error therefore satisfy
\begin{equation}\label{e.threenumbers}
\begin{aligned}
 \|F_{j+1}\|&\le\|F_j\|+\|U(t_j)-F_j\|\,,\\
 \|F_{j+1}\|_{H^{12N}_{\rho_m}}&\le\|F_j\|_{H^{12N}_{\rho_m}}+C\|U(t_j)-F_j\|\,,\\
 \|U(t_{j+1})-F_{j+1}\|&\le C\eps_{m-1}^{q\delta}\,\|U(t_j)-F_j\|+C\eps_{m-1}^8\,\|F_j\|_{H^{12N}_{\rho_m}}\,.
\end{aligned}
\end{equation}
For $j=1$, Proposition~\ref{p.block} bounds the three numbers by~$\|g\|$, $C\|g\|$ and $C\eps_{m-1}^{q\delta}\|g\|$. By induction, for $1\le j\le K$,
\begin{equation*}
 \|F_j\|_{H^{12N}_{\rho_m}}\le C\|g\|\qquad\text{and}\qquad\|U(t_j)-F_j\|\le C\bigl(\eps_{m-1}^{jq\delta}+\eps_{m-1}^8\bigr)\|g\|\,.
\end{equation*}
The constants grow with~$j$, but $j\le K$, and~$K$ depends on~$\alpha$ and~$q$ only. As $Kq\delta\ge8$, the function $F=F_K$ has the second and the third property.

The constant in the first property has to be close to one, because the theorem is applied at arbitrarily many levels. The first line of~\eqref{e.threenumbers} contains no constant other than one. So the norm of the smooth part grows only by the errors, and even the first error is small:
\begin{equation*}
 \|F_K\|\le\|g\|+\sum_{j=1}^{K-1}\|U(t_j)-F_j\|\le\bigl(1+C\eps_{m-1}^{q\delta}\bigr)\|g\|\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Reading the H\"older norm}\label{ss.passage}

\begin{proposition}[Reading the H\"older norm]\label{p.passage}
Let $m>m_0$, let~$\lift_m$ be the lift of an operator of level~$m$, let $t\in\R$ and $a\ge0$, and let~$U$ and~$Y$ be functions on~$\T^2$ with
\begin{equation*}
 \|Y\|_{H^{12N}_{\rho_m}}\le a\,,\qquad \|U\|_{H^6_{\lambda_m}}+\|\lift_m(t)Y\|_{H^6_{\lambda_m}}\le a\,,\qquad \|U-\lift_m(t)Y\|\le\eps_{m-1}^8a\,.
\end{equation*}
Then
\begin{equation*}
 \|U\|_{\Cs{\eps_m}}\le(1+C\eps_{m-1}^\eta)\|Y\|_{\Cs{\eps_{m-1}}}+C\eps_{m-1}a\,.
\end{equation*}
\end{proposition}

The difference $U-\lift_m(t)Y$ is small in~$L^2$ and has six bounded derivatives. By interpolation it is at most~$C\eps_{m-1}a$ in the H\"older norm, and this is what the power~$8$ is for. The
difference between~$Y$ and its lift~\eqref{e.lift} has two main terms. The first corrector contributes~$C\eps_{m-1}^\mu$ times the norm of~$Y$, by~\eqref{e.balance}. All other terms contain at least two derivatives of~$Y$. We bound them by
interpolation between~$\nabla Y$ and the high derivatives of~$Y$, which adds an error of at most~$C\eps_{m-1}a$. The largest of them comes from the exponential, and it contributes~$C\eps_{m-1}^{\delta/2}$ times the norm of~$Y$.

We use two elementary inequalities for functions~$f$ on~$\T^2$. For $0<\lambda\le1$,
\begin{equation}\label{e.smallfunction}
 \|f\|_{\Cs\lambda}\le C\lambda^{-s}\bigl(\|f\|_{L^\infty}+\lambda\|\nabla f\|_{L^\infty}\bigr)\,,
\end{equation}
because an increment of~$f$ over the distance~$r$ is at most~$2\|f\|_{L^\infty}$ and at most~$r\|\nabla f\|_{L^\infty}$. By Sobolev's inequality at the length~$\rho$, for $0<\rho\le1$ and $j\in\{0,1\}$,
\begin{equation}\label{e.sobolev}
 \rho^{\,j+1}\,\|\nabla^jf\|_{L^\infty}\le C\,\|f\|_{H^{j+2}_\rho}\,.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{p.passage}]
All operators are taken at the time~$t$. Let
\begin{equation*}
 Y_\Gamma=\sum_{i=0}^N\frac1{i!}\,\Delta_\Gamma^iY\,,\qquad\text{so that}\qquad\lift_mY=\corr_mY_\Gamma\,.
\end{equation*}
We split~$U$ into its main part~$Y$ and three differences:
\begin{equation}\label{e.splitting}
 U=Y+\bigl(\corr_mY_\Gamma-Y_\Gamma\bigr)+\bigl(Y_\Gamma-Y\bigr)+\bigl(U-\lift_mY\bigr)\,.
\end{equation}
The norm~\eqref{e.norms} increases with the wavelength at which it is read, and the norm of the main part is at most~$\|Y\|_{\Cs{\eps_{m-1}}}$. This norm also contains the gradient of~$Y$:
\begin{equation}\label{e.gradient}
 \eps_{m-1}^{1-s}\,\|\nabla Y\|_{L^\infty}\le\|Y\|_{\Cs{\eps_{m-1}}}\,.
\end{equation}

\emph{Step 1.} We bound the derivatives of~$Y$ by its gradient, at the length $\ell=\eps_{m-1}^{\delta/4}\rho_m$, which is slightly shorter than~$\rho_m$. For $1\le j\le3N+1$,
\begin{equation}\label{e.derivatives}
 \ell^{\,j-1}\,\|\nabla^jY\|_{L^\infty}\le C\bigl(\|\nabla Y\|_{L^\infty}+\eps_{m-1}^3\,a\bigr)\,.
\end{equation}
We split~$Y$ into low and high frequencies. Let $Y_\ell=\mathsf H(2-\ell|D|)Y$, with~$\mathsf H$ as in~\eqref{e.Sm}. The function $\ell^{\,j-1}\nabla^jY_\ell$ is the convolution of~$\nabla Y$ with a kernel. The Fourier coefficients of the kernel are the values of a fixed smooth function with compact support at the points~$\ell\xi'$ with $\xi'\in\Z^2$, and its norm in~$L^1(\T^2)$ is therefore at most~$C$. Hence
\begin{equation*}
 \ell^{\,j-1}\,\|\nabla^jY_\ell\|_{L^\infty}\le C\,\|\nabla Y\|_{L^\infty}\,.
\end{equation*}
The difference $Y-Y_\ell$ contains only the frequencies with $\ell|D|\ge1$. We apply the Cauchy--Schwarz inequality to its Fourier series and use that~$Y$ has~$12N$ derivatives:
\begin{equation*}
 \ell^{\,j-1}\,\|\nabla^j(Y-Y_\ell)\|_{L^\infty}\le C\ell^{\,12N-2}\,\|\nabla^{12N}Y\|\le C\eps_{m-1}^{(12N-2)\delta/4}\,\rho_m^{-2}\,a\le C\eps_{m-1}^{500}\,\eps_{m-1}^{-3}\,a\,.
\end{equation*}
The last inequality holds because $N\delta\ge200$, and by the lower bound for~$\rho_m$ in~\eqref{e.lengthbounds}, where the exponent is less than~$\nf32$.

\emph{Step 2.} We bound the correctors. This is the only step that restricts the exponent~$s$. By~\eqref{e.smallfunction} and Theorem~\ref{t.lift}(b) with $i=0,1$,
\begin{equation}\label{e.correctorholder}
 \|\corr_mY_\Gamma-Y_\Gamma\|_{\Cs{\eps_m}}\le C\eps_m^{-s}\sum_{d=1}^{N+1}\ebar_m^{\,d}\,\|\nabla^dY_\Gamma\|_{L^\infty}\,.
\end{equation}
The theorem is stated for smooth functions, and it holds for~$Y_\Gamma$ by approximation, because it involves at most $N+1$ derivatives.

The main term is the one with a single derivative of~$Y$. It is the first corrector, a function of size at most $C\ebar_m\|\nabla Y\|_{L^\infty}$ which oscillates with the wavelength~$\eps_m$. The short wavelength makes the H\"older norm larger by the factor~$\eps_m^{-s}$. The norm of~$Y$, on the other hand, is read at the
longer wavelength~$\eps_{m-1}$, where it bounds the gradient by~\eqref{e.gradient}. The quotient of the two is the balance~\eqref{e.balance}:
\begin{equation*}
 \eps_m^{-s}\,\ebar_m\,\|\nabla Y\|_{L^\infty}\le\Bigl(\frac{\eps_m}{\eps_{m-1}}\Bigr)^{1-s}\Bigl(\frac{\kappa_{m-1}}{\kappa_m}\Bigr)^{\nf12}\|Y\|_{\Cs{\eps_{m-1}}}\le C\eps_{m-1}^\mu\,\|Y\|_{\Cs{\eps_{m-1}}}\,.
\end{equation*}
The second inequality is a part of~\eqref{e.lengthbounds} and holds at every level. The exponent~$\mu$ is positive by the last bound in~\eqref{e.q}. This is where~$s$ has to be less than the Obukhov--Corrsin exponent.

The other terms have more derivatives of~$Y$. Each additional derivative comes with a factor of at most~$C\ell$, because Proposition~\ref{p.scales} gives
\begin{equation}\label{e.factors}
 \ebar_m\le C\eps_{m-1}^{3\delta}\rho_m\le C\ell\,,\qquad|\Gamma_m|\le C\eps_{m-1}^\delta\rho_m^2=C\eps_{m-1}^{\delta/2}\,\ell^2\,.
\end{equation}
By~\eqref{e.derivatives}, all the terms therefore satisfy the bound of the main term. For $1\le d\le N+1$ and $0\le i\le N$,
\begin{equation*}
\begin{aligned}
 \eps_m^{-s}\,\ebar_m^{\,d}\,|\Gamma_m|^i\,\|\nabla^{d+2i}Y\|_{L^\infty}
 &\le C\eps_m^{-s}\,\ebar_m\;\ell^{\,d+2i-1}\,\|\nabla^{d+2i}Y\|_{L^\infty}\\
 &\le C\eps_{m-1}^{1-s+\mu}\bigl(\|\nabla Y\|_{L^\infty}+\eps_{m-1}^3\,a\bigr)\,.
\end{aligned}
\end{equation*}
The right side of~\eqref{e.correctorholder} is at most a multiple of the sum of these terms. With~\eqref{e.gradient},
\begin{equation*}
 \|\corr_mY_\Gamma-Y_\Gamma\|_{\Cs{\eps_m}}\le C\eps_{m-1}^\mu\,\|Y\|_{\Cs{\eps_{m-1}}}+C\eps_{m-1}\,a\,.
\end{equation*}

\emph{Step 3.} We bound the exponential. The matrix~$\Gamma_m$ is constant in space, so that $Y_\Gamma-Y$ contains no oscillation of wavelength~$\eps_m$. We may therefore read its norm at the longer wavelength~$\eps_{m-1}$. Each term contains at least one factor~$\Gamma_m$, which gains~$\eps_{m-1}^{\delta/2}$ by~\eqref{e.factors}. Since $\ell\le\eps_{m-1}$, we obtain for $1\le i\le N$ and $j\in\{0,1\}$
\begin{equation*}
\begin{aligned}
 \eps_{m-1}^j\,\|\nabla^j\Delta_\Gamma^iY\|_{L^\infty}
 &\le C\eps_{m-1}^{\delta/2}\;\eps_{m-1}^j\,\ell^{\,1-j}\;\ell^{\,2i+j-1}\,\|\nabla^{2i+j}Y\|_{L^\infty}\\
 &\le C\eps_{m-1}^{1+\delta/2}\bigl(\|\nabla Y\|_{L^\infty}+\eps_{m-1}^3\,a\bigr)\,.
\end{aligned}
\end{equation*}
By~\eqref{e.smallfunction} with $\lambda=\eps_{m-1}$ and~\eqref{e.gradient},
\begin{equation*}
 \|Y_\Gamma-Y\|_{\Cs{\eps_m}}\le\|Y_\Gamma-Y\|_{\Cs{\eps_{m-1}}}\le C\eps_{m-1}^{\delta/2}\,\|Y\|_{\Cs{\eps_{m-1}}}+C\eps_{m-1}\,a\,.
\end{equation*}

\emph{Step 4.} We bound the last difference in~\eqref{e.splitting}. By Parseval's identity, $\|\nabla^jf\|^2\le\|f\|\,\|\nabla^{2j}f\|$. The assumptions therefore give
\begin{equation*}
 \|U-\lift_mY\|_{H^3_{\lambda_m}}\le C\|U-\lift_mY\|^{\nf12}\,\|U-\lift_mY\|_{H^6_{\lambda_m}}^{\nf12}\le C\eps_{m-1}^4\,a\,.
\end{equation*}
We use~\eqref{e.smallfunction} with $\lambda=\eps_m$ and~\eqref{e.sobolev} with $\rho=\lambda_m\le\eps_m$. By the lower bound for~$\lambda_m$ in~\eqref{e.lengthbounds},
\begin{equation*}
 \|U-\lift_mY\|_{\Cs{\eps_m}}\le C\eps_m^{1-s}\,\lambda_m^{-2}\,\|U-\lift_mY\|_{H^3_{\lambda_m}}\le C\eps_m^{-(1+s+\gamma)}\,\eps_{m-1}^4\,a\le C\eps_{m-1}\,a\,.
\end{equation*}
The last inequality holds because $\eps_m\ge c\,\eps_{m-1}^q$ and $q(1+s+\gamma)\le3$. We add the bounds for the four terms of~\eqref{e.splitting}. Since~$\eta$ is the smaller of~$\nf\delta2$ and~$\mu$, this proves the proposition.
\end{proof}

\subsection{Proof of Theorem~\ref{t.level}}\label{ss.prooflevel}

Let~$\Lop_{m-1}$ be the operator of level $m-1$ given by~\eqref{e.flux} and Theorem~\ref{t.closure}. It depends on~$\Lop_m$ only. Let $U$, $g$ and~$t'$ be as in the theorem.

We first construct~$Y$. Let~$t_*$ and~$F$ be the anchor and the function of Proposition~\ref{p.datum}. By Lemma~\ref{l.solutions}, there is a solution~$Y$ of $\Lop_{m-1}Y=0$ on $[t_*,\infty)$ with $Y(t_*)=F$. The bound~\eqref{e.level.L2} is the first bound of
Proposition~\ref{p.datum}.

Next, we compare~$U$ with the lift of~$Y$. Let $t_*\le t\le t'+1$, and let~$\widetilde U$ be the solution of $\Lop_m\widetilde U=0$ with $\widetilde U(t_*)=F$. Since $t\le t_*+1$, Theorem~\ref{t.comparison} applies to~$\widetilde U$ and~$Y$. By Lemma~\ref{l.energy}(a) with $n=0$, the norm of $U-\widetilde U$ does not increase. Hence
\begin{equation}\label{e.step2}
 \|U(t)-\lift_mY(t)\|\le\|U(t_*)-F\|+\|\widetilde U(t)-\lift_mY(t)\|\le C\eps_{m-1}^8\|g\|\,.
\end{equation}

It remains to bound the derivatives. By Theorem~\ref{t.comparison} and the second bound of Proposition~\ref{p.datum},
\begin{equation}\label{e.step3}
 \|Y(t)\|_{H^{12N}_{\rho_m}}+\|\lift_mY(t)\|_{H^6_{\lambda_m}}\le C\|g\|\,.
\end{equation}
For~$U$ we use Lemma~\ref{l.energy}(b) from the time~$t'$ on, with $n=6$ and $\rho=\lambda_m$. This is possible because the time $t-t'\ge h_m$ has passed and, for~$m_0$ large enough,
\begin{equation*}
 \frac{\lambda_m^2}{\kappa_m}\le\eps_m^{2-\beta}\le h_m\,.
\end{equation*}
The last inequality holds because $\eps_m^{2-\beta}\asymp\eps_{m-1}^{q(2-\beta)}$ and $q(2-\beta)>2-\beta+2\delta$. We obtain $\|U(t)\|_{H^6_{\lambda_m}}\le C\|g\|$.

By~\eqref{e.step2}, \eqref{e.step3} and the last bound, the functions~$U(t)$ and~$Y(t)$ satisfy the assumptions of Proposition~\ref{p.passage}, with $a=C\|g\|$. Its conclusion is~\eqref{e.level.Cs}. \qed
\section{Molecular smoothing and stability}\label{s.alllevels}

Theorem~\ref{t.A} was deduced in Section~\ref{s.levels} from Theorem~\ref{t.level} and two lemmas. This section proves the two lemmas and thereby completes the proof of Theorem~\ref{t.A}. The first is
Lemma~\ref{l.stop}, on molecular smoothing, which follows from Proposition~\ref{p.scales} and the energy estimate of Section~\ref{s.energy}. The second is Lemma~\ref{l.stable}. It compares the solutions for two velocity fields with nearby stream
functions, does not involve levels, and is used again in Section~\ref{s.results}.

\subsection{Molecular smoothing}\label{ss.stop}

Lemma~\ref{l.stop} is Lemma~\ref{l.energy}(b) with three derivatives at the length~$\nf12\lambda_m$, followed by Sobolev's inequality. The waiting time is long enough, because~$\lambda_m$ is at most the length at which~$\kappa_m$ smooths within the
time scale of level~$m$. The power of~$\eps_m$ comes from the gradient in the norm~\eqref{e.norms} and from the lower bound for~$\lambda_m$ in~\eqref{e.lengthbounds}.

\begin{proof}[Proof of Lemma~\ref{l.stop}]
Let $\rho=\nf12\lambda_m$. Since $c_0<1$, the definition~\eqref{e.lengths} of~$\lambda_m$ gives
\begin{equation*}
 \frac{\rho^2}{\kappa_m}=\frac{\lambda_m^2}{4\kappa_m}\le\frac14\eps_m^{2-\beta}\le t-t'\,.
\end{equation*}
Lemma~\ref{l.energy}(b) therefore applies at the length~$\rho$. We use it with $n=3$, after Sobolev's inequality on disks of radius~$\rho$:
\begin{align*}
 \|U(t)\|_{L^\infty}&\le C\rho^{-1}\,\|U(t)\|_{H^3_\rho}\le C\rho^{-1}\,\|U(t')\|\,,\\
 \|\nabla U(t)\|_{L^\infty}&\le C\rho^{-2}\,\|U(t)\|_{H^3_\rho}\le C\rho^{-2}\,\|U(t')\|\,.
\end{align*}
In the H\"older seminorm, we use the supremum of~$|U(t)|$ for two points at a distance of at least~$\eps_m$, and the gradient for two points which are closer. By the definition~\eqref{e.norms},
\begin{equation*}
 \|U(t)\|_{\Cs{\eps_m}}\le3\eps_m^{-s}\,\|U(t)\|_{L^\infty}+2\eps_m^{1-s}\,\|\nabla U(t)\|_{L^\infty}\,.
\end{equation*}
Since $\rho\le\eps_m$, the bound for the first term is not larger than the bound for the second. With the lower bound for~$\lambda_m$ in~\eqref{e.lengthbounds}, we obtain
\begin{equation*}
 \|U(t)\|_{\Cs{\eps_m}}\le C\eps_m^{1-s}\rho^{-2}\,\|U(t')\|\le C\eps_m^{1-s}\,\eps_m^{-2-\gamma}\,\|U(t')\|\,,
\end{equation*}
which is the claim.
\end{proof}

The proof is the same below and above~$M$. The diffusivities in the sets~$\Kset_M$ with $M\le m_0$ are therefore not an exception in the proof of Theorem~\ref{t.A}: for them, Proposition~\ref{p.all} uses Theorem~\ref{t.level} at levels $m>M$ only.

\subsection{Stability}\label{ss.stable}

\begin{lemma}[Stability]\label{l.stable}
Let $\phi,\widetilde\phi$ be continuous on $[t',\infty)\times\R^2$ and $\Z^2$-periodic in space, with bounded $\nabla\phi,\nabla\widetilde\phi$. Let $\theta,\widetilde\theta$ be the weak solutions on $[t',\infty)$, with the same datum $g\in L^2(\T^2)$ at time~$t'$ and the same $\kappa>0$, for the velocity
fields~$\nabla^\perp\phi$ and~$\nabla^\perp\widetilde\phi$. For $t\ge t'$,
\begin{equation*}
 \|\theta(t)-\widetilde\theta(t)\|\le\kappa^{-1}\|\phi-\widetilde\phi\|_{L^\infty}\,\|g\|\,.
\end{equation*}
\end{lemma}

The gradients of the stream functions do not enter the bound. The difference of the two velocity fields is the derivative of the small function $\phi-\widetilde\phi$, and in the energy estimate this derivative can be moved to the solutions. In the
proof of Theorem~\ref{t.A}, the factor~$\kappa^{-1}$ is a constant, because~$\kappa$ is fixed when~$M'$ tends to infinity.

\begin{proof}
The difference $w=\theta-\widetilde\theta$ vanishes at the time~$t'$. Subtracting the two equations, we find
\begin{equation*}
 \partial_tw+\nabla^\perp\phi\cdot\nabla w-\kappa\Delta w=-\nabla^\perp(\phi-\widetilde\phi)\cdot\nabla\widetilde\theta\,.
\end{equation*}
A vector field of the form~$\nabla^\perp f$ is divergence free, and $\nabla^\perp f\cdot\nabla h=-\nabla f\cdot\nabla^\perp h$. The right side is therefore a divergence:
\begin{equation}\label{e.stable.force}
 -\nabla^\perp(\phi-\widetilde\phi)\cdot\nabla\widetilde\theta=\nabla\cdot\bigl((\phi-\widetilde\phi)\nabla^\perp\widetilde\theta\bigr)\,.
\end{equation}
For a smooth function in place of~$\widetilde\theta$ this is the product rule. By approximation, it holds in the sense of distributions at almost every time, because $\phi-\widetilde\phi$ is bounded and Lipschitz continuous in space
and~$\widetilde\theta(t,\cdot)$ is in~$H^1(\T^2)$.

We test the equation for~$w$ with~$w$. The transport term vanishes, since~$\nabla^\perp\phi$ is bounded and divergence free. By~\eqref{e.stable.force} and Young's inequality,
\begin{align*}
 \frac12\frac{\mathrm d}{\mathrm dt}\|w\|^2+\kappa\|\nabla w\|^2&=-\int_{\T^2}(\phi-\widetilde\phi)\,\nabla^\perp\widetilde\theta\cdot\nabla w\\
 &\le\kappa\|\nabla w\|^2+\frac1{4\kappa}\,\|\phi-\widetilde\phi\|_{L^\infty}^2\,\|\nabla\widetilde\theta\|^2\,.
\end{align*}
We integrate in time. The energy identity~\eqref{e.energy} holds for~$\widetilde\theta$ as well, and it bounds the integral of~$\|\nabla\widetilde\theta\|^2$:
\begin{equation*}
 \|w(t)\|^2\le\frac1{2\kappa}\,\|\phi-\widetilde\phi\|_{L^\infty}^2\int_{t'}^t\|\nabla\widetilde\theta(t'')\|^2\dd t''\le\frac1{4\kappa^2}\,\|\phi-\widetilde\phi\|_{L^\infty}^2\,\|g\|^2\,.
\end{equation*}
This implies the claim, even with an additional factor~$\nf12$.
\end{proof}
\section{Theorems~\ref*{t.B} and~\ref*{t.C}, Corollary~\ref*{c.D}, Proposition~\ref*{p.sharp}}\label{s.results}

Theorems~\ref{t.B} and~\ref{t.C} and Corollary~\ref{c.D} are consequences of Theorem~\ref{t.A}. The proof of Proposition~\ref{p.sharp}, in the last subsection, uses in addition Proposition~\ref{p.scales}, the energy estimate of Section~\ref{s.energy}, and the lift and the comparison of two levels of Sections~\ref{s.lift}--\ref{s.comparison}. For the other results we use only the statement of the theorem, the energy identity~\eqref{e.energy}, the definition~\eqref{e.bands} of~$\Kset$, the scales and the velocity field of Subsections~\ref{ss.scales} and~\ref{ss.recursion}, and
Lemma~\ref{l.stable}. The auxiliary lemmas below do not involve levels.

\subsection{Theorem~\ref*{t.B}}\label{ss.B}

\begin{lemma}[Positive operators]\label{l.mr.operator}
Let $L\ge1$ be an integer, and let~$\mathcal S$ be a linear map from~$L^2(\T^2)$ to the continuous functions on~$\T^2$ which preserves positivity, constants and integrals and satisfies
\begin{equation*}
 \|\mathcal Sf\|_{C^{0,s}(\T^2)}\le L^s\|f\|\qquad\text{for every }f\in L^2(\T^2)\,.
\end{equation*}
Then
\begin{equation*}
 \|\mathcal Sf\|^2\le\Bigl(1-\frac1{2L^4}\Bigr)\|f\|^2\qquad\text{for every }f\in L^2(\T^2)\text{ with }\int_{\T^2}f=0\,.
\end{equation*}
\end{lemma}

The value~$\mathcal Sf(x)$ is the average of~$f$ against a probability density~$\mathcal S_x$ which depends continuously on~$x$. The densities of two points at distance at most~$1/L$ have half of their mass in common, and averages against them
cannot be far apart unless variance is lost.

\begin{proof}
Since~$\mathcal S$ is bounded on~$L^2(\T^2)$, we may assume, by approximation, that~$f$ is bounded. Let $g=\mathcal Sf$. We bound the increments of~$g$ over the distance~$1/L$ by the loss $\|f\|^2-\|g\|^2$, and then~$g$ itself, because its mean is zero.

For every~$x$, the linear functional $f\mapsto\mathcal Sf(x)$ has norm at most~$L^s$ on~$L^2(\T^2)$. It is therefore the integral against a function $\mathcal S_x\in L^2(\T^2)$, and
\begin{equation*}
 \|\mathcal S_x\|\le L^s\,,\qquad\|\mathcal S_x-\mathcal S_y\|\le L^s|x-y|^s\,.
\end{equation*}
Since~$\mathcal S$ preserves positivity and constants, $\mathcal S_x$ is nonnegative and has integral one. If $L=1$, then $\|\mathcal S_x\|\le1$ forces $\mathcal S_x=1$, and $\mathcal Sf=0$. We now assume that $L\ge2$.

The variance of~$f$ with respect to the density~$\mathcal S_x$ is
\begin{equation*}
 V(x)=\int_{\T^2}\mathcal S_x\,(f-g(x))^2=\mathcal S(f^2)(x)-g(x)^2\,.
\end{equation*}
Since~$\mathcal S$ preserves integrals, the total variance is the loss:
\begin{equation}\label{e.varianceloss}
 \int_{\T^2}V=\|f\|^2-\|g\|^2\,.
\end{equation}
Let $|x-y|\le1/L$. The densities~$\mathcal S_x$ and~$\mathcal S_y$ then differ by at most one in~$L^2(\T^2)$, hence also in~$L^1(\T^2)$, and
\begin{equation*}
 \int_{\T^2}\min\{\mathcal S_x,\mathcal S_y\}=1-\frac12\int_{\T^2}|\mathcal S_x-\mathcal S_y|\ge\frac12\,.
\end{equation*}
At every point of the torus, we have
\begin{equation*}
 (g(x)-g(y))^2\le2(f-g(x))^2+2(f-g(y))^2\,.
\end{equation*}
We integrate this inequality against $\min\{\mathcal S_x,\mathcal S_y\}$ and obtain
\begin{equation}\label{e.closepoints}
 (g(x)-g(y))^2\le4\bigl(V(x)+V(y)\bigr)\qquad\text{if }|x-y|\le\frac1L\,.
\end{equation}

For $z\in[-\nf12,\nf12)^2$, the increment $g(\cdot+z)-g$ is a sum of~$L$ increments by the vector~$z/L$, whose length is at most~$1/L$. By the Cauchy--Schwarz inequality, translation invariance and~\eqref{e.closepoints},
\begin{equation*}
 \|g(\cdot+z)-g\|^2\le L^2\,\|g(\cdot+z/L)-g\|^2\le8L^2\int_{\T^2}V\,.
\end{equation*}
The average of the left side over~$z$ is~$2\|g\|^2$, since~$g$ has mean zero. By~\eqref{e.varianceloss}, therefore,
\begin{equation*}
 \|g\|^2\le4L^2\bigl(\|f\|^2-\|g\|^2\bigr)\,,\qquad\text{that is,}\qquad\|g\|^2\le\Bigl(1-\frac1{4L^2+1}\Bigr)\|f\|^2\,.
\end{equation*}
This implies the lemma, because $4L^2+1\le2L^4$ for $L\ge2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.B}]
We first choose an exponent~$s$, depending on~$\alpha$ and~$q$ only:
\begin{equation*}
 s=\frac12\cdot\frac{1-q\alpha}{1+q}\,.
\end{equation*}
It is positive because $q\alpha<\nf12(1-\alpha)$, and it is less than $\nf12(1-\alpha)$. The last bound in~\eqref{e.q} is equivalent to $s<(1-q\alpha)/(1+q)$. So Theorem~\ref{t.A} applies with this~$s$, and with the given~$\Lambda_0$, which does not depend on~$s$.

Let~$L$ be the least positive integer such that~$L^s$ is at least the constant of Theorem~\ref{t.A} for $t_0=1$, and let $c=1/(4L^4)$. For $\kappa\in\Kset$ and $t'\in\R$, let~$\mathcal S$ be the map which takes a datum in~$L^2(\T^2)$ at the time~$t'$ to the solution
of~\eqref{e.pde} at the time $t'+1$. We check the assumptions of Lemma~\ref{l.mr.operator}. The bound is Theorem~\ref{t.A}. The map is linear and preserves constants, because solutions are unique, and it preserves integrals, because~$\b$ is divergence free. It
preserves positivity by the maximum principle, which one obtains by testing the equation with the negative part of the solution. Hence
\begin{equation}\label{e.contraction}
 \|\mathcal Sf\|^2\le(1-2c)\,\|f\|^2\qquad\text{for every }f\in L^2(\T^2)\text{ of mean zero}\,.
\end{equation}
The constant~$c$ depends neither on~$\kappa$ nor on~$t'$, since that of Theorem~\ref{t.A} does not.

Let $f=\thetain-(\thetain)_{\T^2}$. Since constants are solutions, $\theta-(\thetain)_{\T^2}$ is the solution with the datum~$f$. By the energy identity~\eqref{e.energy} for this solution and by~\eqref{e.contraction} with $t'=\tin$,
\begin{equation*}
 2\kappa\int_{\tin}^{\tin+1}\|\nabla\theta(t,\cdot)\|^2\dd t=\|f\|^2-\|\mathcal Sf\|^2\ge2c\,\|f\|^2\,.
\end{equation*}
This is~\eqref{e.dissipation}.

For~\eqref{e.decay}, let $t\ge\tin$ and let~$n$ be the integer part of $t-\tin$. The norm of $\theta(t,\cdot)-(\thetain)_{\T^2}$ does not increase in time. We apply~\eqref{e.contraction} on the first~$n$ intervals of length one after~$\tin$ and obtain
\begin{equation*}
 \bigl\|\theta(t,\cdot)-(\thetain)_{\T^2}\bigr\|\le(1-2c)^{\nf n2}\,\|f\|\le e^{-cn}\,\|f\|\le2e^{-c(t-\tin)}\,\|f\|\,.
\end{equation*}
In the last step we used that $n\ge t-\tin-1$ and $e^c\le2$.
\end{proof}

\subsection{The heat equation with a small drift}\label{ss.cylinders}

Theorem~\ref{t.C} needs a H\"older estimate at the lengths where molecular diffusion dominates. We begin with the energy inequality on a disk~$D$, for a general velocity field.

Let $\kappa>0$, let~$\widetilde\b$ be a bounded measurable vector field on $(t_1,t_2)\times D$ which is divergence free in space, and let~$u$ be a local weak solution of
\begin{equation*}
 \partial_tu+\widetilde\b\cdot\nabla u-\kappa\Delta u=0\qquad\text{in }(t_1,t_2)\times D\,.
\end{equation*}
Let~$\psi$ be a nonnegative Lipschitz function with compact support in~$D$. Since~$\widetilde\b$ is bounded, the time derivative of~$\psi u$ is locally square integrable in time with values in~$H^{-1}(D)$. Hence~$\psi u$ is continuous in time with values in~$L^2(D)$, and we may test the
equation with~$\psi^2u$~\cite[Section~5.9.2, Theorem~3]{Evans10}. As~$\widetilde\b$ is divergence free, the transport term is the integral of~$-u^2\psi\,\widetilde\b\cdot\nabla\psi$, and Young's inequality gives
\begin{equation}\label{e.localenergy}
 \frac{\mathrm d}{\mathrm dt}\int_D\psi^2u^2+\kappa\int_D\psi^2|\nabla u|^2\le\int_D\bigl(4\kappa|\nabla\psi|^2+2|\widetilde\b|\,\psi|\nabla\psi|\bigr)u^2\,.
\end{equation}
If~$u$ and~$\nabla u$ are square integrable up to the time~$t_2$ on the support of~$\psi$, then~$\psi u$ is continuous up to this time, and~\eqref{e.localenergy} may be integrated up to it.

\begin{lemma}[Heat equation with a small drift]\label{l.mr.drift}
There are $c>0$ and~$C$, depending on~$s$ only, with the following property. Let~$\widetilde\b$ be a measurable vector field on $(-1,0)\times D_1(0)$ which is divergence free in space, with $|\widetilde\b|\le c$. Let~$u$ be a weak solution of
\begin{equation*}
 \partial_\sigma u+\widetilde\b\cdot\nabla u-\Delta u=0\qquad\text{in }(-1,0)\times D_1(0)
\end{equation*}
such that~$u$ and~$\nabla u$ are square integrable. Then~$u(\sigma,\cdot)$ converges in~$L^2(D_{1/2}(0))$ as $\sigma\uparrow0$, and the limit satisfies
\begin{equation*}
 \|u(0,\cdot)\|_{C^{0,s}(D_{1/4}(0))}\le C\Bigl(\int_{-1}^0\int_{D_1(0)}u^2\Bigr)^{\nf12}\,.
\end{equation*}
\end{lemma}

\begin{proof}
The convergence was noted after~\eqref{e.localenergy}, which also shows that~$u$ is bounded in time with values in~$L^2(D_{3/4}(0))$. The bound is a special case of~\cite[Corollary~1.23]{Lian24}, after a change of scale: a bounded drift which is small in the supremum norm satisfies the first
hypothesis there. The proof compares~$u$ with solutions of the heat equation on small cylinders. By the energy inequality, the difference is small if the drift is small. The mean square oscillation of~$u$ therefore decays almost as fast as for the heat equation, at every point and at every scale.
\end{proof}

\subsection{Theorem~\ref*{t.C}}\label{ss.C}

The velocity field carries the values on the lateral boundary inside, at a speed that does not depend on~$\kappa$. We therefore start only a short time before~$t$, so that transport covers at most a small fraction of the distance between the
boundary and~$D_r(x_0)$. The rest of the way is left to diffusion, and the part of the solution that arrives has a Gaussian factor which is smaller than every power of~$\kappa$. We can therefore replace~$\theta$ by a solution on the
torus, for which Theorem~\ref{t.A} holds. The difference is so small in~$L^2$ that we can afford to lose a power of~$\kappa$ when we estimate it in~$C^{0,s}$.

\begin{proof}[Proof of Theorem~\ref{t.C}]
In this proof the constants depend also on~$r$, $R$ and~$t_0$, but not on~$T$, $\tin$, $x_0$, $\kappa$ or~$\theta$. All disks have the center~$x_0$, which we omit from the notation. We use three radii between~$r$ and~$R$,
\begin{equation*}
 R_j=r+\frac j4(R-r)\,,\qquad j=1,2,3\,.
\end{equation*}
By~\eqref{e.bands} and $\Lambda\ge128$, every $\kappa\in\Kset$ is at most one.

\emph{Step 1.} We bound~$\theta$ inside the cylinder~$Q$, up to the final time. There is a time in $(\tin,\tin+\nf12t_0)$ at which the integral of~$\theta^2$ over~$D_R$ is at most $(2/t_0)\|\theta\|_{L^2(Q)}^2$. We integrate~\eqref{e.localenergy} from this time on,
with a cutoff function which is one on~$D_{R_3}$. For $\tin+\nf12t_0\le t'<\tin+T$, this gives
\begin{equation}\label{e.interior}
 \int_{D_{R_3}}\theta(t',\cdot)^2+\kappa\int_{\tin+t_0/2}^{t'}\int_{D_{R_3}}|\nabla\theta|^2\le C\,\|\theta\|_{L^2(Q)}^2\,.
\end{equation}
In particular, $\nabla\theta$ is square integrable on~$D_{R_3}$ up to the final time. So~$\theta(t',\cdot)$ converges in~$L^2(D_r)$ as~$t'$ increases to $\tin+T$, and at the earlier times~$\theta$ is continuous with values in~$L^2(D_r)$. The functions whose norm in~$C^{0,s}(D_r)$ is at most a
given number form a closed subset of~$L^2(D_r)$. It therefore suffices to prove the theorem for the times $t<\tin+T$.

\emph{Step 2.} We compare~$\theta$ with a solution on the torus. Let $\tin+t_0\le t<\tin+T$ and
\begin{equation*}
 \tau=\min\Bigl\{\frac{t_0}2,\ \frac{R-r}{32\,(1+\|\b\|_{L^\infty})}\Bigr\}\,.
\end{equation*}
Let~$\psi$ be a Lipschitz cutoff function with values in~$[0,1]$ which is one on~$D_{R_2}$ and zero outside~$D_{R_3}$, with $|\nabla\psi|\le4/(R-r)$. Since $R\le\nf18$, the translates of~$D_R$ by~$\Z^2$ are disjoint, and $\psi\,\theta(t-\tau,\cdot)$ has a periodic extension which vanishes outside these
translates. Let~$\theta^{\mathsf{per}}$ be the weak solution of~\eqref{e.pde} with this datum at the time $t-\tau$. The norm of the datum is at most~$C\|\theta\|_{L^2(Q)}$, by~\eqref{e.interior}. Theorem~\ref{t.A}, with the waiting time~$\tau$ in place of~$t_0$, gives
\begin{equation}\label{e.periodic}
 \|\theta^{\mathsf{per}}(t,\cdot)\|_{C^{0,s}(\T^2)}\le C\,\|\theta\|_{L^2(Q)}\,.
\end{equation}
It remains to bound the difference $u=\theta-\theta^{\mathsf{per}}$ at the time~$t$. It solves the same equation in~$D_R$, and it vanishes on~$D_{R_2}$ at the time $t-\tau$.

\emph{Step 3.} We show that~$u$ remains small in~$L^2(D_{R_1})$, by an energy estimate with an exponential weight~\cite{Davies87}. For a length $\ell>0$ let
\begin{equation*}
 \psi_\ell(x)=\psi(x)\exp\Bigl(-\frac1\ell\operatorname{dist}(x,D_{R_1})\Bigr)\,,\qquad W(t')=\int_{D_R}\psi_\ell^2\,u(t',\cdot)^2\,.
\end{equation*}
Outside~$D_{R_2}$, the distance to~$D_{R_1}$ is at least $\nf14(R-r)$, and~$\psi_\ell$ is at most~$e^{-(R-r)/(4\ell)}$. This is where~$\nabla\psi$ and the initial values of~$u$ are supported. Therefore
\begin{equation*}
 |\nabla\psi_\ell|\le\frac1\ell\,\psi_\ell+\frac4{R-r}\,e^{-(R-r)/(4\ell)}\,,
\end{equation*}
where the second term is present only outside~$D_{R_2}$. There, $\psi_\ell$ is bounded by the same exponential. We insert this into~\eqref{e.localenergy}, with $\widetilde\b=\b$. Since $\kappa\le1$, we obtain, with a constant~$C$ that depends neither on~$\kappa$ nor on~$\ell$,
\begin{equation*}
\begin{aligned}
 W'(t')&\le\Bigl(\frac{8\kappa}{\ell^2}+\frac{2\|\b\|_{L^\infty}}\ell\Bigr)W(t')+Ce^{-(R-r)/(2\ell)}\int_{D_{R_3}}u(t',\cdot)^2\,,\\
 W(t-\tau)&\le e^{-(R-r)/(2\ell)}\int_{D_{R_3}}\theta(t-\tau,\cdot)^2\,.
\end{aligned}
\end{equation*}
By~\eqref{e.interior} and the energy identity for~$\theta^{\mathsf{per}}$, the two integrals on the right are at most $C\|\theta\|_{L^2(Q)}^2$. Since $\psi_\ell=1$ on~$D_{R_1}$, Gronwall's inequality gives, for $t-\tau\le t'\le t$,
\begin{equation*}
 \int_{D_{R_1}}u(t',\cdot)^2\le W(t')\le C\exp\Bigl(\frac{8\kappa\tau}{\ell^2}+\frac{2\|\b\|_{L^\infty}\tau}\ell-\frac{R-r}{2\ell}\Bigr)\|\theta\|_{L^2(Q)}^2\,.
\end{equation*}
The first two terms in the exponent are the losses due to diffusion and to transport, and the last is the gain from the weight. By the definition of~$\tau$, transport loses at most an eighth of the gain. We choose~$\ell$ so that diffusion loses a quarter:
\begin{equation*}
 \ell=\frac{64\,\kappa\tau}{R-r}\,.
\end{equation*}
Then all three terms are proportional to~$1/\kappa$, and at least half of the gain remains for every~$\kappa$. For $t-\tau\le t'\le t$,
\begin{equation}\label{e.weighted}
 \int_{D_{R_1}}u(t',\cdot)^2\le C\exp\Bigl(-\frac{(R-r)^2}{256\,\kappa\tau}\Bigr)\|\theta\|_{L^2(Q)}^2\,.
\end{equation}

\emph{Step 4.} We pass from~$L^2$ to~$C^{0,s}$. Let $x\in D_r$. On the disk of radius~$c'\kappa$ around~$x$, transport is weaker than diffusion if~$c'$ is small. We let
\begin{equation*}
 v(\sigma,y)=u\bigl(t+\sigma(c')^2\kappa,\,x+c'\kappa y\bigr)\,,\qquad-1<\sigma<0\,,\ |y|<1\,,
\end{equation*}
where $c'>0$ is so small that
\begin{equation*}
 (c')^2<\tau\,,\qquad c'<\frac{R-r}4\,,\qquad c'\,\|\b\|_{L^\infty}\le c\,,
\end{equation*}
with the constant~$c$ of Lemma~\ref{l.mr.drift}. Since $\kappa\le1$, the function~$v$ is defined by the values of~$u$ in~$D_{R_1}$ at times after $t-\tau$. It solves the equation of Lemma~\ref{l.mr.drift} with a drift of size at most~$c$,
\begin{equation*}
 \widetilde\b(\sigma,y)=c'\,\b\bigl(t+\sigma(c')^2\kappa,\,x+c'\kappa y\bigr)\,.
\end{equation*}
Let~$\Xi$ be the square root of the right side of~\eqref{e.weighted}. The norm of~$v$ in~$L^2$ is at most~$C\kappa^{-1}\Xi$. The lemma therefore gives, for $z,z'$ in the disk of radius~$\nf14c'\kappa$ around~$x$,
\begin{equation*}
 |u(t,z)|\le C\kappa^{-1}\,\Xi\,,\qquad|u(t,z)-u(t,z')|\le C\kappa^{-1-s}\,\Xi\,|z-z'|^s\,.
\end{equation*}
For two points of~$D_r$ at distance at least~$\nf14c'\kappa$, the H\"older bound follows from the first inequality. Hence
\begin{equation*}
 \|u(t,\cdot)\|_{C^{0,s}(D_r)}\le C\kappa^{-1-s}\exp\Bigl(-\frac{(R-r)^2}{512\,\kappa\tau}\Bigr)\|\theta\|_{L^2(Q)}\le C\,\|\theta\|_{L^2(Q)}\,,
\end{equation*}
because the product of the two factors that contain~$\kappa$ is bounded on~$(0,1]$. Together with~\eqref{e.periodic}, this is the bound for $\theta=\theta^{\mathsf{per}}+u$.
\end{proof}

\subsection{Corollary~\ref*{c.D}}\label{ss.D}

The bounds of Theorems~\ref{t.A} and~\ref{t.C} are uniform in~$\kappa$. For compactness we also need a modulus of continuity in time. We compare the value of a solution at a point with its average over a small disk. By the equation, the average changes slowly.

\begin{lemma}[Continuity in time]\label{l.mr.time}
There is a constant~$C$, depending on $\alpha,q,\zeta$ only, with the following property. Let $\kappa>0$, $x\in\R^2$, $t_1<t_2$ and
\begin{equation*}
 \ell=t_2-t_1+\bigl(\kappa(t_2-t_1)\bigr)^{\nf12}\,.
\end{equation*}
Let~$\theta$ be a local weak solution of the equation in~\eqref{e.pde} in $(t_1,t_2)\times D_\ell(x)$ which is continuous in time on~$[t_1,t_2]$ with values in~$L^2(D_\ell(x))$, and such that~$\theta(t,\cdot)$ is a continuous function for every~$t$. If
\begin{equation*}
 |\theta(t,y)-\theta(t,x)|\le A\,|x-y|^s\qquad\text{for }t\in[t_1,t_2]\text{ and }y\in D_\ell(x)\,,
\end{equation*}
then $|\theta(t_2,x)-\theta(t_1,x)|\le CA\,\ell^s$.
\end{lemma}

\begin{proof}
Let~$\psi$ be a smooth nonnegative function with compact support in~$D_\ell(x)$ and integral one, whose derivatives of order $j\le2$ are at most~$C\ell^{-2-j}$. Since~$\b$ is divergence free, $\b\cdot\nabla\psi+\kappa\Delta\psi$ has integral zero. We may therefore subtract the constant~$\theta(t,x)$ in the weak form of the equation:
\begin{equation*}
 \frac{\mathrm d}{\mathrm dt}\int\theta(t,y)\psi(y)\dd y=\int\bigl(\theta(t,y)-\theta(t,x)\bigr)\bigl(\b\cdot\nabla\psi+\kappa\Delta\psi\bigr)(t,y)\dd y\,.
\end{equation*}
The right side is at most $CA\ell^s(\ell^{-1}+\kappa\ell^{-2})$. Since $t_2-t_1\le\ell$ and $\kappa(t_2-t_1)\le\ell^2$, the average of~$\theta$ against~$\psi$ changes by at most~$CA\ell^s$ between~$t_1$ and~$t_2$. At each of the two times, it differs from the value of~$\theta$ at~$x$ by at most~$A\ell^s$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c.D}\textup{(a)}]
\emph{Compactness.} We regard~$\theta^\kappa$ as a periodic function on~$\R^2$. Let $t_0>0$, and let~$C$ depend also on~$t_0$. By Theorem~\ref{t.A},
\begin{equation*}
 \|\theta^\kappa(t,\cdot)\|_{C^{0,s}(\T^2)}\le CA_0\qquad\text{for }t\ge\tin+t_0\,.
\end{equation*}
The distance of two points on the torus is at most their distance in~$\R^2$. We can therefore use Lemma~\ref{l.mr.time} on every disk, and for all $x\in\R^2$ and $t,t'\ge\tin+t_0$ it gives
\begin{equation*}
 |\theta^\kappa(t,x)-\theta^\kappa(t',x)|\le CA_0\,\bigl(|t-t'|+(\kappa|t-t'|)^{\nf12}\bigr)^s\,.
\end{equation*}
Hence every~$\theta^\kappa$ is continuous on $(\tin,\infty)\times\T^2$. Since~$\Kset'$ is bounded, the functions~$\theta^\kappa$ are bounded and equicontinuous on $[\tin+t_0,\tin+T]\times\T^2$ for every $T>t_0$. By the theorem of Arzel\`a and Ascoli and a diagonal argument, there is an infinite set
$\Kset''\subset\Kset'$ along which they converge, locally uniformly, to a continuous function~$\theta_*$.

The data~$\thetain^\kappa$ are bounded in~$L^2(\T^2)$. We may therefore choose~$\Kset''$ so that they also converge weakly, to a function~$\theta_{\mathsf{in},*}$.

\emph{Bounds and equation.} As $\kappa\to0$ in~$\Kset''$, the two bounds above become the bounds for~$\theta_*$ in the corollary. For the equation, let $\psi\in C_c^\infty((\tin,\infty)\times\R^2)$. Then
\begin{equation*}
 \int_{\tin}^\infty\int_{\R^2}\theta^\kappa\bigl(\partial_t\psi+\b\cdot\nabla\psi+\kappa\Delta\psi\bigr)=0\,.
\end{equation*}
Since~$\b$ is bounded and~$\theta^\kappa$ converges uniformly on the support of~$\psi$, we can pass to the limit. This is the transport equation for~$\theta_*$.

\emph{Initial value.} Let $\psi\in C^\infty(\T^2)$. The norm of~$\theta^\kappa(t,\cdot)$ is at most~$A_0$. By the equation,
\begin{equation*}
 \Bigl|\int_{\T^2}\bigl(\theta^\kappa(t,\cdot)-\thetain^\kappa\bigr)\psi\Bigr|\le(t-\tin)\,A_0\,\bigl(\|\b\|_{L^\infty}\|\nabla\psi\|+\kappa\|\Delta\psi\|\bigr)\,.
\end{equation*}
We let $\kappa\to0$ in~$\Kset''$ for a fixed $t>\tin$ and find
\begin{equation*}
 \Bigl|\int_{\T^2}\bigl(\theta_*(t,\cdot)-\theta_{\mathsf{in},*}\bigr)\psi\Bigr|\le(t-\tin)\,A_0\,\|\b\|_{L^\infty}\|\nabla\psi\|\,.
\end{equation*}
The right side tends to zero as $t\downarrow\tin$. Since $\|\theta_*(t,\cdot)\|\le A_0$ and the smooth functions are dense in~$L^2(\T^2)$, this is the weak convergence of~$\theta_*(t,\cdot)$ to~$\theta_{\mathsf{in},*}$.

\emph{The levels finer than~$M$.} Let $\kappa\in\Kset'\cap\Kset_M$. We apply Lemma~\ref{l.stable} with the stream functions~$\phi$ and~$\phi_M$. By~\eqref{e.tail} and~\eqref{e.bands}, since $\eps_{M+1}\asymp\eps_M^q$ and $(q-1)\beta=(q+1)\gamma$, we have for every $t\ge\tin$
\begin{equation*}
 \|\theta^\kappa(t,\cdot)-\widetilde\theta^\kappa(t,\cdot)\|\le\kappa^{-1}\|\phi-\phi_M\|_{L^\infty}\,A_0\le C\eps_M^{-(\beta-\gamma)}\,\eps_{M+1}^\beta\,A_0\le C\eps_M^{(q+2)\gamma}\,A_0\,.
\end{equation*}
This is~\eqref{e.truncated}. The constants in~\eqref{e.tail} and in the comparison of~$\eps_{M+1}$ with~$\eps_M^q$ depend on~$\alpha$, $q$ and~$\zeta$ only.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c.D}\textup{(b)}]
Let $0<r<R$ and $0<t_0<T$. The constants depend also on~$r$, $R$ and~$t_0$. By Theorem~\ref{t.C}, with $\nf12(r+R)$ in place of~$r$, we have for every $\kappa\in\Kset'$ and $\tin+t_0\le t\le\tin+T$
\begin{equation*}
 \|\theta^\kappa(t,\cdot)\|_{C^{0,s}(D_{(r+R)/2}(x_0))}\le CA\,.
\end{equation*}
As noted before~\eqref{e.localenergy}, $\theta^\kappa$ is continuous in time with values in~$L^2(D_{(r+R)/2}(x_0))$. By the definition of~$\theta^\kappa(\tin+T,\cdot)$ in Theorem~\ref{t.C}, this includes the final time. If $\ell\le\nf12(R-r)$, then Lemma~\ref{l.mr.time} applies at every point~$x$ of the
closed disk~$\overline{D_r(x_0)}$. Since $\kappa\le1$, there is $c>0$ such that this is the case if $|t-t'|\le c$. For these~$x$ and for $t,t'\in[\tin+t_0,\tin+T]$, we obtain
\begin{equation}\label{e.localtime}
 |\theta^\kappa(t,x)-\theta^\kappa(t',x)|\le CA\,\bigl(|t-t'|+(\kappa|t-t'|)^{\nf12}\bigr)^s\qquad\text{if }|t-t'|\le c\,.
\end{equation}
Hence the functions~$\theta^\kappa$, $\kappa\in\Kset'$, are continuous, bounded and equicontinuous on the compact set $[\tin+t_0,\tin+T]\times\overline{D_r(x_0)}$. As in part~(a), a diagonal argument, now for radii~$r$ increasing to~$R$ and times~$t_0$ decreasing to zero, gives the set~$\Kset''$ and the
continuous limit~$\theta_*$. The transport equation in~$Q$ follows as in part~(a), with $\psi\in C_c^\infty(Q)$. The bound of Theorem~\ref{t.C} holds for~$\theta_*$, since it passes to pointwise limits.

It remains to bound the increments of~$\theta_*$ in time. For $|t-t'|\le c$, we let $\kappa\to0$ in~\eqref{e.localtime}. For $|t-t'|>c$, the increment is at most twice the supremum of~$|\theta_*|$ on $[\tin+t_0,\tin+T]\times D_r(x_0)$, which is at most $CA\le Cc^{-s}A\,|t-t'|^s$.
\end{proof}

\subsection{Proposition~\ref*{p.sharp}}\label{ss.sharp}

We compare~$\theta^\kappa$ with the lift of a solution of level $M-2$ to the level $M-1$. The lift oscillates at the wavelength~$\eps_{M-1}$ and has no shorter one. So a fixed part of the dissipation takes place at frequencies of at most a multiple of~$\eps_{M-1}^{-1}$, and there a bound in~$C^{0,s'}(\T^2)$ controls the gradient.

\begin{proof}[Proof of Proposition~\ref{p.sharp}]
The constants $C,c>0$ depend neither on~$\kappa$ nor on~$\tin$, and neither do the rates at which quantities tend to zero as $\kappa\to0$. They may depend on the parameters, on~$s'$ and on the datum. Let $\kappa\in\Kset_M$ and $m=M-1$. We may assume that $m>m_0$. In the definitions of~$m_0$ and~$N$ we take $s=\nf12s_*$, for which~\eqref{e.q} holds. By~\eqref{e.bands}, \eqref{e.identities} and Proposition~\ref{p.scales}(a),
\begin{equation}\label{e.sharp.kappa}
 \kappa\asymp\eps_m^{\beta+\gamma}\,,\qquad 0\le\frac{\kappa_m-\kappa}\kappa\le C\,\frac{\eps_M^{2\beta}}{\kappa^2}\le C\eps_M^{2\gamma}\,.
\end{equation}

\emph{Step 1. Dissipation after a short time.} We may assume that $\thetain$ has mean zero. We choose a smooth~$f$ of mean zero with $\|\thetain-f\|^2\le c_1\|\thetain\|^2$, where $c_1=\nf1{64}c_{\mathrm B}$ and $c_{\mathrm B}\le\nf12$ is the constant of~\eqref{e.dissipation}. Let~$u$ be the solution of~\eqref{e.pde} with the datum~$f$. Since
\begin{equation*}
 \partial_t(u-f)+\b\cdot\nabla(u-f)-\kappa\Delta(u-f)=-\b\cdot\nabla f+\kappa\Delta f\,,
\end{equation*}
the energy estimate gives, for $\tin\le t\le\tin+1$,
\begin{equation}\label{e.sharp.start}
 \|u(t)-f\|\le C(t-\tin)\,.
\end{equation}
Let $t_0\in(0,1)$ and $t_1=\tin+t_0$. By the energy identity, $2\kappa\int_{\tin}^{t_1}\|\nabla u\|^2\dd t=\|f\|^2-\|u(t_1)\|^2\le Ct_0$. If~$t_0$ is small enough, Theorem~\ref{t.B} therefore gives
\begin{equation*}
 \kappa\int_{t_1}^{\tin+1}\|\nabla u\|^2\dd t\ge\tfrac12c_{\mathrm B}\|f\|^2\,,\qquad\text{and so}\qquad\kappa\int_{t_1}^{\tin+1}\|\nabla\theta^\kappa\|^2\dd t\ge c_2=\tfrac18c_{\mathrm B}\|\thetain\|^2>0\,,
\end{equation*}
because $\kappa\int_{\tin}^{\tin+1}\|\nabla(\theta^\kappa-u)\|^2\dd t\le\nf12\|\thetain-f\|^2$. We fix~$t_0$.

\emph{Step 2. Replacing $u$ by a solution of level~$m$.} Let~$t_*$ be the first anchor of level~$m$ after~$\tin$. Then $t_*-\tin\le4h_m\to0$, so $t_*<t_1$ if~$\kappa$ is small. Let~$U$ solve
\begin{equation*}
 \partial_tU+\b_m\cdot\nabla U-\kappa_m\Delta U=0\quad\text{on }[t_*,t_*+1]\,,\qquad U(t_*)=f\,.
\end{equation*}
As in the proof of Lemma~\ref{l.stable}, $w=u-U$ satisfies
\begin{equation*}
 \partial_tw+\b\cdot\nabla w-\kappa\Delta w=\nabla\cdot\bigl((\phi-\phi_m)\nabla^\perp U-(\kappa_m-\kappa)\nabla U\bigr)\,.
\end{equation*}
By~\eqref{e.tail}, $\|\phi-\phi_m\|_{L^\infty}\le C\eps_M^\beta\le C\eps_M^\gamma\kappa$. By~\eqref{e.sharp.start} for the datum of~$w$, by~\eqref{e.sharp.kappa}, and since $\kappa_m\int_{t_*}^{t_*+1}\|\nabla U\|^2\dd t\le\nf12\|f\|^2$,
\begin{equation}\label{e.sharp.first}
 \kappa\int_{t_*}^{t_*+1}\|\nabla(u-U)\|^2\dd t\le\|w(t_*)\|^2+C\bigl(\eps_M^{2\gamma}+\eps_M^{4\gamma}\bigr)\,\kappa\int_{t_*}^{t_*+1}\|\nabla U\|^2\dd t\longrightarrow0\,.
\end{equation}

\emph{Step 3. Replacing $U$ by a lift.} The equation for~$U$ is $\Lop_mU=0$ for the operator of level~$m$ with perturbation zero. Let~$\Lop_{m-1}$, $\lift_m$ and~$Y$ be as in Theorem~\ref{t.comparison}, with $F=f$, and let $V=\lift_mY$. Since $\rho_m\le1$, the norm of~$f$ in~$H^{12N}_{\rho_m}$ is at most~$C$. The difference $U-V$ vanishes at~$t_*$ and solves the equation of level~$m$ with the force~$-\Res_mY$, which by~\eqref{e.residual} and~\eqref{e.returned} is at most~$C\eps_{m-1}^8$ in~$L^2(\T^2)$. The energy estimate gives
\begin{equation}\label{e.sharp.second}
 \kappa_m\int_{t_*}^{t_*+1}\|\nabla(U-V)\|^2\dd t\le C\eps_{m-1}^{16}\longrightarrow0\,.
\end{equation}

\emph{Step 4. The lift has one wavelength.} We claim that
\begin{equation}\label{e.sharp.hessian}
 \kappa\,\eps_m^2\int_{t_*}^{t_*+1}\|\nabla^2V\|^2\dd t\le C\,.
\end{equation}
By Theorem~\ref{t.lift}(b) with $i=2$, applied to $F=\mathcal EY$, by $\eps_m^2|\nabla^2F|\le\ebar_m^{\,2}|\nabla^2F|$ for the term~$F$ itself, by $\eps_m\le\ebar_m\le C\rho_m$, and by~\eqref{e.gamma} applied to~$\nabla Y$, with which~$\Delta_\Gamma$ commutes,
\begin{equation*}
 \eps_m\,\|\nabla^2V\|\le C\,\frac{\ebar_m}{\eps_m}\sum_{d=1}^{N+2}\ebar_m^{\,d-1}\,\|\nabla^d\mathcal EY\|\le C\,\frac{\ebar_m}{\eps_m}\,\|\nabla Y\|_{H^{3N+1}_{\rho_m}}\,.
\end{equation*}
The definition of~$\ebar_m$ in~\eqref{e.lengths} is $\kappa_m\ebar_m^{\,2}=\kappa_{m-1}\eps_m^2$. Since $\rho_m\le\lambda_{m-1}$, the integral of~\eqref{e.diffineq} at level $m-1$ gives
\begin{equation*}
 \kappa_m\eps_m^2\int_{t_*}^{t_*+1}\|\nabla^2V\|^2\dd t\le C\kappa_{m-1}\int_{t_*}^{t_*+1}\|\nabla Y\|_{H^{3N+1}_{\rho_m}}^2\dd t\le C\,\|f\|_{H^{3N+1}_{\rho_m}}^2\le C\,,
\end{equation*}
and $\kappa\le\kappa_m$.

\emph{Step 5. Frequencies.} For $R\ge1$, let~$\Pi$ be the projection to the Fourier modes with $|D|\le R/\eps_m$. By~\eqref{e.sharp.first}, \eqref{e.sharp.second} and~\eqref{e.sharp.hessian}, for the interval $I=[t_1,\tin+1]\subset[t_*,t_*+1]$,
\begin{equation*}
 \Bigl(\kappa\int_I\|(1-\Pi)\nabla u\|^2\dd t\Bigr)^{\nf12}\le o(1)+\frac{\eps_m}R\Bigl(\kappa\int_I\|\nabla^2V\|^2\dd t\Bigr)^{\nf12}\le o(1)+\frac CR\,.
\end{equation*}
With $\theta^\kappa-u$ as in Step~1, the same quantity for~$\theta^\kappa$ is at most $o(1)+C/R+(\nf12c_1)^{\nf12}\|\thetain\|$, and $(\nf12c_1)^{\nf12}\|\thetain\|=\nf14c_2^{\nf12}$. If~$R$ is large and then~$\kappa$ is small, its square is at most~$\nf14c_2$. So
\begin{equation*}
 \kappa\int_I\|\Pi\nabla\theta^\kappa\|^2\dd t\ge\nf12c_2\,.
\end{equation*}
On the other hand, let $g\in C^{0,s'}(\T^2)$ and $h=\eps_m/R$. A Fourier mode of frequency~$\xi$ with $|\xi|\le1/h$ satisfies $|e^{ih\xi_i}-1|\ge\nf12h|\xi_i|$ for $i=1,2$. Hence
\begin{equation*}
 \|\Pi\partial_ig\|\le\frac2h\,\|g(\cdot+he_i)-g\|\le2h^{s'-1}\,[g]_{C^{0,s'}(\T^2)}\,,
\end{equation*}
where~$e_i$ is the unit vector in the direction~$i$. With $\kappa\asymp\eps_m^{\beta+\gamma}=\eps_m^{2(1-s_*)}$ we conclude that
\begin{equation*}
 \tfrac12c_2\le C\kappa\,(R/\eps_m)^{2(1-s')}\int_I[\theta^\kappa(t,\cdot)]_{C^{0,s'}(\T^2)}^2\dd t\le CR^{2(1-s')}\,\eps_m^{2(s'-s_*)}\int_I[\theta^\kappa(t,\cdot)]_{C^{0,s'}(\T^2)}^2\dd t\,.
\end{equation*}
This is~\eqref{e.sharp}, because $\eps_m\asymp\kappa^{1/(\beta+\gamma)}$ by~\eqref{e.sharp.kappa}.
\end{proof}
\section*{Index of notation}\addcontentsline{toc}{section}{Index of notation}

The table lists the symbols that are used in more than one subsection. The parameters are chosen in this order: the exponents $\alpha$, $s$, $q$ and the function~$\zeta$; then $N$, $c_0$ and~$\Lambda_0$; then $\Lambda\ge\Lambda_0$; then the
constants~$C$ and~$c$; and finally~$m_0$. None of these choices depends on the level~$M$ or on the diffusivity $\kappa\in\Kset_M$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\hline
\multicolumn{3}{@{}l}{\emph{The velocity field}}\\
$\alpha$, $\beta=1+\alpha$; $s$; $q$&exponents of~$\b$ and of the scalar; separation of the wavelengths&\eqref{e.alpha}, \eqref{e.q}\\
$s_*$&threshold of the velocity field with the parameter~$q$&\eqref{e.sstar}\\
$\gamma$; $\delta$; $\mu$; $\eta$&exponent of the P\'eclet numbers; gap between the times of a level; gain in the H\"older balance; the smaller of~$\nf\delta2$ and~$\mu$&\eqref{e.bands}, \eqref{e.exponents}, \eqref{e.balance}, \eqref{e.eta}\\
$\eps_m$; $h_m$, $\tau_m'$, $\tau_m$&wavelength; lengths of a block, a quiet margin and a slot&\eqref{e.scales}\\
$\zeta$, $\zeta_{m,k}$, $\mathsf H$&cutoff functions in time&\eqref{e.zeta}, \eqref{e.cutoff}\\
$k$; $e_{(k)}$, $e_{(k)}^\perp$; $t_{m,k}$&number of a pulse; its directions; center of its block&Subsection~\ref{ss.pulses}\\
$\phi_m$, $\b_m$, $X_m$&stream function, velocity field and flow of the first~$m$ levels&\eqref{e.stream}\\
\end{tabular}
\par\nointerlineskip\allowbreak
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\hline
\multicolumn{3}{@{}l}{\emph{Diffusivities, lengths and norms}}\\
$\kappa$, $\Kset$, $M$&molecular diffusivity; permissible diffusivities; the level of~$\kappa$&\eqref{e.bands}\\
$\J_m$, $\kappa_m$, $\Gamma_m$&averaged matrix of level~$m$; diffusivity; integral of $\J_m-\kappa_{m-1}I$&\eqref{e.J}, \eqref{e.Gamma}\\
anchors&the times $t\equiv-\nf12h_m$ modulo~$4h_m$, at which $\Gamma_m=0$&Subsection~\ref{ss.toy.taylor}\\
$\lambda_m$, $\rho_m$, $r_m$, $\ebar_m$&molecular length; smoothing by a block; mollification; correctors&\eqref{e.lengths}\\
$S_m$&mollifier at the length~$r_m$&\eqref{e.Sm}\\
$\|\cdot\|$, $H^n_\rho$, $\Cs\lambda$&norm of~$L^2(\T^2)$; norms at the lengths~$\rho$ and~$\lambda$&\eqref{e.norms}\\
$N$, $c_0$, $m_0$&order of all expansions; constant in~$\lambda_m$; coarsest level&Subsection~\ref{ss.norms}\\
\end{tabular}
\par\nointerlineskip\allowbreak
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\hline
\multicolumn{3}{@{}l}{\emph{Operators of a level}}\\
$\Bset_m$, $\b_m^{t,x}$&local fields; the field~$\b_m$ seen from~$(t,x)$&Definition~\ref{d.fields}\\
$G_d$, $A_{m,d}$, $\Lop_m$&perturbation, its coefficients, operator of level~$m$&Definition~\ref{d.operator}\\
$\Bset_{m-1}'$, $X_v$, $v^{\sigma',w'}$&fields on a smaller domain; flow of a local field; change of the point&Subsection~\ref{ss.localflows}\\
$E_{m,k}$, $z$&extension map; phase of a pulse&\eqref{e.E}, \eqref{e.phase}\\
$\Psi_k$, $y$, $\K_k$&chart of a pulse, its variable, matrix of the Laplacian in it&\eqref{e.chart}\\
\end{tabular}
\par\nointerlineskip\allowbreak
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\hline
\multicolumn{3}{@{}l}{\emph{The lift}}\\
$P_0,P_1,P_2$; $B_j$, $Q_j$&parts of the equation in the chart&Subsection~\ref{ss.chart}\\
$V_n$, $W_n$; $\Mflux_i$, $\Mtot_m$&correctors, right sides; mean fluxes, their sum&\eqref{e.recursion}, \eqref{e.meanflux}, \eqref{e.totalflux}\\
$\pi_k$&partition of unity in time&Subsection~\ref{ss.correctors}\\
index, size&counting of derivatives and small factors&Definition~\ref{d.index}\\
$\corr_m$, $\lift_m$, $\Res_m$&corrector operator, lift, residual&\eqref{e.corr}, \eqref{e.lift}, \eqref{e.identity}\\
$\Delta_\Gamma$, $\ad$&the operator $\Gamma_m:\nabla^2$ and the commutator with it&Subsection~\ref{ss.lift}\\
$\overline{\Lop}_m$, $\mathcal E$&averaged operator, truncated exponential&\eqref{e.averagedop}, Subsection~\ref{ss.identity}\\
\hline
\end{tabular}
\end{center}
\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}